\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs,xcolor,array,siunitx,microtype}
\usepackage[font=small,labelfont=bf,labelsep=period,skip=7pt]{caption}
\usepackage{multicol}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{ink}{HTML}{1A1A1A}
\definecolor{ink2}{HTML}{5C5C5C}
\definecolor{hair}{HTML}{CFCFCF}
\definecolor{cblue}{HTML}{257DE0}
\definecolor{corange}{HTML}{F47230}
\definecolor{caqua}{HTML}{00A383}
\definecolor{cgold}{HTML}{B07A00}
\usepackage[colorlinks=true,linkcolor=cblue!65!black,citecolor=cblue!65!black,urlcolor=cblue!65!black]{hyperref}
\makeatletter
\renewcommand*\l@section[2]{\ifnum\c@tocdepth>\z@\addpenalty{-\@highpenalty}\addvspace{0.9em}%
  \setlength\@tempdima{1.8em}\begingroup\bfseries\parindent\z@\hyphenpenalty\@M\rightskip\@pnumwidth plus 5em\parfillskip-\@pnumwidth
  \leavevmode\advance\leftskip\@tempdima\hskip-\leftskip#1\nobreak\hfil
  \nobreak\hb@xt@\@pnumwidth{\hss#2}\par\endgroup\fi}
\renewcommand*\l@subsection[2]{\ifnum\c@tocdepth>\@ne\begingroup\setlength\@tempdima{2.3em}%
  \parindent\z@\leftskip1.8em\hyphenpenalty\@M\rightskip2.2em plus 5em\parfillskip-2.2em\relax
  \leavevmode\advance\leftskip\@tempdima\hskip-\@tempdima\relax#1\nobreak\hfil
  \nobreak\hb@xt@\@pnumwidth{\hss#2}\par\endgroup\fi}
\makeatother
\tikzset{
  >={Stealth[length=4.5pt,width=3.6pt]},
  axis/.style={ink2,line width=0.5pt,->},
  guide/.style={hair,line width=0.5pt},
  curve/.style={line width=1.1pt,line cap=round},
  lab/.style={font=\footnotesize,text=ink,inner sep=1.5pt},
  note/.style={font=\footnotesize,text=ink2,inner sep=1.5pt},
  dot/.style={circle,fill=#1,draw=white,line width=0.5pt,inner sep=1.5pt},
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Otil}{\widetilde{O}}

\newcounter{algoline}
\newenvironment{algolines}{\setcounter{algoline}{0}\begin{list}{\stepcounter{algoline}\small\arabic{algoline}:}{%
\setlength{\leftmargin}{2.2em}\setlength{\labelwidth}{1.6em}\setlength{\labelsep}{0.6em}%
\setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}\setlength{\topsep}{2pt}\setlength{\partopsep}{0pt}}}{\end{list}}
\newenvironment{algobody}{\begin{list}{\stepcounter{algoline}\small\arabic{algoline}:}{%
\setlength{\leftmargin}{1.5em}\setlength{\labelwidth}{1.6em}\setlength{\labelsep}{2.1em}%
\setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}\setlength{\topsep}{1pt}\setlength{\partopsep}{0pt}}}{\end{list}}
\newcommand{\algocomment}[1]{{\unskip\nobreak\hfill\penalty50\hskip1em\hbox{}\nobreak\hfill\emph{(#1)}}}

\newcommand{\prox}{\operatorname{prox}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\interior}{\operatorname{int}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\hK}{\widehat{K}}
\newcommand{\hA}{\widehat{A}}
\newcommand{\hb}{\widehat{b}}
\newcommand{\hc}{\widehat{c}}
\newcommand{\hx}{\widehat{x}}
\newcommand{\hPhi}{\widehat{\Phi}}
\newcommand{\hw}{\widehat{w}}
\newcommand{\dec}{\operatorname{dec}}
\newcommand{\cache}{\operatorname{cache}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\dnorm}[2]{\lVert #1\rVert_{#2}^{*}}
\newcommand{\rad}{\varrho}
\newcommand{\pplus}[1]{(#1)_{+}}

\title{Empirical Risk Minimization with\\ Logarithmically Many Matrix Inversions}
\author{Xiaoyu Li\thanks{xiaoyulics@gmail.com}}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We study empirical risk minimization in the form of Lee, Song and Zhang: minimize $c^\top x$ subject to
$Ax=b$ and $x\in K_1\times\dots\times K_m$, where every $K_i$ is a compact convex set of bounded dimension, given by a
self-concordant barrier of bounded parameter and an approximate analytic centre. For total dimension $n$ and accuracy
$\delta$ we give an interior-point method with expected time
$O\big((n^{\omega+o(1)}+\Otil(n^2))\log(n/\delta)\big)$, in exact arithmetic with unit-cost barrier oracles, where
$\omega=9/4$ is the exponent of matrix multiplication. Each step halves the parameter of the central path, so only $O(\log(n/\delta))$ matrices are inverted. The method of Lee,
Song and Zhang has the same exponent, but it takes about $\sqrt n$ short steps and maintains an approximate inverse
by fast rectangular matrix multiplication.

A step solves a nonlinear equation over the blocks. For linear programs this is done by mirror descent, which
does not extend: a smooth and strictly convex cone of dimension at least three has a suitable mirror map only if
it is circular. Two ideas replace it. We homogenize every block into a cone, which restores the curvature that the
equation needs. And we give a randomized solver that adapts one radius per block to the unknown solution. As
applications, logistic, softmax, Poisson, power, Huber and other regularized regression problems with $m$ samples
and $p$ parameters are solved to every accuracy with matrices of order $O(m+p)$.
\end{abstract}

\clearpage
\setcounter{tocdepth}{2}
{\setlength{\columnsep}{2.8em}\begin{multicols}{2}[\section*{Contents}]
\makeatletter\@starttoc{toc}\makeatother
\end{multicols}}
\clearpage

\section{Introduction}

Linear and logistic regression, support vector machines, quantile regression and many other methods of
statistics and machine learning find a vector of parameters $\vartheta\in\R^p$ by minimizing a sum of convex
functions,
\begin{equation}\label{eq:erm}
\min_{\vartheta}\ \sum_{i=1}^m f_i\big(X_i\vartheta+o_i\big).
\end{equation}
Sample $i$ has a \emph{score} $X_i\vartheta+o_i$, an affine function of $\vartheta$ with a small number of
components, and a convex \emph{loss} $f_i$. Interior-point methods solve such problems to high accuracy: the
number of steps grows only logarithmically with the accuracy. But every step solves a system of linear
equations as large as the problem. The natural goal is a method whose total time is close to the time of a
single matrix inversion.

For linear programs this goal is reached. Cohen, Lee and Song \cite{CLS21} keep the classical short steps of
interior-point methods, about $\sqrt n$ of them for $n$ variables, and maintain an approximate inverse from step
to step. Jiang, Kyng and Z\"ocklein \cite{JKZ26} and Song \cite{Song26} showed independently that
$O(\log(n/\delta))$ \emph{long steps} suffice, each with one inversion and $\Otil(n^2)$ further time. For
empirical risk minimization with general losses the known methods take short steps; the exceptions are special
losses, such as those that reduce to quadratic programs \cite{Companion} and powers \cite{BCLL18,AKPS19}. Lee, Song
and Zhang \cite{LSZ19} obtain the expected time
\begin{equation}\label{eq:lsz}
O^*\Big(\big(n^{\omega}+n^{2.5-\alpha/2}+n^{2+1/6}\big)\,\log\frac n\delta\Big)
\end{equation}
for total dimension $n$ and accuracy $\delta$. Here $\omega=\frac94$ is the exponent of matrix multiplication
\cite{OpenAI26ub,OpenAI26eq}, $\alpha\ge\frac12$ \cite{Uzn26} is its dual exponent, and $O^*$ hides factors $n^{o(1)}$ and factors that are polylogarithmic in $n$ and in
$\log(1/\delta)$. The last two terms are the cost of the maintained inverse over $\sqrt n$ steps.

This paper gives a long-step method for empirical risk minimization. One step halves the parameter of the
central path, and the expected time is
\[
O\Big(\big(n^{\omega+o(1)}+\Otil(n^2)\big)\log\frac n\delta\Big),
\]
with $O(\log(n/\delta))$ inversions, for the problem class and with the guarantee of \cite{LSZ19}. Up
to the factor $\log(n/\delta)$, the time is that of inverting one matrix of
order $O(n)$, plus $\Otil(n^2)$. Both bounds have the exponent $\frac94$; the bound \eqref{eq:lsz} reaches it through
the value of $\alpha$, that is, through fast rectangular matrix multiplication. New are the logarithmic number of
inversions, a bound that depends on $\omega$ alone, and the solver that makes a halving cheap. We also construct the barriers that the method needs, so that the result applies to
logistic regression and other standard problems (\autoref{sec:introapps}).

The long step for linear programs works coordinate by coordinate, and it does not extend to blocks of
coordinates as it stands. The equation that defines the step can be almost degenerate for a block, and the
mirror descent that solves it has no direct analogue for general cones (\autoref{sec:obstacles}). The paper is about two ideas that
remove these obstacles: homogenization, which restores the curvature of the equation, and a solver with
adaptive radii, which replaces mirror descent (\autoref{sec:ideas}).

\subsection{The problem and the main theorem}\label{sec:problem}

\paragraph{From losses to blocks.} Let the score of sample $i$ have $n_i-1$ components. Give the sample a
variable $x_i=(x_i^{\mathrm s},x_i^{\mathrm v})\in\R^{n_i}$ with a score part and a value part
$x_i^{\mathrm v}\in\R$. Then \eqref{eq:erm} is the problem to minimize $\sum_ix_i^{\mathrm v}$ subject to the
linear equations $x_i^{\mathrm s}=X_i\vartheta+o_i$ and the conditions $f_i(x_i^{\mathrm s})\le x_i^{\mathrm v}$.
The objective and the coupling between the samples are linear, and all nonlinearity sits in $m$ separate
convex sets of small dimension, the epigraphs of the losses. An interior-point method needs a barrier for
each of them, and bounds on the variables. This leads to the model of \cite{LSZ19}.

\begin{definition}[Compact-block program]\label{def:model}
A \emph{compact-block program} is a problem
\begin{equation}\label{eq:model}
\OPT=\min\big\{c^\top x:\ Ax=b,\ x\in K\big\},\qquad K=K_1\times\dots\times K_m\subseteq\R^n,
\end{equation}
with the following data.
\begin{itemize}
\item Every \emph{block} $K_i\subseteq\R^{n_i}$ is compact and convex and has nonempty interior, where
$1\le n_i\le n_{\max}$ and $\sum_in_i=n$.
\item For every block a self-concordant barrier $\phi_i$ is given (\autoref{def:barrier}), together with
a number $\nu_i\le\nu_{\max}$ that is an upper bound on its parameter, and with an \emph{approximate
analytic centre} $x_i^{\mathrm c}$. This is an interior point of $K_i$ at which the Newton decrement of
$\phi_i$ (\autoref{sec:prelim}) is at most $\frac14$; the decrement is $0$ exactly at the \emph{analytic
centre} $\arg\min\phi_i$. An oracle returns the gradient and the Hessian of $\phi_i$ at an interior point
of $K_i$.
\item $A\in\R^{d\times n}$ has full row rank, and the problem is feasible. A feasible point in the
interior of $K$ is not required.
\item Numbers $R,L>0$ are given with $\norm x_2\le R$ for all $x\in K$ and $\norm c_2\le L$.
\end{itemize}
The numbers $n_{\max}$ and $\nu_{\max}$ are constants: all bounds of this paper hide factors that
depend on them.
\end{definition}

An approximate analytic centre is found by damped Newton steps from any point with known distances to the
boundary (\autoref{lem:tilt}). In \cite{LSZ19} the exact centres are part of the input.

\begin{definition}[$\delta$-solution]\label{def:sol}
Let $0<\delta\le\frac12$. A \emph{$\delta$-solution} of the compact-block program \eqref{eq:model} is a
point $x\in K$ with
\[
c^\top x\le\OPT+LR\,\delta\qquad\text{and}\qquad
\norm{Ax-b}_1\le3\delta\Big(\norm b_1+R\sum_{i,j}|A_{ij}|\Big).
\]
\end{definition}

This is the output guarantee of \cite[Theorem~C.3]{LSZ19}; we cite the arXiv version of that paper. The point lies in $K$ exactly, and both errors are
relative to the scale of the data: $LR$ bounds $|c^\top x|$ on $K$, and $\norm b_1+R\sum_{i,j}|A_{ij}|$ bounds
$\norm{Ax-b}_1$ on $K$.

\paragraph{How we measure time.} We count arithmetic operations on real numbers, as
\cite{JKZ26,Song26,Companion} do: additions, multiplications, divisions, square roots and comparisons.
Those works also draw real random numbers at unit cost; we draw only fair random bits, and each counts as one operation. One call of a barrier
oracle counts as one operation; it returns the gradient and the Hessian of one block barrier at one point.
For a barrier that is built from logarithms, exponentials or real powers this includes the exact values of
these functions, and \autoref{sec:apps} says for every application which functions occur. Outside the oracle
the algorithms evaluate no such function: the smallest integer $j$ with $2^j\ge t$ is found by doubling. A
matrix of order $n$ is inverted in time $n^{\omega+o(1)}$ \cite{BH74}. An \emph{inversion} is the inversion of
one symmetric positive definite matrix of order $O(n)$ together with $O(1)$ products of matrices with $O(n)$
rows and columns, and the \emph{further time per inversion} is everything else. The symbol $\Otil$ hides a
power of $\log(2n)$, besides the constants of \autoref{def:model}; in particular it hides no factor that
depends on $\delta$, $R$ or $L$. The proofs do not use the value of $\omega$.

\begin{theorem}[Compact-block programs with logarithmically many inversions]\label{thm:main}
Consider a compact-block program \eqref{eq:model} as in \autoref{def:model}, and let
$0<\delta\le\frac12$. One can compute a $\delta$-solution (\autoref{def:sol}) in expected time
\[
O\Big(\big(n^{\omega+o(1)}+\Otil(n^2)\big)\,\log\frac n\delta\Big),
\]
with $O(\log(n/\delta))$ inversions. More precisely, the algorithm returns a point $x$ and a point $x^0$ in the
interior of $K$ and a number $\kappa\in[0,\frac\delta4]$ with
\begin{equation}\label{eq:signed}
c^\top x\le\OPT+LR\,\delta\qquad\text{and}\qquad Ax-b=-\kappa\,(b-Ax^0).
\end{equation}
These relations hold with certainty; only the running time is random.
\end{theorem}

The number $\kappa$ has a simple meaning. The algorithm adds one artificial variable to the program, whose
column makes the point $x^0$ near the analytic centres feasible; $\kappa$ is the final value of this variable. So
the error in the equations has a known direction, and it can be corrected afterwards in some applications. The
proof is in \autoref{sec:path}, where \autoref{thm:detail} gives the number of steps and the sizes of the
matrices explicitly.

\subsection{Applications}\label{sec:introapps}

To apply \autoref{thm:main} to losses one needs a barrier with an approximate centre for every loss. We give them
for thirteen families of functions (\autoref{tab:blocks}): a \emph{block} for a function is a compact convex set of
bounded dimension, with an explicit barrier, in which the smallest value over every score in a given compact set
is exactly the value of the function. No loss is replaced by an approximation. \autoref{thm:erm} then solves
\eqref{eq:erm} over a box, with a convex regularizer of every coordinate, to any additive accuracy $\delta$, and
returns a point of the box. The main example is logistic regression with an elastic net penalty. It takes
$O(\log((m+p)(1+\Delta/\delta)))$ inversions of matrices of order $m$, where $\Delta$ is polynomial in the size of
the data, and $\Otil((m+p)^2)$ further time per inversion; the matrices do not grow with $1/\delta$
(\autoref{cor:logistic}). Softmax, Poisson, Huber, hinge and quantile losses and entropy regularizers are treated
in the same way (\autoref{cor:losses}). For regression with the loss $|\cdot|^{\mathsf q}$, $\mathsf q>1$ real, the
known direction of the error in \eqref{eq:signed} removes the box and gives a relative error $1+\delta$ over all
$\vartheta\in\R^p$, with a number of inversions that depends on $\mathsf q$ only through $\log\mathsf q$ (\autoref{cor:power}). Second-order cone programs and convex quadratically constrained programs
with cones of bounded dimension are compact-block programs after a truncation (\autoref{cor:socp}).
\autoref{tab:results} lists the results.

\begin{table}[t]
\caption{The main results. Here $n$ is the total number of variables, $\delta$ the accuracy, $m$ the number of samples
and $p$ the number of parameters; $C$ is a given matrix, and $F$ acts on small blocks of coordinates. An inversion
is the inversion of one positive definite matrix with $O(1)$ matrix products.}\label{tab:results}
\centering\small
\begin{tabular}{@{}lp{0.68\linewidth}@{}}
\toprule
result & statement\\
\midrule
\autoref{thm:main} & Compact-block programs with $n$ variables and approximate analytic centres:
  $O(\log(n/\delta))$ inversions and $\Otil(n^2)$ further expected time per inversion.\\
\autoref{thm:solver} & Solver for $z=CF(z)+h$ with $\norm C\le1$ and block-separable nonexpansive $F$, under
  the two-point inequality \eqref{eq:star-intro} and a bound $O(n)$ on the size of the solution: $\Otil(n^2)$ expected time.\\
\autoref{lem:cone}, \autoref{prop:order} & The curvature of the equation of a step is at least $(1+\norm a)^{-2}/\mu$ at the
  point $a$, for a cone with a barrier of degree $\mu$ in a normalized frame; the order $1/\mu$ is optimal.\\
\autoref{thm:mirror}, \autoref{prop:circular} & A smooth, strictly convex cone has a smooth, strictly convex mirror map that
  is dominated by the curvature if and only if it is circular.\\
\autoref{thm:erm} & Empirical risk minimization over a box with explicit blocks: additive error $\delta$,
  matrices of order $O(m+p)$.\\
\autoref{cor:logistic}, \autoref{cor:losses} & Logistic, softmax, Poisson, power, and piecewise linear-quadratic
  losses; elastic net and entropy regularizers.\\
\autoref{cor:power} & Regression with the loss $|\cdot|^{\mathsf q}$, real $\mathsf q>1$, without a box: relative error $1+\delta$ with
  $O(\log(m\mathsf q/\delta))$ inversions.\\
\autoref{cor:socp} & Second-order cone and quadratically constrained programs with cones of bounded dimension.\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Background: long steps for linear programs}\label{sec:background}

\paragraph{The central path.} Let $\phi=\sum_i\phi_i$, and suppose in this subsection that some
feasible point lies in the interior of $K$. For a parameter $\tau>0$, the \emph{$\tau$-centre} of
\eqref{eq:model} is the minimizer of $c^\top x+\tau\phi(x)$ over the feasible points. It is the unique
feasible point $x$ in the interior of $K$ for which
\begin{equation}\label{eq:centre-intro}
s=c-A^\top y\qquad\text{and}\qquad s=-\tau\,\nabla\phi(x)
\end{equation}
hold for some $y\in\R^d$. The first condition is linear in the pair $(x,s)$; the second is nonlinear and
block-separable. At the $\tau$-centre, $c^\top x-\OPT\le\tau\sum_i\nu_i$ \cite{NN94}. A path-following
method moves from a point near the $\tau$-centre to a point near the $\tau'$-centre for a smaller
$\tau'$, and repeats. The classical step is one Newton step for \eqref{eq:centre-intro}. It is guaranteed to
work when $\tau'=(1-\Theta(1/\sqrt n))\,\tau$, so there are about $\sqrt n\log(1/\delta)$ steps
\cite{Renegar88,NN94}.

\paragraph{The equation of a long step.} The methods of \cite{JKZ26,Song26} decrease the parameter by the
constant factors $0.909$ \cite[Lemma~4.2]{JKZ26} and $0.95$. One Newton step cannot make such a step. In its
place the next centre is computed to high accuracy from its nonlinear equations, in the following form. Let
$K=\R^n_{\ge0}$ and $\phi(x)=-\sum_i\log x_i$, let $(x,s)$ be the $\tau$-centre, so that $x_is_i=\tau$,
and let $(x',s')$ be the unknown $\tau'$-centre. Measure the new point in units of the old one,
entrywise:
\[
\xi=\frac{x'}{x},\qquad\sigma=\frac{x\,s'}{\tau'},\qquad\text{so that }\xi_i\sigma_i=1\text{ for all }i.
\]
A positive pair of numbers with product $1$ is determined by its difference: if $a=\xi-\sigma$, then
$\xi+\sigma=\sqrt{a^2+4}$. So the single vector $a\in\R^n$ determines the new centre. The linear
conditions say that $\xi-\one$ lies in the subspace $\ker(A\diag(x))$ and $\sigma-(\tau/\tau')\one$ in its
orthogonal complement. Let $Q$ and $P$ be the orthogonal projections onto these two subspaces. Substitute
$\xi=\frac12(\sqrt{a^2+4}+a)$ and $\sigma=\frac12(\sqrt{a^2+4}-a)$ into $P(\xi-\one)=0$ and
$Q(\sigma-(\tau/\tau')\one)=0$, and add the two equations:
\begin{equation}\label{eq:jkz}
a=C\sqrt{a^2+4}+h,\qquad C=Q-P,\qquad h=2P\one-2\frac{\tau}{\tau'}\,Q\one,
\end{equation}
with the square root taken entrywise. The reflection $C$ is available after one inversion. A randomized
coordinate method solves \eqref{eq:jkz} in expected time $O(n^2\log^4n)$ \cite[Theorem~2.2]{JKZ26} or
$O(n^2\log n)$ \cite[Lemma~3.15]{Song26}.

\paragraph{Why the scalar equation can be solved fast.} The map $a\mapsto C\sqrt{a^2+4}+h$ is
nonexpansive but not a contraction: the derivative $a_i/\sqrt{a_i^2+4}$ of the scalar map tends to
$\pm1$ as $|a_i|$ grows. What is left is the \emph{curvature}
\begin{equation}\label{eq:scalar-curv}
1-\Big(\frac{a_i}{\sqrt{a_i^2+4}}\Big)^2=\frac4{a_i^2+4}.
\end{equation}
Its inverse can be of order $n^2$ in one coordinate, but for a step of constant ratio $\norm a_1=O(n)$, and then
the sum of the inverses over all coordinates is also only $O(n^2)$. A coordinate method that visits coordinate $i$
with a frequency proportional to $(1+|a_i|)^2$ therefore needs $\Otil(n^2)$ coordinate steps, and data
structures make a step cost $\Otil(1)$ amortized time. The solution $a$ is unknown, so the methods use the
current iterate $z$ in its place, and they control the difference with a \emph{mirror map}: a convex function
$\psi$ of one variable with
\begin{equation}\label{eq:scalar-mirror}
\psi''(t)=\frac1{(2+|t|)^2}\ \le\ \frac1{t^2+4}
\end{equation}
(in \cite{Song26}, up to constant factors). The iterate moves in the variable $\psi'(z_i)$, and the progress is
measured by the Bregman divergence of $\psi$ between $a$ and $z$. Inequality \eqref{eq:scalar-mirror} says that the
mirror map is no more curved than the equation.

The companion paper \cite{Companion} extends this method to monotone linear complementarity problems and convex
quadratic programs. It covers some instances of \eqref{eq:erm} by reduction (\autoref{sec:compare}). Its barrier
is always the logarithm of a coordinate, and it states a long step for general blocks as an open problem.

\subsection{Two obstacles}\label{sec:obstacles}

For blocks, the equation generalizes without change. Choose a block-diagonal change of variables, a
\emph{frame}. In the frame, the nonlinear condition of \eqref{eq:centre-intro} at the target $\tau'$
becomes $\sigma_i=-\nabla g_i(\xi_i)$ for a scaled barrier $g_i$. The difference $a_i=\xi_i-\sigma_i$
again determines the pair, through the proximal map of $g_i$, and the sum is
$\xi_i+\sigma_i=F_i(a_i)$ with the \emph{reflected proximal map} $F_i=2\prox_{g_i}-\mathrm{id}$. The
$\tau'$-centre is the unique solution of
\begin{equation}\label{eq:block-intro}
a=CF(a)+h
\end{equation}
with the same reflection $C=Q-P$ (\autoref{thm:fp}). For optimization over cones, Pereira and Goulart
\cite{PG26} describe the centres in this way; barrier-based smoothings of the cone projection go back to Chua
and Li \cite{CL13}. The matrix that takes the place of \eqref{eq:scalar-curv} is the \emph{curvature}
$B_i(a_i)=I-F_i'(a_i)^\top F_i'(a_i)\succeq0$. Solving \eqref{eq:block-intro} fast meets two obstacles.

\paragraph{Obstacle 1: the curvature of a compact block can decay like the inverse fourth power.}
The scalar argument needs that $B_i(a_i)$ is at least a positive multiple of $(1+\norm{a_i})^{-2}I$,
with a factor that depends only on the barrier parameter. For compact blocks this is false. Consider
the triangle of \autoref{fig:triangle}, with the barrier
\begin{equation}\label{eq:triangle}
\phi_\ell(x)=-\log(1+x_1)-\log\Big(1-\frac{x_1}\ell+x_2\Big)-\log\Big(1-\frac{x_1}\ell-x_2\Big),
\qquad\ell\ge2,
\end{equation}
whose parameter is $3$ for every $\ell$. In the frame of the point $0$, there is a point $a$ with
$2\ell\le\norm a\le4\ell$ at which the smallest eigenvalue of the curvature is less than $4\ell^{-4}$
(\autoref{prop:triangle}). A long thin block has very different widths at its base and at its tip, and a frame that
is chosen at one point of the block does not see the tip.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.05cm,y=1.05cm]
  \fill[hair!30] (-1,1.25) -- (4,0) -- (-1,-1.25) -- cycle;
  \draw[curve,ink] (-1,1.25) -- (4,0) -- (-1,-1.25) -- cycle;
  \draw[axis] (-1.5,0) -- (4.9,0) node[lab,below left]{$x_1$};
  \draw[axis] (0,-1.5) -- (0,1.7) node[lab,below left]{$x_2$};
  \node[dot=cblue] (o) at (0,0) {};
  \node[dot=corange] (tip) at (3.75,0) {};
  \node[lab,anchor=east] at (-1.25,-0.6) {frame point $0$};
  \draw[ink2,line width=0.4pt] (-1.25,-0.6) -- (-0.08,-0.05);
  \draw[<->,ink2,line width=0.5pt] (0.22,-0.93) -- (0.22,0.93);
  \node[note,anchor=west] at (0.28,0.5) {width $2$};
  \node[lab,anchor=south] at (3.95,0.62) {$(\ell-\frac1\ell,\,0)$};
  \draw[ink2,line width=0.4pt] (3.9,0.6) -- (3.77,0.14);
  \node[note,anchor=north west] at (3.55,-0.42) {width $2/\ell^2$};
  \draw[ink2,line width=0.4pt] (3.9,-0.42) -- (3.76,-0.09);
  \node[lab,anchor=east] at (-1.08,0.9) {$x_1=-1$};
  \node[lab,anchor=south west] at (0.75,0.9) {$x_2=1-x_1/\ell$};
\end{tikzpicture}
\caption{The triangle of \eqref{eq:triangle} for $\ell=4$. At the frame point its width in the direction
of $x_2$ is $2$. At the point $(\ell-1/\ell,0)$ the width is $2/\ell^2$, so the Hessian of the barrier in
this direction is larger by the factor $\ell^4$, while the point is at distance about $3\ell$ in the
coordinates of the equation.}\label{fig:triangle}
\end{figure}

\paragraph{Obstacle 2: there is no mirror map.} Suppose that the curvature were of the right order. The
scalar analysis still needs a convex function $\psi$ on the block whose Hessian is dominated by the
curvature everywhere, as in \eqref{eq:scalar-mirror}. In one dimension every positive function is a second
derivative, so a mirror map exists as soon as the curvature is known. In higher dimension the curvature
need not be the Hessian of a function, but a mirror map only needs a Hessian that lies below it, up to a constant
factor. The next theorem says that for a smooth and strictly convex cone even this is impossible, unless the cone is
circular.

\begin{theorem}[No universal mirror map]\label{thm:mirror}
Let $\cK\subseteq\R^{n_0}$, $n_0\ge3$, be a proper cone whose boundary is a $C^1$ hypersurface away from
the origin and whose proper nonzero faces are rays. Let $g$ be a self-concordant, logarithmically
homogeneous barrier for $\cK$, and let $B(a)=I-F'(a)^\top F'(a)$ with $F=2\prox_g-\mathrm{id}$. Suppose
that there are a strictly convex function $\psi\in C^2(\R^{n_0})$ and a number $c_\psi$ with
\[
\psi''(a)\preceq c_\psi\,B(a)\qquad\text{for all }a\in\R^{n_0} .
\]
Then $\cK$ is a circular cone: there is a vector $\varpi$ in the interior of the dual cone such that
$\{v\in\cK:\ip\varpi v=1\}$ is a Euclidean ball with centre on the ray of $\varpi$.
\end{theorem}

The reason is that such a $\psi$ grows linearly, and its growth rate must be a linear function on the cone and
on the negative dual cone; this forces a rotational symmetry. Conversely, every circular cone has such a function,
even of class $C^\infty$, for each of its barriers (\autoref{prop:circular}). The cone over the unit ball of the $\ell_4$ norm in the plane
has none in any frame. \autoref{sec:mirror} says what the theorem excludes: one fixed mirror map with the
inequality on which the scalar analysis rests, but not potentials of another kind.

\subsection{Two ideas}\label{sec:ideas}

\paragraph{Idea 1: homogenize every block.} Replace the block $K_i$ by the cone
$\hK_i=\{(\theta x,\theta):x\in K_i,\ \theta\ge0\}$ over $K_i\times\{1\}$, add the \emph{height} $\theta_i$
as a variable, and add the linear equation $\theta_i=1$. The problem is the same. The cone has the barrier
$\Phi_i(u,\theta)=7\,[\phi_i(u/\theta)-4\nu_i\log\theta]$, which is self-concordant and logarithmically
homogeneous of degree $\mu_i=28\,\nu_i$ (\autoref{lem:homog}). For such a barrier the curvature has the right
order at every point, with a constant that depends only on the degree.

\begin{lemma}[Cone estimates]\label{lem:cone}
Let $g$ be a self-concordant, logarithmically homogeneous barrier of degree $\mu$ for a proper cone
$\cK\subseteq\R^{n_0}$, and let $e$ be an interior point of $\cK$ with $g''(e)=I$. For $a\in\R^{n_0}$ put
$\xi=\prox_g(a)$, $\sigma=-\nabla g(\xi)$ and $H=g''(\xi)$, so that $a=\xi-\sigma$, and let
$B(a)=I-F'(a)^\top F'(a)$ with $F=2\prox_g-\mathrm{id}$. Then
\begin{equation}\label{eq:cone}
\norm{H^{-1/2}}_2\le\ip e\xi,\qquad\norm{H^{1/2}}_2\le\ip e\sigma,\qquad
B(a)\ \succeq\ \frac{1}{\mu\,(1+\norm a_2)^2}\;I .
\end{equation}
Moreover
\begin{equation}\label{eq:coneweak}
B(a)\ \succeq\ \frac{4}{2+\mu\,(\norm a_2^2+2\mu)}\;I ,
\end{equation}
and the smallest eigenvalue of $B(a)$ is at most $4/(4+\norm a_2^2/\mu)$.
\end{lemma}

The first two bounds say that the two halves $\xi$ and $\sigma$ of the solution control the Hessian from both
sides. They come from the behaviour of a homogeneous barrier along rays, and they give \eqref{eq:coneweak}. For
bounded $\norm a$ this loses a factor $\mu$, which a comparison of Hessians by Bregman divergences removes. The order $1/\mu$ in the third bound is
optimal (\autoref{prop:order}), and the triangle shows that homogeneity cannot be dropped. The equations
$\theta_i=1$ enter only the matrix $C$ and the vector $h$ of \eqref{eq:block-intro}. The proximal point $\xi_i$
ranges over the whole cone, also over heights far from $1$, and this is why the tip of the triangle is no longer
special. Homogeneity also bounds the solution: for a step that halves $\tau$ it has
$\sum_i\norm{a_i}_2\le3.2\,N$, where $N$ is the sum of the degrees (\autoref{lem:root}).

\paragraph{Idea 2: adaptive radii in place of a mirror map.} The mirror map of the scalar solver scales
the step of coordinate $i$ by about $(1+|z_i|)^2$, and it supplies the potential that measures progress.
We do both with Euclidean geometry and one extra number per block, a \emph{radius} $\rad_i$, which is a
power of two (\autoref{fig:radii}). In expectation block $i$ moves in the direction of its negative residual,
by a multiple of $\rad_i^2$, and its contribution to the potential is the squared distance
$\norm{z_i-a_i}^2/(2\rad_i^2)$ to the unknown solution, corrected by two terms for radii that are too
small or too large. A radius doubles when the iterate of its block leaves the ball of this radius, and a
radius of at least four times the norm of its iterate is halved at random times. The radii obey a
budget: at most $DM/\rad$ blocks may have radius $\rad$, where $M$ bounds $\sum_i\norm{a_i}$ and $D$ is
a constant; when too many blocks have the same radius, they are halved together with their radii. No function has
to be integrated. The price is an analysis in which the radii are part of the state. It uses the equation only
through one inequality at the solution, and this gives a solver for an abstract equation, which does not know
about barriers. \autoref{tab:solvers} compares the two solvers.

\begin{table}[t]
\caption{The solver for linear programs and the solver of this paper. The unknown is $a$, the iterate is $z$, and $i$ is
a coordinate on the left and a block on the right.}\label{tab:solvers}
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
 & linear programs \cite{JKZ26,Song26} & this paper\\
\midrule
barrier & $-\log\xi_i$ & self-concordant and homogeneous, on a cone\\
map $F_i$ & $\sqrt{a_i^2+4}$ & reflected proximal map $2\prox_{g_i}-\mathrm{id}$\\
curvature & $4/(a_i^2+4)$ & at least $(1+\norm{a_i})^{-2}/\mu_i$ (\autoref{lem:cone})\\
scale of the steps & $(2+|z_i|)^2$, from a mirror map & $\rad_i^2$, with a stored radius $\rad_i$\\
measure of progress & Bregman divergence & distance in units of the radii, with two corrections\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.6cm,y=0.6cm]
\begin{scope}
  \foreach \j/\lbl in {0/1,1/2,2/4,3/8,4/16}{
    \draw[guide] (0.3,\j) -- (9.7,\j);
    \node[note,anchor=east] at (0.25,\j) {$\lbl$};
  }
  \draw[axis] (0.3,-1.25) -- (0.3,5.2);
  \node[note,anchor=south west] at (0.42,4.75) {norm (logarithmic scale)};
  \draw[axis] (0.3,-1.25) -- (10.1,-1.25);
  \node[note,anchor=north east] at (10.1,-1.35) {block $i$};
  \foreach \x/\ya/\yz/\yr in {1/-0.6/-0.85/0, 2/-0.25/-0.5/0, 3/0.55/0.3/1, 4/1.4/1.65/2, 5/2.6/2.2/3,
                              6/3.5/3.35/4, 7/-0.45/-0.3/0, 8/3.8/2.85/3, 9/0.35/0.8/3}{
    \draw[ink2,line width=0.4pt] (\x,-1.25) -- (\x,\yr);
    \draw[curve,ink] (\x-0.3,\yr) -- (\x+0.3,\yr);
    \node[dot=corange] at (\x-0.11,\ya) {};
    \node[dot=cblue] at (\x+0.11,\yz) {};
  }
  \draw[->,cblue,line width=0.6pt] (8.45,2.9) -- (8.45,3.75);
  \draw[->,ink2,line width=0.6pt] (9.45,2.9) -- (9.45,2.15);
  \node[note,anchor=west,align=left] at (10.0,3.7) {iterate exceeds its\\radius: double};
  \draw[ink2,line width=0.3pt] (8.55,3.6) -- (10.0,3.7);
  \node[note,anchor=west,align=left] at (10.0,1.9) {$\norm{z_i}\le\rad_i/4$: halve\\at a random time};
  \draw[ink2,line width=0.3pt] (9.55,2.4) -- (10.0,1.95);
  \node[dot=corange] at (0.8,-2.55) {}; \node[note,anchor=west] at (0.95,-2.55) {$\norm{a_i}$ (unknown)};
  \node[dot=cblue] at (5.2,-2.55) {}; \node[note,anchor=west] at (5.35,-2.55) {$\norm{z_i}$};
  \draw[curve,ink] (7.3,-2.55) -- (7.9,-2.55); \node[note,anchor=west] at (8.0,-2.55) {radius $\rad_i$};
\end{scope}
\begin{scope}[xshift=9.9cm]
  \node[note,anchor=south west] at (-1.6,4.75) {schematic: at most $DM/\rad$ blocks of radius $\rad$};
  \foreach \j/\lbl/\cap in {0/1/6.4, 1/2/3.2, 2/4/1.6, 3/8/0.8, 4/16/0.4}{
    \node[note,anchor=east] at (-0.1,\j) {$\rad=\lbl$};
    \fill[hair!55] (0,\j-0.22) rectangle (\cap,\j+0.22);
    \draw[ink2,line width=0.4pt] (\cap,\j-0.34) -- (\cap,\j+0.34);
  }
  \fill[cblue!75] (0,-0.22) rectangle (3.0,0.22);
  \fill[cblue!75] (0,0.78) rectangle (1.0,1.22);
  \fill[cblue!75] (0,1.78) rectangle (1.0,2.22);
  \fill[corange!85] (0,2.78) rectangle (1.3,3.22);
  \fill[cblue!75] (0,3.78) rectangle (0.3,4.22);
  \draw[->,corange,line width=0.6pt] (1.5,2.9) .. controls (2.3,2.7) and (2.3,2.25) .. (1.75,2.08);
  \node[note,anchor=west,align=left] at (2.5,2.7) {overflow: halve $z_i$\\and $\rad_i$ in the bucket};
  \node[note,anchor=west] at (0,-1.3) {capacity (grey), occupancy (colour)};
\end{scope}
\end{tikzpicture}
\caption{Adaptive radii. Left: every block has an unknown solution norm $\norm{a_i}$, an iterate norm
$\norm{z_i}$ and a dyadic radius $\rad_i\ge\max\{1,\norm{z_i}\}$. The weight of the block is
$\rad_i^2+\norm{r_i}^2$, where $r$ is the residual, and its expected step is $-\rad_i^2r_i$ up to a common factor. A radius
doubles when the iterate leaves its ball, and a radius of at least $2$ and at least four times the norm
of its iterate is halved at random times. Right (a schematic, not the state of the left panel): the
radii obey a budget. A bucket with more than $DM/\rad$ blocks of radius $\rad$ is cleaned up: its
iterates and radii are halved. The budget keeps $\sum_i\rad_i^2=O(M^2)$ and $\sum_i\rad_i=O(M\log M)$,
which bound the number of steps and the work of the data structures.}\label{fig:radii}
\end{figure}

\begin{theorem}[Solver with adaptive radii]\label{thm:solver}
Let $\R^n=\R^{n_1}\times\dots\times\R^{n_m}$ with $1\le n_i\le n_{\max}$, and let
\[
G(z)=z-CF(z)-h,
\]
where $C\in\R^{n\times n}$ has $\norm C_2\le1$, $h\in\R^n$, and $F(z)=(F_1(z_1),\dots,F_m(z_m))$ with
nonexpansive maps $F_i:\R^{n_i}\to\R^{n_i}$. Suppose that:
\begin{enumerate}
\item[(a)] $G$ has a root $a$ with $\sum_{i=1}^m\norm{a_i}_2\le M$, where $m\le M=O(n)$ and $M$ is given;
\item[(b)] for a given constant $c_0\in(0,1]$ and every $z\in\R^n$,
\begin{equation}\label{eq:star-intro}
\ip{G(z)}{z-a}\ \ge\ \frac12\norm{G(z)}_2^2+c_0\sum_{i=1}^m
\frac{\norm{z_i-a_i}_2^2}{(1+\norm{z_i}_2)(1+\norm{a_i}_2)} ;
\end{equation}
\item[(c)] a deterministic procedure computes $F_i(z_i)$ for $\norm{z_i}_2\le8192\,M$ up to an absolute
error $\zeta'\in(0,\frac12]$ in time polylogarithmic in $n$ and $1/\zeta'$.
\end{enumerate}
Then for every $\varepsilon\in(0,1]$ with $\log(1/\varepsilon)=O(\log(2n))$ one can compute $z\in\R^n$ with
\[
\norm{G(z)}_2\le\varepsilon
\]
in expected time $\Otil(n^2)$, given $C$, $h$, $M$, $c_0$ and $\varepsilon$. More precisely, the algorithm
also returns $\hw\in\R^n$ with $\norm{\hw-F(z)}_2\le\varepsilon/4$ and
$\norm{z-C\hw-h}_2\le\varepsilon/2$, and every block of $z$ has norm at most $4096\,M$. These properties
of the output hold with certainty.
\end{theorem}

Inequality \eqref{eq:star-intro} is the block form of the relative strong monotonicity of \cite{JKZ26}, and it is
needed only at the root. For a product of cones with barriers of degree at most $\mu_{\max}$, in a frame as in \autoref{lem:cone}, it holds
with $c_0=1/(2\mu_{\max})$ (\autoref{prop:star}). The solver uses neither monotonicity of $F$ nor
symmetry of $C$ nor any bound on $h$. The proof is in \autoref{sec:solver} (the algorithm and its potential)
and \autoref{sec:impl} (the data structures).

\subsection{Scope and organization}\label{sec:scope}

\paragraph{Scope.} The bounds are asymptotic, in exact real arithmetic with unit-cost oracles, and the constants
are very large. For a very small instance, two blocks with $\nu_i=2$, a step calls the solver with a horizon of
$T=6.1\cdot10^{23}$ iterations (\autoref{tab:stage}), and for $m\le1000$ blocks with $\nu_i=1$ the horizon is between
$1.6\cdot10^{22}m^2$ and $3.4\cdot10^{22}m^2$. In our runs on instances of the first size only a
fraction of order $10^{-14}$ of the iterations changes the state (Appendix~\ref{app:numerics}); the others can be
skipped without a change of the law (\autoref{rem:skip}). One evaluation of a block map can take several $10^4$
Newton steps. \autoref{thm:main} is a statement about exponents.

\paragraph{Organization.} \autoref{fig:roadmap} shows how the results depend on each other.
Sections~\ref{sec:prelim} to~\ref{sec:geometry} contain the notation, the equation and the geometry.
Sections~\ref{sec:solver} and~\ref{sec:impl} present the solver; they use from the other sections only the
hypotheses of \autoref{thm:solver}. \autoref{sec:path} follows the central path and proves \autoref{thm:main}.
\autoref{sec:apps} contains the applications and a comparison with other work, \autoref{sec:mirror} treats mirror
maps, \autoref{sec:numerics} summarizes numerical checks, and \autoref{sec:open} discusses related work and open
problems.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  every node/.style={font=\footnotesize,text=ink},
  box/.style={draw=hair,line width=0.6pt,rounded corners=2pt,inner xsep=6pt,inner ysep=5pt,align=center},
  main/.style={box,draw=ink2,line width=0.8pt},
  dep/.style={->,ink2,line width=0.5pt},
  x=1cm,y=1cm]
\node[box,text width=4.0cm] (hom) at (0,3.9) {homogenization\\(\autoref{lem:homog})};
\node[box,text width=4.0cm] (cone) at (5.1,3.9) {cone estimates\\(\autoref{lem:rays}, \autoref{lem:cone})};
\node[box,text width=4.0cm] (fp) at (10.2,3.9) {block fixed-point equation\\(\autoref{thm:fp})};
\node[box,text width=4.0cm] (prox) at (0,2.5) {block evaluations\\(\autoref{lem:proxeval})};
\node[box,text width=4.0cm] (star) at (5.1,2.5) {two-point inequality\\(\autoref{prop:star})};
\node[box,text width=4.0cm] (root) at (10.2,2.5) {bound on the solution\\(\autoref{lem:root})};
\node[box,text width=4.0cm] (init) at (0,1.1) {start and rounding\\(\autoref{lem:refine}--\ref{lem:init}, \autoref{lem:round})};
\node[box,text width=4.0cm] (step) at (5.1,1.1) {one stage\\(\autoref{lem:stage})};
\node[main,text width=4.0cm] (solver) at (10.2,1.1) {\autoref{thm:solver}\\solver with adaptive radii};
\node[main,text width=4.0cm] (main) at (0,-0.3) {\autoref{thm:main}\\compact-block programs};
\node[box,text width=4.0cm] (drift) at (5.1,-0.3) {drift and horizon\\(\autoref{prop:drift}, \autoref{prop:horizon})};
\node[box,text width=4.0cm] (impl) at (10.2,-0.3) {row caches, sampler, coupling\\(\autoref{lem:rows}--\ref{lem:shadow})};
\node[main,text width=4.0cm] (erm) at (0,-1.7) {\autoref{thm:erm}\\losses and regularizers};
\node[main,text width=4.0cm] (mir) at (10.2,-1.7) {\autoref{thm:mirror}, \autoref{prop:circular}\\mirror maps};
\node[box,text width=4.0cm] (blk) at (5.1,-1.7) {blocks and centres\\(\autoref{prop:blocks}, \autoref{lem:tilt})};
\draw[dep] (main) -- (erm);
\draw[dep] (blk) -- (erm);
\draw[dep] (cone) -- (star);
\draw[dep] (cone.south west) -- (prox.north east);
\draw[dep] (cone.south east) -- (root.north west);
\draw[dep] (fp) -- (root);
\draw[dep] (hom.west) -- ++(-0.35,0) |- (init.west);
\draw[dep] (hom.south east) -- (step.north west);
\draw[dep] (prox.south east) -- ($(step.north west)+(0.5,0)$);
\draw[dep] (star) -- (step);
\draw[dep] (root.south west) -- (step.north east);
\draw[dep] (solver) -- (step);
\draw[dep] (drift.north east) -- (solver.south west);
\draw[dep] (impl) -- (solver);
\draw[dep] (step.south west) -- (main.north east);
\draw[dep] (init) -- (main);
\end{tikzpicture}
\caption{How the results depend on each other. An arrow means that the result at its tail is used in
the proof of the result at its head. \autoref{thm:solver} has the two-point inequality and the bound on
the solution as hypotheses; they are supplied where the theorem is applied, in the stage.
\autoref{thm:mirror} is independent of the other results: it explains why the solver uses no mirror
map. The corollaries of \autoref{sec:apps} follow from \autoref{thm:main} and \autoref{thm:erm}.}\label{fig:roadmap}
\end{figure}

\section{Preliminaries}\label{sec:prelim}

This section fixes the notation, defines self-concordant barriers, and states the few facts about them
that the paper uses. The facts are standard \cite{NN94}. We need them in a precise form: with explicit
constants, for functions with a quadratic term added, and at points far from any central path. Their
proofs are short and are given in Appendix~\ref{app:barrier}.

\begin{table}[t]
\caption{Notation.}\label{tab:notation}
\centering\small
\begin{tabular}{@{}lp{0.76\linewidth}@{}}
\toprule
$n$, $m$, $n_i$, $d$ & total dimension, number of blocks, dimension of block $i$, number of rows of $A$\\
$K_i$, $\phi_i$, $\nu_i$, $x_i^{\mathrm c}$, $x_i^0$ & block, its barrier, a bound on its parameter, the given
  approximate centre, the refined centre\\
$R$, $L$, $\delta$, $\OPT$ & bound on $\norm x_2$ over $K$, bound on $\norm c_2$, accuracy, optimal value\\
\addlinespace
$\hK_i$, $\Phi_i$, $\mu_i$, $N$ & cone over $K_i\times\{1\}$, its barrier, its degree $28\nu_i$, sum of the
  degrees\\
$(u_i,\theta_i)$, $\kappa$ & a point of $\hK_i$ with height $\theta_i$; the artificial variable\\
$\tau$, $s$, $y$, $\beta$ & path parameter, dual slack, multipliers, centrality tolerance $\frac1{10}$\\
\addlinespace
$S$, $e$, $g$ & frame (block-diagonal matrix), frame point, barrier in the frame\\
$\xi$, $\sigma$, $a$, $w$ & point and slack in the frame; their difference $\xi-\sigma$ and sum
  $\xi+\sigma$\\
$F$, $B$ & reflected proximal map $2\prox_g-\mathrm{id}$; curvature $I-F'^\top F'$\\
$P$, $Q$, $C$, $h$, $G$ & orthogonal projections, $C=Q-P$, offset, residual map $G(z)=z-CF(z)-h$\\
$c_0$, $\cW(z,a)$ & curvature constant; weighted squared distance of \eqref{eq:star}\\
\addlinespace
$z$, $\rad_i$, $\hw$, $r$, $W_i$ & iterate, radii, cached values of $F(z)$, cached residual $z-C\hw-h$,
  weights $\rad_i^2+\norm{r_i}^2$\\
$M$, $D$, $\Lambda$, $\gamma$, $J$, $\lambda$, $T$ & bound on $\sum_i\norm{a_i}$; constants and horizon of
  the solver (\autoref{tab:const})\\
$\Pi$, $\Upsilon$, $\cV$, $\cV_*$, $U_k$ & the two parts of the potential, the potential, its target
  value, number of cleanup changes in iteration $k$\\
$\varepsilon$, $\zeta$ & accuracy of the solver; accuracy of the evaluations of $F$\\
$E$, $\widehat E$, $Y$, $V$ & $\norm r^2$, its estimate, depth of the sampling tree, sign vectors per node\\
$\chi$, $\Omega$ & cost scale $\delta/(10LR)$ of the lifted problem; bound on $\norm{H^{1/2}}$ and
  $\norm{H^{-1/2}}$ for the block Hessians $H$ in the frame at the proximal point of the output of the solver\\
$\psi$, $c_\psi$ & a mirror map and its domination constant (Sections~\ref{sec:obstacles}
  and~\ref{sec:mirror})\\
\addlinespace
$f_i$, $X_i$, $o_i$, $\vartheta$, $p$ & loss or regularizer, features, offset, parameters, their number\\
$x^{\mathrm s}$, $x^{\mathrm v}$, $\mathsf E_i$ & score and value of a point $x$ of a block; score matrix,
  $x^{\mathrm s}=\mathsf E_ix$\\
$\mathsf t$, $\mathsf v$, $\mathsf w$, $\mathsf U$, $\mathsf T$ & in \autoref{sec:apps}: score, value, auxiliary
  variable, bounds on the value and on the score\\
$\mathcal F$, $\mathcal X$, $\Delta$, $\Delta_0$ & objective and box of \eqref{eq:ermreg}; scale of the data in
  \autoref{thm:erm}, and the computable scale \eqref{eq:scale}\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Conventions.} \autoref{tab:notation} collects the notation. A norm without a subscript is the
Euclidean norm of a vector or the spectral norm of a matrix, and $\lambda_{\min}$ is the smallest
eigenvalue of a symmetric matrix. A vector $z\in\R^n$ has blocks $z_i\in\R^{n_i}$, and a map $F$ is
\emph{block-separable} if $F(z)=(F_1(z_1),\dots,F_m(z_m))$. Statements about one block or one cone are
made in $\R^{n_0}$. The letter $t$ stands for a real number whose meaning is local, and sans-serif
letters are abbreviations that are local to one statement and its proof; in \autoref{sec:apps} they are
the coordinates and parameters of a block. For a function $\phi$ of class
$C^3$ we write $\nabla\phi(x)$ and $\phi''(x)$ for the gradient and the Hessian, and $\phi''(x)[v,v]$,
$\phi'''(x)[v_1,v_2,v_3]$ for the second and third differentials as multilinear forms. Where
$\phi''(x)\succ0$, the \emph{local norms} at $x$ are
\[
\norm v_x=\big(v^\top\phi''(x)\,v\big)^{1/2},\qquad\dnorm vx=\big(v^\top\phi''(x)^{-1}v\big)^{1/2},
\]
so that $|\ip{v'}v|\le\dnorm{v'}x\norm vx$. The function is named when it is not clear from the context.
A \emph{proper cone} $\cK\subseteq\R^{n_0}$ is a closed convex cone with nonempty interior that contains
no line. Its \emph{dual cone} is $\cK^*=\{v':\ip{v'}v\ge0\text{ for all }v\in\cK\}$; it is again proper,
and $\cK^{**}=\cK$.

\subsection{Self-concordant functions and barriers}

\begin{definition}[Self-concordance]\label{def:barrier}
Let $\cD\subseteq\R^{n_0}$ be open and convex. A function $\phi\in C^3(\cD)$ is \emph{self-concordant} if
$\phi''(x)\succ0$ for all $x\in\cD$, if $\phi(x_j)\to\infty$ along every sequence in $\cD$ that
converges to a boundary point of $\cD$, and if
\begin{equation}\label{eq:sc}
\big|\phi'''(x)[v,v,v]\big|\le2\,\norm v_x^3\qquad\text{for all }x\in\cD,\ v\in\R^{n_0}.
\end{equation}
It is a \emph{self-concordant barrier with parameter $\nu\ge1$} for the closure of $\cD$ if moreover
\begin{equation}\label{eq:nu}
\big|\ip{\nabla\phi(x)}v\big|\le\sqrt\nu\,\norm v_x\qquad\text{for all }x\in\cD,\ v\in\R^{n_0}.
\end{equation}
If $\cD$ is the interior of a cone, $\phi$ is \emph{logarithmically homogeneous of degree $\mu$} if
$\phi(tx)=\phi(x)-\mu\log t$ for all $x\in\cD$ and $t>0$.
\end{definition}

For example, the sum of $j$ logarithms of affine functions, with a minus sign, is a barrier with
parameter $j$ for a polytope with $j$ facets. A barrier with parameter $\nu$ also has every larger
parameter. Three operations keep self-concordance, and each follows directly from \eqref{eq:sc}. A sum
$\sum_i\phi_i(x_i)$ over blocks is self-concordant on the product of the domains, and the parameters
add. A linear change of variables $\phi\circ S^{-1}$ keeps both properties, and the local norms are
invariant: $\norm{Sv}_{Sx}$ for $\phi\circ S^{-1}$ equals $\norm v_x$ for $\phi$. And the sum of a
self-concordant function and a convex quadratic function is self-concordant, because the third
differential does not change and the Hessian does not decrease.

\begin{lemma}[Local estimates]\label{lem:local}
Let $\phi$ be self-concordant on $\cD$, let $x\in\cD$ and $v\in\R^{n_0}$, and put $\mathsf r=\norm v_x$.
\begin{enumerate}
\item[(a)] For $v\ne0$ the function $t\mapsto1/\norm v_{x+tv}$ is $1$-Lipschitz on the interval of all
$t$ with $x+tv\in\cD$. In particular $\norm v_{x+tv}\ge\mathsf r/(1+t\mathsf r)$ for $t\ge0$ with $x+tv\in\cD$, and
$\norm v_{x+tv}\le\mathsf r/(1-t\mathsf r)$ for $0\le t<1/\mathsf r$, where $x+tv\in\cD$ by (b).
\item[(b)] If $\mathsf r<1$ then $x+v\in\cD$.
\item[(c)] $|\phi'''(x)[v',v,v]|\le2\,\norm{v'}_x\norm v_x^2$ for all $v'\in\R^{n_0}$.
\item[(d)] If $\mathsf r<1$ then
$(1-\mathsf r)^2\phi''(x)\preceq\phi''(x+v)\preceq(1-\mathsf r)^{-2}\phi''(x)$.
\item[(e)] If $\mathsf r<1$ then $\dnorm{\nabla\phi(x+v)-\nabla\phi(x)}x\le\mathsf r/(1-\mathsf r)$.
\item[(f)] If $x+v\in\cD$ then $\ip{\nabla\phi(x+v)-\nabla\phi(x)}v\ge\mathsf r^2/(1+\mathsf r)$.
\end{enumerate}
\end{lemma}

Part (b) is the \emph{Dikin ellipsoid}: the unit ball of the local norm at $x$ lies in the domain. For a
self-concordant function $\phi$ we call
\[
\dec_\phi(x)=\dnorm{\nabla\phi(x)}x
\]
the \emph{Newton decrement} at $x$; it is the local norm of the Newton step
$-\phi''(x)^{-1}\nabla\phi(x)$.

\begin{lemma}[Newton steps]\label{lem:newton}
Let $\phi$ be self-concordant on $\cD$, let $x\in\cD$ have $\dec_\phi(x)<1$, and let
$x^+=x-\phi''(x)^{-1}\nabla\phi(x)$. Then $x^+\in\cD$ and
$\dec_\phi(x^+)\le\dec_\phi(x)^2/(1-\dec_\phi(x))^2$. If moreover $\phi$ has a minimizer $x^*$ and
$\phi''(x)\succeq I$, then $\norm{x-x^*}\le\dec_\phi(x)/(1-\dec_\phi(x))$.
\end{lemma}

\begin{lemma}[Homogeneity]\label{lem:hom}
Let $g\in C^2$ be logarithmically homogeneous of degree $\mu$ on the interior of a cone, with $g''\succ0$.
Then for every $x$ in the domain and every $t>0$,
\[
\nabla g(tx)=\tfrac1t\nabla g(x),\qquad g''(tx)=\tfrac1{t^2}g''(x),\qquad g''(x)\,x=-\nabla g(x),\qquad
\ip{\nabla g(x)}x=-\mu ,
\]
and $\norm x_x^2=\mu=(\dnorm{\nabla g(x)}x)^2$. Consequently $|\ip{\nabla g(x)}v|\le\sqrt\mu\,\norm v_x$
for all $v$. If $g$ is also self-concordant, then $\mu\ge1$, and $g$ is a
self-concordant barrier with parameter $\mu$.
\end{lemma}

Lemmas~\ref{lem:local} and~\ref{lem:newton} use only \eqref{eq:sc} and the divergence at the
boundary, not \eqref{eq:nu}. So they apply to a barrier with a convex quadratic function added.

\section{The block fixed-point equation}\label{sec:fixed}

This section derives equation \eqref{eq:block-intro}. The argument has the two steps of the scalar case.
A pair that satisfies the linear conditions is determined by the sum of its two halves, and the
difference is a reflection of the sum (\autoref{lem:cayley}). A pair that satisfies the nonlinear
condition is determined by the difference of its two halves, and the sum is the reflected proximal map of
the barrier (\autoref{lem:prox}). Substituting one into the other gives the equation (\autoref{thm:fp}).
The section ends with the inequality that turns the curvature of $F$ into monotonicity of the residual
(\autoref{lem:chord}).

Throughout this section, $\cD=\cD_1\times\dots\times\cD_m\subseteq\R^n$ is a product of open convex
sets, $\phi=\sum_i\phi_i$ is self-concordant on $\cD$, $A\in\R^{d\times n}$ has full row rank,
$b\in\R^d$ and $c\in\R^n$. In \autoref{sec:path} the section is applied to the lifted problem, where the
$\cD_i$ are interiors of cones.

\begin{definition}[Central pair]\label{def:central}
For $\tau'>0$, a \emph{$\tau'$-central pair} is a pair $(x,s)$ with $x\in\cD$, $Ax=b$,
$s\in c-\im A^\top$ and $s=-\tau'\nabla\phi(x)$.
\end{definition}

A $\tau'$-central pair is unique if it exists, because its first half is the minimizer of the strictly
convex function $c^\top x+\tau'\phi(x)$ on $\{x\in\cD:Ax=b\}$.

\subsection{Frames and the proximal map}

A \emph{frame} is an invertible block-diagonal matrix $S=\diag(S_1,\dots,S_m)$ with
$S_i\in\R^{n_i\times n_i}$. Together with the target $\tau'$ it defines new variables and a new barrier,
\begin{equation}\label{eq:frame}
\xi=Sx,\qquad\sigma=\frac1{\tau'}S^{-\top}s,\qquad g(\xi)=\phi(S^{-1}\xi)=\sum_ig_i(\xi_i).
\end{equation}
The function $g$ is self-concordant on $S\cD$ and block-separable. The condition
$s=-\tau'\nabla\phi(x)$ becomes
\begin{equation}\label{eq:sigma}
\sigma=-\nabla g(\xi),
\end{equation}
because $\nabla g(\xi)=S^{-\top}\nabla\phi(x)$. The units are chosen so that no parameter appears in
\eqref{eq:sigma}. Now put $a=\xi-\sigma$. Then \eqref{eq:sigma} reads $\xi+\nabla g(\xi)=a$, which is
the condition that $\xi$ minimizes $g(v)+\frac12\norm{v-a}^2$. So $\xi$ is the proximal point of $g$ at
$a$.

\begin{lemma}[Reflected proximal map]\label{lem:prox}
Let $g$ be self-concordant on an open convex set $\cD_g\subseteq\R^{n_0}$.
\begin{enumerate}
\item[(a)] For every $a\in\R^{n_0}$ the function $v\mapsto g(v)+\frac12\norm{v-a}^2$ has exactly one minimizer
$\prox_g(a)$ in $\cD_g$. It is the unique solution $\xi\in\cD_g$ of $\xi+\nabla g(\xi)=a$. The map
$\prox_g:\R^{n_0}\to\cD_g$ is a bijection of class $C^1$, with inverse $\xi\mapsto\xi+\nabla g(\xi)$.
\item[(b)] Let $F=2\prox_g-\mathrm{id}$. For $a,a'\in\R^{n_0}$ with $\xi=\prox_g(a)$, $\xi'=\prox_g(a')$,
\begin{equation}\label{eq:twopoint}
\norm{a-a'}^2-\norm{F(a)-F(a')}^2=4\,\ip{\xi-\xi'}{\nabla g(\xi)-\nabla g(\xi')}\ \ge0 ,
\end{equation}
with equality only for $a=a'$. In particular $F$ is nonexpansive.
\item[(c)] With $H=g''(\prox_g(a))$, the derivative of $F$ is the symmetric matrix
$F'(a)=(I-H)(I+H)^{-1}$, and
\begin{equation}\label{eq:B}
B(a):=I-F'(a)^\top F'(a)=4H(I+H)^{-2}=4\big(2I+H+H^{-1}\big)^{-1}\ \succ0 .
\end{equation}
\end{enumerate}
\end{lemma}
The proof is in Appendix~\ref{app:barrier}. So for every $a$ the pair
\begin{equation}\label{eq:pair}
\xi=\prox_g(a)=\tfrac12\big(F(a)+a\big),\qquad\sigma=\prox_g(a)-a=\tfrac12\big(F(a)-a\big)
\end{equation}
satisfies \eqref{eq:sigma}, has difference $a$ and sum $F(a)$, and every pair with \eqref{eq:sigma}
arises in this way from exactly one $a$. For a block-separable $g$ the maps $\prox_g$ and $F$ are
block-separable and $B(a)$ is block-diagonal with blocks $B_i(a_i)$. For $g(\xi)=-\log\xi$ on the
half-line, $\prox_g(a)=\frac12(a+\sqrt{a^2+4})$ and $F(a)=\sqrt{a^2+4}$, and \eqref{eq:B} is
\eqref{eq:scalar-curv}. If $H$ has the eigenvalue $t$, then $B$ has the eigenvalue $4/(2+t+1/t)$: the
curvature is small where the Hessian of the barrier at the proximal point is far from the identity.

\subsection{The linear conditions}

In the variables \eqref{eq:frame} the conditions $Ax=b$ and $s\in c-\im A^\top$ read
$AS^{-1}\xi=b$ and $\sigma\in\frac1{\tau'}S^{-\top}c-\im(AS^{-1})^\top$. Let
\begin{equation}\label{eq:PQ}
P=(AS^{-1})^\top\big(AS^{-1}S^{-\top}A^\top\big)^{-1}AS^{-1},\qquad Q=I-P,\qquad C=Q-P .
\end{equation}
So $Q$ is the orthogonal projection onto $\ker(AS^{-1})$, and $P$ is the orthogonal projection onto the
orthogonal complement $\im(AS^{-1})^\top$. Fix one pair $(\xi^0,\sigma^0)$ that satisfies the two linear
conditions; then a pair $(\xi,\sigma)$ satisfies them if and only if
\begin{equation}\label{eq:affine}
P(\xi-\xi^0)=0\qquad\text{and}\qquad Q(\sigma-\sigma^0)=0 .
\end{equation}

\begin{lemma}[Reflection]\label{lem:cayley}
Let $P$ and $Q=I-P$ be complementary orthogonal projections in $\R^n$, let $\xi^0,\sigma^0\in\R^n$, and
put
\[
C=Q-P,\qquad h=2P\xi^0-2Q\sigma^0 .
\]
For every $w\in\R^n$ there is exactly one pair $(\xi,\sigma)$ with \eqref{eq:affine} and $\xi+\sigma=w$,
namely
\begin{equation}\label{eq:cayley}
\xi=Qw+P\xi^0-Q\sigma^0=\tfrac12\big(w+Cw+h\big),\qquad
\sigma=Pw+Q\sigma^0-P\xi^0=\tfrac12\big(w-Cw-h\big).
\end{equation}
Its difference is $\xi-\sigma=Cw+h$. The matrix $C$ is symmetric and orthogonal.
\end{lemma}
\begin{proof}
If $(\xi,\sigma)$ satisfies \eqref{eq:affine} and $\xi+\sigma=w$, then
$\xi=P\xi+Q\xi=P\xi^0+Q(w-\sigma)=P\xi^0+Qw-Q\sigma^0$, and in the same way
$\sigma=P(w-\xi)+Q\sigma=Pw-P\xi^0+Q\sigma^0$. Conversely this pair has sum $w$, and
$\xi-\xi^0=Q(w-\xi^0-\sigma^0)$ and $\sigma-\sigma^0=P(w-\xi^0-\sigma^0)$, so \eqref{eq:affine} holds.
Subtracting the two formulas gives $\xi-\sigma=(Q-P)w+2P\xi^0-2Q\sigma^0$. Finally
$C^\top C=(Q-P)^2=Q+P=I$.
\end{proof}

\subsection{The equation}

\begin{theorem}[Block fixed-point equation]\label{thm:fp}
Let $\phi$, $A$, $b$, $c$ be as above, let $S$ be a frame and $\tau'>0$, and define $g$ by
\eqref{eq:frame}, $F=2\prox_g-\mathrm{id}$, and $P$, $Q$, $C$ by \eqref{eq:PQ}. Let $(\xi^0,\sigma^0)$ be
a pair with $AS^{-1}\xi^0=b$ and $\sigma^0\in\frac1{\tau'}S^{-\top}c-\im(AS^{-1})^\top$, and put
$h=2P\xi^0-2Q\sigma^0$. Then $a\in\R^n$ solves
\begin{equation}\label{eq:fp}
a=CF(a)+h
\end{equation}
if and only if $x=S^{-1}\prox_g(a)$, $s=\tau'S^\top(\prox_g(a)-a)$ is a $\tau'$-central pair. Equation
\eqref{eq:fp} has at most one solution. If $(x',s')$ is the $\tau'$-central pair, the solution is
$a=Sx'-\frac1{\tau'}S^{-\top}s'$.
\end{theorem}
\begin{proof}
Let $a\in\R^n$. The pair \eqref{eq:pair} satisfies \eqref{eq:sigma}, and it has sum $F(a)$ and
difference $a$. By \autoref{lem:cayley} with $w=F(a)$, it satisfies the linear conditions
\eqref{eq:affine} if and only if its difference is $CF(a)+h$, that is, if and only if \eqref{eq:fp}
holds. Translating back by \eqref{eq:frame} gives the equivalence. If $a\ne a'$ both solve
\eqref{eq:fp}, then $\norm{a-a'}=\norm{C(F(a)-F(a'))}=\norm{F(a)-F(a')}<\norm{a-a'}$ by
\autoref{lem:prox}(b), a contradiction. The last statement is $a=\xi-\sigma$.
\end{proof}

\begin{remark}[The scalar case and operator splitting]\label{rem:scalar}
For $\cD=\R^n_{>0}$, $\phi=-\sum_i\log x_i$ and $S=\diag(x)^{-1}$ at the $\tau$-centre $x$, one has
$g=-\sum_i\log\xi_i$ up to a constant, $F(a)=\sqrt{a^2+4}$, and $(\xi^0,\sigma^0)=(\one,(\tau/\tau')\one)$;
then \eqref{eq:fp} is \eqref{eq:jkz}. In general $z\mapsto CF(z)+h$ is the Peaceman--Rachford operator
\cite{PR55,LM79} of two monotone sets: the pairs $(\xi,\sigma)$ with the linear conditions, whose
reflected resolvent is $w\mapsto Cw+h$, and the pairs $(\xi,-\sigma)$ of the graph of $\nabla g$, whose
reflected resolvent is $F$. For a monotone affine relation in place of the two
orthogonal subspaces, $C$ is the Cayley transform of \cite{Companion}, which is nonexpansive but need
not be orthogonal; the solver of \autoref{thm:solver} needs only $\norm C\le1$.
\end{remark}

\subsection{From curvature to monotonicity}

The solver works with the residual $G(z)=z-CF(z)-h$. The next lemma is the block form of the fact that
$I-T$ is $\frac12$-co-coercive for a nonexpansive map $T$ \cite{BC17}, with the gain from the curvature
made explicit.

\begin{lemma}[Chord inequality]\label{lem:chord}
Let $g$ and $F$ be as in \autoref{lem:prox}, let $\norm C\le1$, $h\in\R^{n_0}$ and $G(z)=z-CF(z)-h$. For all
$z,a\in\R^{n_0}$,
\begin{equation}\label{eq:chord}
\begin{aligned}
2\,\ip{G(z)-G(a)}{z-a}-\norm{G(z)-G(a)}^2\ &\ge\ \norm{z-a}^2-\norm{F(z)-F(a)}^2\\
&\ge\ \int_0^1(z-a)^\top B\big(a+t(z-a)\big)(z-a)\,dt .
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Write $G(z)-G(a)=(z-a)-C(F(z)-F(a))$ and expand the square: the left side equals
$\norm{z-a}^2-\norm{C(F(z)-F(a))}^2$, and $\norm C\le1$ gives the first inequality. For the second,
$F(z)-F(a)=\int_0^1F'(a+t(z-a))(z-a)\,dt$, so by the Cauchy--Schwarz inequality
\[
\norm{F(z)-F(a)}^2\le\int_0^1\norm{F'(a+t(z-a))(z-a)}^2dt
=\norm{z-a}^2-\int_0^1(z-a)^\top B\big(a+t(z-a)\big)(z-a)\,dt .\qedhere
\]
\end{proof}

\section[Geometry: the curvature of cones]{Geometry: cones have curvature of the right order}\label{sec:geometry}

The solver of \autoref{thm:solver} needs two facts about its equation: the two-point inequality
\eqref{eq:star-intro}, and a bound $M=O(n)$ on the sum of the block norms of the solution. This section proves both
for products of cones with logarithmically homogeneous barriers (\autoref{prop:star}, \autoref{lem:root}). For
compact blocks the first one fails, as an example shows; so we first turn a compact block into a cone. The key to
the bounds is that a homogeneous barrier is controlled along the rays of its cone (\autoref{lem:rays}).

\subsection{A compact block with inverse-fourth-power curvature}\label{sec:triangle}

In a frame that is normalized at one point of a compact block, the Hessian of the barrier at another
point can be very far from the identity, while the point itself is not far away. The next proposition
makes this precise for the triangle of \autoref{fig:triangle}.

\begin{proposition}[Inverse fourth power]\label{prop:triangle}
Let $\ell\ge2$, and let $\phi_\ell$ be the function \eqref{eq:triangle} on the open triangle
$\{x\in\R^2:\ x_1>-1,\ |x_2|<1-x_1/\ell\}$. It is a self-concordant barrier with parameter $3$. Let
$S=\diag\big(\sqrt{1+2/\ell^2},\sqrt2\big)$, so that $S^\top S=\phi_\ell''(0)$, let
$g=\phi_\ell\circ S^{-1}$ and $F=2\prox_g-\mathrm{id}$, and let $B$ be the curvature \eqref{eq:B} of $g$.
For the point $a=\xi+\nabla g(\xi)$ with $\xi=S\,(\ell-1/\ell,\,0)^\top$,
\[
2\ell\le\norm a\le4\ell\qquad\text{and}\qquad
\lambda_{\min}\big(B(a)\big)\le\frac4{2+\ell^4+\ell^{-4}}<\frac4{\ell^4},
\qquad\text{so}\qquad\lambda_{\min}\big(B(a)\big)\,(1+\norm a)^2\le\frac{81}{\ell^2}.
\]
Consequently, let $C$ be an orthogonal matrix, $h=a-CF(a)$ and $G(z)=z-CF(z)-h$, so that $a$ is a root
of $G$. If \eqref{eq:star-intro} holds for this $G$ and this root with a number $c_0$, then
$c_0\le81/(2\ell^2)$.
\end{proposition}

The proof is a calculation (Appendix~\ref{app:barrier}). The parameter of the barrier does not see the
shape of the triangle, and the frame does not see its tip. So hypothesis~(b) of \autoref{thm:solver}
cannot hold for compact blocks with a constant $c_0$ that depends only on the barrier parameter. The
proposition is a statement about one equation with a chosen offset $h$. It does not say that a central
path visits such a point.

\subsection{Homogenization}\label{sec:homog}

A compact block becomes a cone when we add one coordinate, the height. The barrier of the cone must be
logarithmically homogeneous and must keep the block's own barrier on the slice of height $1$. The
construction below is a variant of the conic-hull construction of \cite{NN94}; we give a direct proof
with explicit constants.

\begin{lemma}[Homogenization]\label{lem:homog}
Let $K\subseteq\R^{n_0}$ be compact and convex with nonempty interior, and let $\phi$ be a self-concordant
barrier for $K$ with parameter $\nu$. Let
\[
\hK=\{(\theta x,\theta):\ x\in K,\ \theta\ge0\}\subseteq\R^{n_0+1},\qquad
\Phi(u,\theta)=7\,\big[\phi(u/\theta)-4\nu\log\theta\big],
\]
where $\Phi$ is defined for $\theta>0$ and $u/\theta\in\interior K$.
Then $\hK$ is a proper cone, and $\Phi$ is a self-concordant barrier for $\hK$ that is logarithmically
homogeneous of degree $\mu=28\,\nu$. Moreover $\Phi(u,1)=7\,\phi(u)$, and for a direction
$(\dot u,\dot\theta)$ at a point $(u,\theta)$, with $\bar x=u/\theta$ and
$\upsilon=(\dot u-\dot\theta\,\bar x)/\theta$,
\begin{align}
\ip{\nabla\Phi(u,\theta)}{(\dot u,\dot\theta)}&=7\,\Big(\ip{\nabla\phi(\bar x)}\upsilon-4\nu\,\frac{\dot\theta}\theta\Big),\label{eq:homgrad}\\
\Phi''(u,\theta)\big[(\dot u,\dot\theta),(\dot u,\dot\theta)\big]&=7\,\Big(\norm\upsilon_{\bar x}^2
-2\,\frac{\dot\theta}\theta\,\ip{\nabla\phi(\bar x)}\upsilon+4\nu\,\frac{\dot\theta^2}{\theta^2}\Big)
\ \ge\ \frac72\,\Big(\norm\upsilon_{\bar x}^2+\nu\,\frac{\dot\theta^2}{\theta^2}\Big),\label{eq:homhess}
\end{align}
where the local norm is that of $\phi$.
\end{lemma}
The proof differentiates $\Phi$ along a line (Appendix~\ref{app:barrier}). The term $-4\nu\log\theta$
makes the Hessian positive definite in the direction of the height. The proof uses the signs of the terms of the
third derivative that contain the height, and this gives the smallest possible factor.

\begin{proposition}[The factor $7$ is optimal]\label{prop:seven}
For every positive number $\mathsf k<7$ there is a self-concordant barrier $\phi$ with parameter $1$ for a compact interval such that
$\mathsf k\,[\phi(u/\theta)-4\log\theta]$ is not self-concordant.
\end{proposition}
The proof (Appendix~\ref{app:barrier}) gives an explicit example. So the factor $7$ in \autoref{lem:homog} cannot be lowered for
the height term $-4\nu\log\theta$ and all barriers. For special barriers it can. If $\phi$ is a sum of $\nu$ logarithms of affine functions, with minus
signs, the factor $1$ suffices, because $\phi(u/\theta)-4\nu\log\theta$ is then again a sum of logarithms of
linear functions, with coefficients at most $-1$. The smallest degree that is possible for all $\phi$ with
this kind of construction is known; it is below $24.4\,\nu$ \cite{FJS96,Hildebrand22}. A slightly larger degree
with a simpler proof is in \cite{Nesterov06}.

\subsection{The cone estimates}\label{sec:cone}

We now prove \autoref{lem:cone}. The idea is that a logarithmically homogeneous barrier is controlled
along rays. If $v$ lies in the cone, the ray from any interior point in the direction $v$ stays in the
cone forever, and a self-concordant barrier cannot keep a positive slope along such a ray. This bounds
the local norm of $v$ by a linear function of $v$. The same statement for the dual cone comes from the
Dikin ellipsoid.

\begin{lemma}[Rays and Dikin ellipsoids]\label{lem:rays}
Let $g$ be a self-concordant, logarithmically homogeneous barrier of degree $\mu$ for a proper cone
$\cK$. Let $\xi$ be an interior point of $\cK$ and $\sigma=-\nabla g(\xi)$.
\begin{enumerate}
\item[(a)] $\norm v_\xi\le\ip\sigma v$ for all $v\in\cK$. In particular $\sigma$ lies in the interior of
$\cK^*$.
\item[(b)] $\dnorm{v'}\xi\le\ip{v'}\xi$ for all $v'\in\cK^*$.
\item[(c)] If $e$ is an interior point with $g''(e)=I$, then $\nabla g(e)=-e$ and $\norm e^2=\mu$.
Moreover $\norm v\le\ip ev$ for all $v\in\cK$, and $\norm{v'}\le\ip e{v'}$ for all $v'\in\cK^*$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $v\in\cK$, $v\ne0$, and $\mathsf r=\norm v_\xi$. The ray $\xi+tv$, $t\ge0$, stays in the
interior of $\cK$. Consider the slope $t\mapsto\ip{\nabla g(\xi+tv)}v$. Its derivative is
$\norm v_{\xi+tv}^2$, which is at least the square of the slope divided by $\mu$, by \eqref{eq:nu} with
$\nu=\mu$ (\autoref{lem:hom}). So if the slope is positive at some $t_0$, it stays positive and its
reciprocal decreases at rate at least $1/\mu$; then the slope becomes infinite before the time
$t_0+\mu/\ip{\nabla g(\xi+t_0v)}v$, which is impossible on a ray that stays in the domain. Thus the
slope is at most $0$ for all $t\ge0$. By \autoref{lem:local}(a) its derivative is at least
$\mathsf r^2/(1+t\mathsf r)^2$, so for every $t\ge0$
\[
0\ \ge\ \ip{\nabla g(\xi+tv)}v\ \ge\ \ip{\nabla g(\xi)}v+\int_0^t\frac{\mathsf r^2}{(1+t'\mathsf r)^2}\,dt'
=-\ip\sigma v+\mathsf r-\frac{\mathsf r}{1+t\mathsf r}.
\]
Let $t\to\infty$ to get $\mathsf r\le\ip\sigma v$. Because $\mathsf r>0$ for $v\ne0$, $\sigma$ is positive
on $\cK\setminus\{0\}$.

(b) Let $\norm v_\xi<1$. Then $\xi-v\in\cK$ by \autoref{lem:local}(b), so $\ip{v'}{\xi-v}\ge0$, that is,
$\ip{v'}v\le\ip{v'}\xi$. The supremum over these $v$ is $\dnorm{v'}\xi$.

(c) By \autoref{lem:hom}, $\nabla g(e)=-g''(e)e=-e$ and $\norm e^2=\norm e_e^2=\mu$. The local norms at
$e$ are Euclidean and $-\nabla g(e)=e$, so the last two statements are (a) and (b) at the point $e$.
\end{proof}

\begin{proof}[Proof of \autoref{lem:cone}, except the third bound of \eqref{eq:cone}]
\emph{First bound.} Let $\norm v_\xi<1$. Then $\xi+v$ and $\xi-v$ lie in $\cK$ by
\autoref{lem:local}(b), and \autoref{lem:rays}(c) gives
\[
2\norm v\le\norm{\xi+v}+\norm{\xi-v}\le\ip e{\xi+v}+\ip e{\xi-v}=2\,\ip e\xi .
\]
So $\norm{H^{1/2}v}<1$ implies $\norm v\le\ip e\xi$, which is $\norm{H^{-1/2}}\le\ip e\xi$.

\emph{Second bound.} Let $\norm v<1$. Then $e+v$ and $e-v$ lie in $\cK$, by \autoref{lem:local}(b) at
the point $e$, and \autoref{lem:rays}(a) at the point $\xi$ gives
\[
2\norm v_\xi\le\norm{e+v}_\xi+\norm{e-v}_\xi\le\ip\sigma{e+v}+\ip\sigma{e-v}=2\,\ip e\sigma .
\]
So $\norm{H^{1/2}}\le\ip e\sigma$.

\emph{The bound \eqref{eq:coneweak}.} By \autoref{lem:hom}, $\ip\xi\sigma=\mu$, so
$\norm\xi^2+\norm\sigma^2=\norm{\xi-\sigma}^2+2\mu=\norm a^2+2\mu$. With $\norm e^2=\mu$ and the
Cauchy--Schwarz inequality,
\[
\norm H+\norm{H^{-1}}\le\ip e\sigma^2+\ip e\xi^2\le\mu\,\big(\norm\sigma^2+\norm\xi^2\big)
=\mu\,\big(\norm a^2+2\mu\big).
\]
Every eigenvalue $t$ of $H$ has $t+1/t\le\norm H+\norm{H^{-1}}$, and by \eqref{eq:B} the corresponding
eigenvalue of $B(a)$ is $4/(2+t+1/t)$. This proves \eqref{eq:coneweak}.

\emph{Upper bound.} By \autoref{lem:hom}, $H\xi=\sigma$. Let $v=H^{1/2}\xi$, so that
$\norm v^2=\norm\xi_\xi^2=\mu$ and $(H^{1/2}-H^{-1/2})v=\sigma-\xi=-a$. So the symmetric matrix
$H^{1/2}-H^{-1/2}$ has an eigenvalue of absolute value at least $\norm a/\sqrt\mu$. Because
$B(a)=4\,\big((H^{1/2}-H^{-1/2})^2+4I\big)^{-1}$ by \eqref{eq:B}, the matrix $B(a)$ has an eigenvalue of
at most $4/(4+\norm a^2/\mu)$.
\end{proof}

The proof uses the normalization $g''(e)=I$ at one point $e$, and nothing else about $e$; in particular
$e$ need not be a central point of anything. The two operator bounds are sharp: for $g=-\log$ on the
half-line and $e=1$, both are equalities for every $\xi>0$.

\paragraph{The third bound: idea of the proof.} The bound \eqref{eq:coneweak} has the term $2\mu^2$ in the
denominator, so for bounded $\norm a$ it is of order $\mu^{-2}$. The third bound of \eqref{eq:cone} removes one factor
$\mu$. It rests on a general fact about self-concordant functions (\autoref{lem:bregman}): the Hessians at two
points $x$ and $y$ differ at most by a factor that is quadratic in the \emph{Bregman divergence}
$D_g(x,y)=g(x)-g(y)-\ip{\nabla g(y)}{x-y}$. For a homogeneous barrier $\nabla g(e)=-e$, so the equation
$\xi+\nabla g(\xi)=a$ says that $(\xi-e)+(\nabla g(\xi)-\nabla g(e))=a$. The inner product of the two terms is
$D_g(\xi,e)+D_g(e,\xi)$, and it is at most $\frac14\norm a^2$. Because $g''(e)=I$, this bounds $\norm{H^{1/2}}$
and $\norm{H^{-1/2}}$ by $\norm a^2+2$, without any dependence on $\mu$. This is enough for
$1\le\norm a\le\sqrt\mu$. For $\norm a\le1$ the Hessian is compared with $I$ along the segment from $e$ to $\xi$, and
\eqref{eq:coneweak} covers $\norm a\ge\sqrt\mu$. The details are in
Appendix~\ref{app:barrier}.

\subsection{The two-point inequality}\label{sec:star}

The curvature bound is a statement about one point. The solver needs a statement about two points, the
iterate $z$ and the solution $a$. \autoref{lem:chord} integrates the curvature along the segment between
them, and on this segment the bound \eqref{eq:cone} integrates in closed form.

\begin{proposition}[Two-point inequality]\label{prop:star}
For $i=1,\dots,m$ let $g_i$ be a self-concordant, logarithmically homogeneous barrier of degree
$\mu_i\le\mu_{\max}$ for a proper cone in $\R^{n_i}$, with $g_i''(e_i)=I$ at some interior point $e_i$.
Let $F$ be the block-separable map with blocks $F_i=2\prox_{g_i}-\mathrm{id}$, let $\norm C\le1$,
$h\in\R^n$ and $G(z)=z-CF(z)-h$. Then for all $z,a\in\R^n$
\begin{equation}\label{eq:star}
\ip{G(z)-G(a)}{z-a}\ \ge\ \frac12\norm{G(z)-G(a)}^2+c_0\,\cW(z,a),\qquad
\cW(z,a)=\sum_{i=1}^m\frac{\norm{z_i-a_i}^2}{(1+\norm{z_i})(1+\norm{a_i})},
\end{equation}
with $c_0=1/(2\mu_{\max})$.
\end{proposition}
\begin{proof}
First, for every block and every $v\in\R^{n_i}$,
\begin{equation}\label{eq:Bi}
B_i(v)\ \succeq\ \frac{2c_0}{(1+\norm v)^2}\,I .
\end{equation}
This is the third bound of \eqref{eq:cone}, because $\mu_i\le\mu_{\max}=1/(2c_0)$.

Now fix $z$ and $a$. The curvature is block-diagonal, and on the segment between $a_i$ and $z_i$ the
norm is convex: $1+\norm{a_i+t(z_i-a_i)}\le(1-t)(1+\norm{a_i})+t(1+\norm{z_i})$. So by \eqref{eq:Bi}
\begin{align*}
\int_0^1(z-a)^\top B\big(a+t(z-a)\big)(z-a)\,dt\ &\ge\ \sum_{i=1}^m\norm{z_i-a_i}^2
\int_0^1\frac{2c_0\,dt}{\big((1-t)(1+\norm{a_i})+t(1+\norm{z_i})\big)^2}\\
&=\ 2c_0\,\cW(z,a),
\end{align*}
where we used $\int_0^1\big((1-t)t_0+t\,t_1\big)^{-2}dt=1/(t_0t_1)$ for $t_0,t_1>0$. Insert this into \eqref{eq:chord} and divide by $2$.
\end{proof}

For a root $a$ of $G$ inequality \eqref{eq:star} is \eqref{eq:star-intro}. The weight
$(1+\norm{z_i})(1+\norm{a_i})$ comes from the integration of the lower bound \eqref{eq:Bi} along the
segment. The constant in \eqref{eq:star} cannot exceed $\frac12$ for any cone: for $z\to a=0$ and an
orthogonal $C$ the inequality becomes $v^\top B(0)v\ge2c_0\norm v^2$, and $B(0)=I$. The next proposition
shows that the order $1/\mu_{\max}$ of the constant is optimal.

\begin{proposition}[The order $1/\mu$ is optimal]\label{prop:order}
Let $\mathsf p\ge1$ and $\mathsf d>0$ be real numbers. The function
\[
f(y)=-\log y_1-\log y_2-\log y_3-\mathsf p\,\log(y_1+y_2+y_3)
\]
is a self-concordant, logarithmically homogeneous barrier of degree $\mu=\mathsf p+3$ for the orthant
$\R^3_{\ge0}$. Let $y^0=(1,1,\mathsf d)$, let $S$ be the symmetric square root of $f''(y^0)$,
$g=f\circ S^{-1}$ and $e=Sy^0$, so that $g''(e)=I$, and let $B$ be the curvature \eqref{eq:B} of $g$.
Then
\begin{equation}\label{eq:order}
\inf_{a\in\R^3}\ \lambda_{\min}\big(B(a)\big)\,(1+\norm a)^2\ \le\
8-\frac{16\,\mathsf p}{(2+\mathsf d)^2+\mathsf p\,(2+\mathsf d^2)} ,
\end{equation}
and the right side tends to $16/(\mathsf p+2)=16/(\mu-1)$ as $\mathsf d\to0$. Consequently, if
\eqref{eq:star} holds with a constant $c_0$ for every normalized barrier of degree at most
$\mu_{\max}\ge4$, every orthogonal $C$ and every $h$, then $c_0\le8/(\mu_{\max}-1)$.
\end{proposition}
The proof (Appendix~\ref{app:barrier}) follows the points $y=(t,t,1)$ for $t\to0$. The Hessian of $g$ at such a point
has the eigenvalue $t^{-2}$, so the curvature is of order $t^2$, while $t\,\norm a$ tends to a number that is of order
$\mu^{-1/2}$ when $\mathsf d$ is small: the last term of $f$ makes $f''(y^0)$ large in the direction in which the gradient of $f$ grows, so
the gradient is short in the frame.

So for $\mu_{\max}\ge4$ the best constant of \eqref{eq:star} that depends only on the degree lies between
$1/(2\mu_{\max})$ and $8/(\mu_{\max}-1)$. The proposition is a statement about all offsets $h$; it does not say that the
equations of a central path come close to the bound. For $\mathsf p=9$ and after a linear change of
variables, $f$ is the homogenization of the barrier of the triangle of \autoref{prop:triangle} with
$\ell=2$, with the factor $1$ in place of $7$ in \autoref{lem:homog}.

\subsection{Normalized frames and the size of the solution}\label{sec:root}

It remains to bound the solution of the equation. For linear programs the bound $\norm a_1=O(n)$ follows
from the orthogonality of the primal and dual directions and from $x_is_i=\tau$
\cite{JKZ26,Song26}. For cones the products $x_is_i$ are replaced by the inner products
$\ip{\xi_i}{\sigma_i}$, which equal $\mu_i$ on the graph of $-\nabla g_i$, and absolute values are
replaced by the linear bounds of \autoref{lem:rays}(c).

In this subsection $\cK=\cK_1\times\dots\times\cK_m$ is a product of proper cones,
$\Phi=\sum_i\Phi_i$, where $\Phi_i$ is a self-concordant, logarithmically homogeneous barrier of degree
$\mu_i$ for $\cK_i$, and $N=\sum_i\mu_i$. The data $A$, $b$, $c$ are as in \autoref{sec:fixed}, with
$\cD$ the interior of $\cK$ and $\phi=\Phi$.

\begin{definition}[Approximately central pair, normalized frame]\label{def:approx}
Let $\tau>0$ and $\beta\in[0,1)$. A pair $(x,s)$ is \emph{$\beta$-central at $\tau$} if $x$ is an
interior point of $\cK$, $Ax=b$, $s\in c-\im A^\top$, and
\[
\dnorm{\tfrac1\tau s+\nabla\Phi(x)}x\le\beta .
\]
A frame $S$ is \emph{normalized at $x$} if $S^\top S=\Phi''(x)$; the point $e=Sx$ is the \emph{frame
point}.
\end{definition}

A normalized frame exists and is computed block by block, for instance by Cholesky factorizations of the
blocks of $\Phi''(x)$. A $0$-central pair is a $\tau$-central pair in the sense of \autoref{def:central}.

\begin{lemma}[Normalized frame]\label{lem:frame}
Let $(x,s)$ be $\beta$-central at $\tau$, let $S$ be a frame that is normalized at $x$, $e=Sx$,
$g=\Phi\circ S^{-1}$ and $\tilde\sigma=\frac1\tau S^{-\top}s$. Then:
\begin{enumerate}
\item[(a)] every $g_i$ is a self-concordant, logarithmically homogeneous barrier of degree $\mu_i$ for
the proper cone $S_i\cK_i$, with $g_i''(e_i)=I$; and $\norm e^2=N$;
\item[(b)] $\norm{\tilde\sigma-e}=\dnorm{\frac1\tau s+\nabla\Phi(x)}x\le\beta$;
\item[(c)] $\ip{\tilde\sigma}v\ge(1-\beta)\ip ev\ge(1-\beta)\sum_i\norm{v_i}$ for all $v\in S\cK$. So $s$
lies in the interior of $\cK^*$, and $\ip xs=\tau\ip e{\tilde\sigma}\le\tau\,(N+\beta\sqrt N)$.
\end{enumerate}
\end{lemma}
The proof is a short calculation with \autoref{lem:rays}(c) (Appendix~\ref{app:barrier}).

\begin{lemma}[Size of the solution]\label{lem:root}
In the setting of \autoref{lem:frame}, let $\beta\le\frac1{10}$ and suppose that the
$\frac\tau2$-central pair $(x',s')$ exists. In the frame $S$ and for the target $\tau'=\frac\tau2$, the
pair $(\xi^0,\sigma^0)=(e,2\tilde\sigma)$ satisfies the linear conditions of \autoref{thm:fp},
and the solution $a=Sx'-\frac2\tau S^{-\top}s'$ of \eqref{eq:fp} has
\[
\sum_{i=1}^m\norm{a_i}\ \le\ 3N+0.2\sqrt N\ \le\ 3.2\,N .
\]
\end{lemma}
The proof is in Appendix~\ref{app:barrier}. It pairs the difference of the two pairs with itself, uses
$\ip{\xi_i}{\sigma_i}=\mu_i$ on the graph, and bounds every $\norm{a_i}$ by a linear function with
\autoref{lem:rays}(c).

So the budget of the solver is $M=O(N)=O(n)$ for a step that halves the path parameter, as for linear
programs. The start need not be exactly central: the tolerance $\beta$ enters only through
$\norm{\tilde\sigma-e}\le\beta$. Without homogeneity the proof fails, because
$\ip{\xi_i}{\sigma_i}$ is not constant on the graph and the blocks have no sign.

\section{The solver with adaptive radii}\label{sec:solver}

This section presents the algorithm behind \autoref{thm:solver} and proves that it converges in
$O(M^2\log^2(2n))$ iterations (\autoref{prop:horizon}). It is a randomized block method: an iteration moves at most
one block by a Euclidean step, or it tests one radius, or it does nothing. The proof follows a potential with one term per block that
measures the distance to the solution in units of the radius, and shows that it decreases on average in every
iteration, up to a small error from inexact evaluations (\autoref{prop:drift}). The verifications of constants are in Appendix~\ref{app:solver}, and the
implementation of an iteration in $\Otil(1)$ amortized expected time is the subject of \autoref{sec:impl}.

Throughout Sections~\ref{sec:solver} and~\ref{sec:impl} the hypotheses of \autoref{thm:solver} hold, and
$a$ is a fixed root of $G$ as in hypothesis~(a). The algorithm never uses $a$; only the analysis does.
The weights and the step are modelled on the scalar solver of \cite{JKZ26}, with the square of a radius
$\rad_i$ in the place of the inverse curvature $(2+|z_i|)^2$ of the mirror map.

\subsection{The algorithm}\label{sec:alg}

\begin{table}[t]
\caption{The constants of the solver. They depend on the given numbers $M$, $c_0$ and
$\varepsilon$.}\label{tab:const}
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
symbol & value & role\\
\midrule
$D$ & $4096$ & capacity constant of the buckets\\
$\Lambda$ & $100\,(D+1)^2M^2$ & normalization of the probabilities\\
$\gamma$ & $c_0/1920$ & weight of a radius trial\\
$J$ & $1+\lceil\log_2(DM)\rceil$ & bound on the number of levels\\
$\lambda$ & $\gamma/(3\Lambda J)$ & contraction rate of the potential\\
$\cV_*$ & $\varepsilon^2/(2048\,D^2M^2)$ & target value of the potential\\
$T$ & $\big\lceil\lambda^{-1}\lceil\log_2(8M/\cV_*)\rceil\big\rceil$ & number of iterations\\
$\zeta$ & $\min\big\{\varepsilon/4,\ 4\gamma \cV_*/(9J(D+1)M)\big\}$ & accuracy of the cached values of $F$\\
$b_0$ & $3(D+1)M\zeta/(8\Lambda)$ & error term of the drift inequality\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{State.} The state consists of the iterate $z\in\R^n$ and of one radius
$\rad_i\in\{1,2,4,\dots\}$ per block. For every block the algorithm also stores a cached value $\hw_i$,
the output of the evaluation procedure of hypothesis~(c) for the input $z_i$ and the error
$\zeta/\sqrt m$. So $\hw$ is a deterministic function of $z$, and $\norm{\hw-F(z)}\le\zeta$. The
\emph{cached residual} and the \emph{weights} are
\[
r=z-C\hw-h,\qquad W_i=\rad_i^2+\norm{r_i}^2 .
\]
The set of blocks with $\rad_i=\rad$ is the \emph{bucket} of level $\rad$. A state is \emph{clean} if
\begin{align}
&\rad_i\ge\max\{1,\norm{z_i}\}\quad\text{for all }i,\label{eq:R}\\
&\rad\cdot\big|\{i:\rad_i=\rad\}\big|\le DM\quad\text{for every level }\rad .\label{eq:Bk}
\end{align}
A level that fails \eqref{eq:Bk} is \emph{violating}. Algorithm~1 is one attempt of the solver; it is repeated until an
attempt succeeds.

\begin{figure}[t]
\centering
\fbox{\begin{minipage}{0.93\linewidth}
\textbf{Algorithm 1} (one attempt of the solver).

\smallskip
\emph{Input:} $C$, $h$, $M$, $c_0$, $\varepsilon$; the constants of \autoref{tab:const}.\\
\emph{Output:} a pair $(z,\hw)$ with $\norm{z-C\hw-h}\le\varepsilon/2$, or ``failure''.

\smallskip
\begin{algolines}
\item $z\leftarrow0$;\quad$\rad_i\leftarrow1$ and $\hw_i\leftarrow$ cached value for $z_i=0$, for all $i$.
\item \textbf{for} $k=0,\dots,T-1$ \textbf{do}
\begin{algobody}
\item Draw one event: ``step on block $i$'' with probability $W_i/\Lambda$, ``trial on block $i$'' with
probability $\gamma/\Lambda$, for $i=1,\dots,m$, and ``nothing'' with the remaining probability.
\item \textbf{if} step on block $i$ \textbf{then}
$z_i\leftarrow z_i-\dfrac{\rad_i^2}{8W_i}\,r_i$;\ refresh $\hw_i$;\ \textbf{if} $\norm{z_i}>\rad_i$
\textbf{then} $\rad_i\leftarrow2\rad_i$.
\item \textbf{if} trial on block $i$ \textbf{and} $\rad_i\ge2$ \textbf{and} $\norm{z_i}\le\rad_i/4$
\textbf{then} $\rad_i\leftarrow\rad_i/2$.
\item \textbf{while} some level is violating \textbf{do}\algocomment{cleanup}
\begin{algobody}
\item $\rad\leftarrow$ the largest violating level;\quad\textbf{for all} $i$ with $\rad_i=\rad$:\
$z_i\leftarrow z_i/2$,\ $\rad_i\leftarrow\rad/2$,\ refresh $\hw_i$.
\end{algobody}
\end{algobody}
\item \textbf{end for}
\item \textbf{if} $\norm{z-C\hw-h}\le\varepsilon/2$ \textbf{then return} $(z,\hw)$ \textbf{else return}
``failure''.
\end{algolines}
\end{minipage}}
\end{figure}

In line~4 the residual $r_i$ and the weight $W_i$ are those of the state at the start of the iteration.
A block is \emph{eligible} if it passes the test of line~5, that is, if $\rad_i\ge2$ and
$\norm{z_i}\le\rad_i/4$. Each halving of a pair $(z_i,\rad_i)$ in line~7 is a \emph{cleanup change}. Line~3 is
executed only at clean states; between line~4 and the end of the cleanup a state can violate
\eqref{eq:Bk}. The algorithm as stated computes the full residual in every iteration; it is the
\emph{ideal} algorithm, and its random sequence of states is the \emph{ideal chain}.
\autoref{sec:impl} implements the iterations without computing $r$, by a process that is coupled with
the ideal chain and differs from it only on an event of small probability. The constants of
\autoref{tab:const} are not optimized; the end of Appendix~\ref{app:solver} gives a smaller choice with
$D=64$.

\begin{lemma}[Invariants]\label{lem:inv}
Algorithm~1 is well defined, and the state at the start of every iteration is clean. At a clean state:
\begin{enumerate}
\item[(a)] $\rad_i\le DM$ for all $i$;\quad$\sum_i\rad_i^2\le2D^2M^2$;\quad$\sum_i\rad_i\le DMJ$;\quad
at most $2DM/\rad$ blocks have $\rad_i\ge\rad$, for every level $\rad$; and at most $J$ levels have a
nonempty bucket;
\item[(b)] $\norm{z-a}\le(\sqrt2D+1)M$,\quad$\norm{G(z)}\le2\norm{z-a}$,\quad$\norm{r-G(z)}\le\zeta$;
\item[(c)] $\sum_i\rad_i^2+\gamma m+4\norm r^2\le\Lambda$, so the probabilities in line~3 sum to at most
$1$.
\end{enumerate}
Moreover a step moves $z_i$ by at most $\rad_i/16$; every evaluation of an $F_i$ has an input of norm
at most $2DM$; the cleanup loop ends after at most $J$ rounds; and during the first $k$ iterations
there are at most $k$ cleanup changes.
\end{lemma}
The proof is in Appendix~\ref{app:solver}. By (c) and $\norm r^2\le(8D^2+17D+9)M^2$, for the constants of \autoref{tab:const} the steps and trials of line~3 have
total probability at most $\frac1{10}$: the constant $\Lambda$ is a worst-case bound on the total weight. In the runs of
\autoref{sec:numerics} this probability is smaller by many orders of magnitude. We call the iterations
\emph{nominal} for this reason. The number of block updates is far smaller than $T$.

\subsection{The potential}\label{sec:potential}

The simplest potential would be $\sum_i\norm{z_i-a_i}^2/(2\rad_i^2)$. Its gradient fits the steps of the algorithm, but it
has two defects. At the start all radii are $1$, so one large block can make it of order $M^2$, while the
implementation needs a potential of order $M$. And a radius that is much too large costs nothing, although it occupies a
bucket. Two corrections repair these defects.

For a block $i$, a level $\rad\ge1$ and a point $z_i$, let
\begin{equation}\label{eq:pot}
\Pi_i(z_i,\rad)=\frac{\norm{z_i-a_i}^2-\pplus{\norm{a_i}-4\rad}^2}{2\rad^2},\qquad
\Upsilon_i(\rad)=\frac1{64}\,\Big(\log_2\frac{\rad}{\max\{1,\,8\norm{a_i}\}}\Big)_{\!+},
\end{equation}
where $\pplus t=\max\{t,0\}$. The \emph{potential} of a state is
\[
\cV=\Pi_\Sigma+\sum_{i=1}^m\Upsilon_i(\rad_i),\qquad\Pi_\Sigma=\sum_{i=1}^m\Pi_i(z_i,\rad_i).
\]
The first part measures the distance to the solution in the unit $\rad_i$. If the radius of a block is
at least a quarter of $\norm{a_i}$, the subtracted term vanishes and $\Pi_i$ is the squared distance
$\norm{z_i-a_i}^2/(2\rad_i^2)$, the Euclidean analogue of the Bregman divergence of the scalar mirror
map. If the radius is much smaller than $\norm{a_i}$, the block has not yet found its scale. Then the
squared distance in units of $\rad_i$ is quadratic in $\norm{a_i}/\rad_i$, and the subtraction replaces
it by a function that grows linearly. This keeps the initial potential of order $M$, and it makes a
doubling of the radius free of charge (\autoref{lem:double}). The second part $\Upsilon_i$ repairs the second defect. It counts, with
weight $\frac1{64}$, the number of levels by which a radius exceeds $8\norm{a_i}$. Such a radius is
\emph{stale}; the algorithm cannot observe this, because it does not know $a_i$. Stale radii do no harm
to $\Pi_i$, but they occupy the buckets, and $\Upsilon_i$ is the
account from which the cleanup is paid (\autoref{lem:cleanup}).

It is convenient to measure a block in units of its radius. For a fixed block and level write
\begin{equation}\label{eq:units}
\bar z=\frac{z_i}\rad,\qquad\bar a=\frac{a_i}\rad,\qquad q=\frac{\norm{a_i}}\rad,\qquad
\eta(q)=\tfrac12\big(q^2-\pplus{q-4}^2\big)=\begin{cases}\frac12q^2,&q\le4,\\4q-8,&q>4.\end{cases}
\end{equation}
Then
\begin{equation}\label{eq:pot2}
\Pi_i(z_i,\rad)=\tfrac12\norm{\bar z}^2-\ip{\bar z}{\bar a}+\eta(q).
\end{equation}
The function $\eta$ is continuously differentiable with $\eta'(q)=\min\{q,4\}$. So it is $4$-Lipschitz,
and $\eta(q)\le4q$.

\begin{lemma}[Comparison]\label{lem:compare}
Let $\rad\ge1$ and $\norm{z_i}\le\rad$, and let $q=\norm{a_i}/\rad$. Then
\begin{equation}\label{eq:compare}
\frac{\norm{z_i-a_i}^2}{2\rad^2}\,\min\Big\{\frac12,\frac1q\Big\}\ \le\ \Pi_i(z_i,\rad)\ \le\
\frac{20\,\norm{z_i-a_i}^2}{(1+\norm{z_i})(1+\norm{a_i})},
\end{equation}
where $1/q=\infty$ for $q=0$. If $q>4$ then also $3q-8\le\Pi_i(z_i,\rad)\le5q-\frac{15}2$. Consequently, at
a clean state,
\begin{equation}\label{eq:PiW}
0\le\Pi_\Sigma\le20\,\cW(z,a)\qquad\text{and}\qquad\norm{z-a}^2\le4D^2M^2\,\Pi_\Sigma ,
\end{equation}
and the initial state has $\cV\le4M$.
\end{lemma}
The proof distinguishes the cases $q\le4$ and $q>4$ (Appendix~\ref{app:solver}).

\subsection{The four moves}\label{sec:moves}

An iteration changes the state in four ways, which \autoref{tab:moves} lists. A block moves at a fixed
radius; a radius doubles after a step; a radius is halved in a trial, with its iterate fixed; and a
bucket is cleaned up, which halves radii and iterates together. We bound the change of the potential
for each move separately.

\begin{table}[t]
\caption{The four moves of Algorithm~1, their purposes and their effect on the potential. The first bound is an
expectation over the choice of the block; the others hold on every outcome.}\label{tab:moves}
\centering\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.15\linewidth}>{\raggedright\arraybackslash}p{0.18\linewidth}>{\raggedright\arraybackslash}p{0.2\linewidth}>{\raggedright\arraybackslash}p{0.29\linewidth}@{}}
\toprule
move & purpose & when & change of the state & change of the potential\\
\midrule
step & approach the solution & block $i$ is drawn (probability $W_i/\Lambda$) & $z_i\leftarrow z_i-\rad_i^2r_i/(8W_i)$ &
  expected value at most $-\frac{\norm r^2}{64\Lambda}-\frac{c_0\Pi_\Sigma}{160\Lambda}+b_0$
  (\autoref{lem:step})\\
doubling & radius too small & after a step, if $\norm{z_i}>\rad_i$ & $\rad_i\leftarrow2\rad_i$ & at most $0$
  (\autoref{lem:double})\\
trial & radius too large & block $i$ is drawn (probability $\gamma/\Lambda$) and is eligible & $\rad_i\leftarrow\rad_i/2$ &
  at most $3\Pi_i-\min\{\frac1{64},\Upsilon_i\}$ (\autoref{lem:halve})\\
cleanup & bucket too full & level $\rad$ is violating, with bucket $\mathcal I$ & $(z_i,\rad_i)\leftarrow(z_i/2,\rad/2)$ for all
  $i\in\mathcal I$ & at most $-|\mathcal I|/128$ (\autoref{lem:cleanup})\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Move 1: a step at a fixed radius.}
\begin{lemma}[A step at fixed radii]\label{lem:step}
At a clean state, select a block as in line~3 and move it as in line~4, but leave all radii unchanged.
The expected change of $\Pi_\Sigma$ is at most
\[
-\frac{\norm r^2}{64\,\Lambda}-\frac{c_0\,\Pi_\Sigma}{160\,\Lambda}+b_0 .
\]
\end{lemma}
\begin{proof}
For a fixed level, $\Pi_i(\cdot,\rad_i)$ is a quadratic function of $z_i$ with gradient
$(z_i-a_i)/\rad_i^2$ and Hessian $I/\rad_i^2$. So the step $z_i'=z_i-\rad_i^2r_i/(8W_i)$ changes it by
exactly
\[
\Pi_i(z_i',\rad_i)-\Pi_i(z_i,\rad_i)=-\frac{\ip{r_i}{z_i-a_i}}{8W_i}+\frac{\rad_i^2\norm{r_i}^2}{128\,W_i^2}.
\]
Block $i$ is selected with probability $W_i/\Lambda$, and $\rad_i^2\le W_i$. So the expected change is
\begin{equation}\label{eq:exp1}
-\frac{\ip r{z-a}}{8\Lambda}+\frac1{128\,\Lambda}\sum_i\frac{\rad_i^2}{W_i}\norm{r_i}^2
\ \le\ -\frac{\ip r{z-a}}{8\Lambda}+\frac{\norm r^2}{128\,\Lambda}.
\end{equation}
Now $r=G(z)+C(F(z)-\hw)$, where the second term has norm at most $\zeta$. Hypothesis~(b) of
\autoref{thm:solver} and $\norm r^2\le2\norm{G(z)}^2+2\zeta^2$ give
\[
\ip r{z-a}\ \ge\ \tfrac12\norm{G(z)}^2+c_0\cW(z,a)-\zeta\norm{z-a}
\ \ge\ \tfrac14\norm r^2+c_0\cW(z,a)-\zeta\norm{z-a}-\tfrac12\zeta^2 .
\]
Insert this into \eqref{eq:exp1}. The coefficient of $\norm r^2$ is
$-\frac1{32}+\frac1{128}\le-\frac1{64}$. By \eqref{eq:PiW}, $\cW(z,a)\ge\Pi_\Sigma/20$. And by
\autoref{lem:inv}(b), $\zeta(\norm{z-a}+\frac12\zeta)\le\zeta\,(\sqrt2D+\frac32)M\le3(D+1)M\zeta$, so the
error term is at most $3(D+1)M\zeta/(8\Lambda)=b_0$.
\end{proof}

Before the cleanup, the expected displacement of block $i$ is $-\rad_i^2r_i/(8\Lambda)$. In
\eqref{eq:exp1} it is paired with the gradient $(z_i-a_i)/\rad_i^2$ of the potential, so the radii
cancel and the first term is $-\ip r{z-a}/(8\Lambda)$. This cancellation is exact only if the step of
block $i$ uses the same weight $W_i$ with which the block is sampled.

\paragraph{Move 2: doubling.}
\begin{lemma}[Doubling]\label{lem:double}
Let $\rad\ge1$ and $\rad<\norm{z_i}\le\frac{17}{16}\rad$. Then
\[
\Pi_i(z_i,2\rad)+\Upsilon_i(2\rad)\le\Pi_i(z_i,\rad)+\Upsilon_i(\rad).
\]
\end{lemma}
So a doubling is free of charge. The proof compares the two quadratic functions of $q$
(Appendix~\ref{app:solver}).

\paragraph{Move 3: a trial.}
\begin{lemma}[Halving a radius]\label{lem:halve}
Let $\rad\ge2$. For every $z_i$,
\[
\Pi_i(z_i,\rad/2)\le4\,\Pi_i(z_i,\rad)\qquad\text{and}\qquad
\Upsilon_i(\rad)-\Upsilon_i(\rad/2)=\min\big\{\tfrac1{64},\Upsilon_i(\rad)\big\}.
\]
Moreover, at a clean state let $\Upsilon^{\downarrow}$ be the sum of
$\min\{\frac1{64},\Upsilon_i(\rad_i)\}$ over the eligible blocks. Then
\begin{equation}\label{eq:stale}
\cV\le3J\,\big(\Pi_\Sigma+\Upsilon^{\downarrow}\big).
\end{equation}
\end{lemma}
The proof is in Appendix~\ref{app:solver}. Inequality \eqref{eq:stale} says that the potential is
controlled by its first part and by what the trials can remove. A block that is not eligible and has a
stale radius has $\Pi_i\ge\frac1{128}$, so it is paid for by the first part.

\paragraph{Move 4: cleanup.}
\begin{lemma}[Cleanup]\label{lem:cleanup}
Let a state satisfy \eqref{eq:R}, and let $\rad$ be a violating level with bucket $\mathcal I$. Then $\rad\ge2$,
and replacing $(z_i,\rad_i)$ by $(z_i/2,\rad/2)$ for all $i\in\mathcal I$ changes the potential by at most
$-|\mathcal I|/128$.
\end{lemma}
The proof (Appendix~\ref{app:solver}) uses no information about the direction of $z_i$: the term $-\ip{\bar z}{\bar a}$ is bounded by
its worst case. A cleanup may move a block away from its solution, and the bound $5q$ accounts for this.

\subsection{The drift inequality}\label{sec:drift}

The next proposition combines the four moves. In expectation one iteration lowers the potential by the factor
$1-\lambda$, up to the error $b_0$ of the evaluations. The two further terms are needed for the running time: the term with
$\norm r^2$ pays for the expensive walks of the sampler in \autoref{sec:sampler}, and the term with $U$ pays for the
cleanup changes.

\begin{proposition}[Drift]\label{prop:drift}
Consider one iteration of Algorithm~1 that starts at a clean state with potential $\cV$ and cached
residual $r$. Let $\cV^+$ be the potential after the iteration, and let $U$ be its number of cleanup
changes. Then
\begin{equation}\label{eq:drift}
\E\Big[\cV^++\frac U{128}\Big]\ \le\ (1-\lambda)\,\cV-\frac{\norm r^2}{64\,\Lambda}+b_0 ,
\end{equation}
where the expectation is over the random choices of this iteration.
\end{proposition}
\begin{proof}
Let $\cV'$ be the potential after lines~3 to~5, before the cleanup. The state then satisfies
\eqref{eq:R} by \autoref{lem:inv}. Each round of the cleanup lowers the potential by at least
$\frac1{128}$ times the size of its bucket, by \autoref{lem:cleanup}, so $\cV^+\le\cV'-U/128$ on every
outcome.

A step changes only $\Pi_\Sigma$ while the radii are fixed, and the doubling that may follow does not
increase the potential, by \autoref{lem:double}; its hypothesis holds by \autoref{lem:inv}. So by
\autoref{lem:step} the steps contribute at most
$-\norm r^2/(64\Lambda)-c_0\Pi_\Sigma/(160\Lambda)+b_0$ to $\E[\cV']-\cV$. A trial on an eligible block
changes the potential by at most $3\Pi_i(z_i,\rad_i)-\min\{\frac1{64},\Upsilon_i(\rad_i)\}$, by
\autoref{lem:halve}. A trial on another block changes nothing, and $0\le3\Pi_i$. Each trial has
probability $\gamma/\Lambda$, so the trials contribute at most
$\gamma\,(3\Pi_\Sigma-\Upsilon^{\downarrow})/\Lambda$. Because $c_0/160=12\gamma$, the sum is
\[
\E[\cV']-\cV\ \le\ -\frac{\norm r^2}{64\Lambda}+b_0-\frac\gamma\Lambda\big(9\,\Pi_\Sigma+\Upsilon^{\downarrow}\big)
\ \le\ -\frac{\norm r^2}{64\Lambda}+b_0-\frac{\gamma}{3J\Lambda}\,\cV ,
\]
where the last step is \eqref{eq:stale}. This is \eqref{eq:drift}.
\end{proof}

Let $\cV_k$, $r_k$ and $U_k$ be the potential and the cached residual at the start of iteration $k$ and
the number of cleanup changes in iteration $k$, and let $\E_k$ be the expectation conditional on the
state at the start of iteration $k$. Then \eqref{eq:drift} reads
$\E_k[\cV_{k+1}+U_k/128]\le(1-\lambda)\cV_k-\norm{r_k}^2/(64\Lambda)+b_0$.

\begin{remark}[Inexact evaluations]\label{rem:inexact}
With exact evaluations $\zeta=0$ and $b_0=0$, and $\cV_k$ is a nonnegative supermartingale. With
$\zeta>0$ it need not be one. In one dimension take $C=1$, $F=0$, $h=0$, so that $G(z)=z$ and $a=0$;
\eqref{eq:star-intro} holds with $c_0=\frac12$. At the state $z=0$, $\rad=1$ with the cached value
$\hw=\zeta$, the residual is $r=-\zeta\ne0$, and a step raises the potential from $0$. The proofs below
use only \eqref{eq:drift}; Appendix~\ref{app:solver} gives two compensated sequences that are
supermartingales.
\end{remark}

\subsection{The number of iterations}\label{sec:horizon}

After $T$ iterations the potential is so small that the residual passes the test of line~9 with good probability. On
the way, the total residual and the total number of cleanup changes are $O(M)$; the implementation needs these two
bounds.

\begin{proposition}[Horizon]\label{prop:horizon}
Run the ideal chain for $T$ iterations with the constants of \autoref{tab:const}. Then:
\begin{enumerate}
\item[(a)] $\E[\cV_T]\le \cV_*$;
\item[(b)] $\E\big[\sum_{k<T}\big(U_k/128+\norm{r_k}^2/(64\Lambda)\big)\big]\le5M$, so
$\E\big[\sum_{k<T}U_k\big]\le640\,M$ and $\E\big[\sum_{k<T}\norm{r_k}^2/\Lambda\big]\le320\,M$;
\item[(c)] with probability at least $\frac78$ the final state has $\norm{G(z_T)}\le\varepsilon/4$, and
then the test in line~9 succeeds;
\item[(d)] whenever the test in line~9 succeeds, $\norm{G(z)}\le\frac34\varepsilon$ and
$\norm{\hw-F(z)}\le\frac14\varepsilon$, and every block of $z$ has norm at most $DM$;
\item[(e)] $T=O\big(c_0^{-1}M^2\log^2(2n)\big)$, and $1/\zeta$ is bounded by a polynomial in $n$.
\end{enumerate}
\end{proposition}
The proof is in Appendix~\ref{app:solver}. The horizon $T$ is set by the slowest part of the
potential, the radii that are too large; when no bucket overflows, they decay only through the trials of
line~5. The numbers $M$
and $c_0$ are promises of the caller. The proofs of \autoref{lem:inv}(c) and \autoref{lem:cleanup} use
them, and the test in line~9 certifies only the residual of the returned point. In a stage of the
method they are supplied by \autoref{lem:root} and \autoref{prop:star}.

\section{Implementation in nearly quadratic time}\label{sec:impl}

As stated, every iteration of Algorithm~1 computes the residual $r$, which costs $n^2$ operations. This section
implements an iteration in $\Otil(1)$ amortized expected time and proves \autoref{thm:solver}. \emph{Row caches}
provide the block $r_i$ of a selected block (\autoref{sec:rows}), and a sampler draws the event of line~3 without
knowing $r$, from estimates of $\norm r^2$ and a rejection step (\autoref{sec:sampler}). The implemented process does
not have the law of the ideal chain, but it can be coupled with a chain that has this law, and the two agree up to
an event of probability at most $1/(128n^4)$ per attempt (\autoref{sec:shadow}). The design is that of
\cite[Section~5.4]{JKZ26}, adapted to blocks and radii.

\paragraph{The principle.} A block with a large radius is selected often, because its weight is at
least $\rad_i^2$, and there are few such blocks, at most $2DM/\rad$ of radius at least $\rad$. A block
with a small radius has a small base weight $\rad_i^2$. It is selected more often only through the
part $\norm{r_i}^2$ of its weight, and these selections are charged to the sum
$\sum_k\norm{r_k}^2/\Lambda$, which \autoref{prop:horizon} bounds. So we keep the residual of a block
ready to the extent that its radius is large: block $i$ stores the contributions to $r_i$ of all blocks
with a smaller radius, and it collects the contributions of the at most $2DM/\rad_i$ other blocks when
it is selected. The radii serve as the labels of \cite[Theorem~5.13]{JKZ26}.

\subsection{Row caches}\label{sec:rows}

Let $C_{ij}\in\R^{n_i\times n_j}$ be the blocks of $C$. Besides $z$, $\hw$ and the radii, the structure
stores for every level the list of its blocks and their number, and for every block the vector
\begin{equation}\label{eq:cache}
\cache_i=\sum_{j:\ \rad_j<\rad_i}C_{ij}\,\hw_j\ \in\R^{n_i}.
\end{equation}

\begin{lemma}[Row caches]\label{lem:rows}
The following operations keep \eqref{eq:cache} true. Their costs are counted in operations on blocks,
each of which takes $O(n_{\max}^2)$ arithmetic operations, plus $O(J)$ for moving between the lists of
the levels.
\begin{enumerate}
\item[(a)] \emph{Residual of block $i$}: return
$r_i=z_i-h_i-\cache_i-\sum_{j:\rad_j\ge\rad_i}C_{ij}\hw_j$. Cost: the number of blocks with
$\rad_j\ge\rad_i$.
\item[(b)] \emph{New value $\hw_i'$ of $\hw_i$}: add $C_{ji}(\hw_i'-\hw_i)$ to $\cache_j$ for every $j$
with $\rad_j>\rad_i$, then replace $\hw_i$. Cost: the number of blocks with $\rad_j>\rad_i$.
\item[(c)] \emph{Raise $\rad_i$ from $\rad$ to $2\rad$}: add $\sum_{j\ne i:\rad_j=\rad}C_{ij}\hw_j$ to
$\cache_i$, subtract $C_{ji}\hw_i$ from $\cache_j$ for every $j$ with $\rad_j=2\rad$, then move $i$ to
the list of level $2\rad$. Cost: the number of blocks of the levels $\rad$ and $2\rad$.
\item[(d)] \emph{Lower $\rad_i$ from $\rad$ to $\rad/2$}: subtract $\sum_{j:\rad_j=\rad/2}C_{ij}\hw_j$
from $\cache_i$, add $C_{ji}\hw_i$ to $\cache_j$ for every $j\ne i$ with $\rad_j=\rad$, then move $i$ to
the list of level $\rad/2$. Cost: the number of blocks of the levels $\rad/2$ and $\rad$.
\end{enumerate}
At the initial state all radii are $1$ and all caches are $0$. A change of $z_i$ alone changes no cache.
\end{lemma}
Each operation is checked against \eqref{eq:cache} in Appendix~\ref{app:solver}. While no radius changes, a block pays nothing for new values of blocks with the same or a larger radius.
A change of a radius, (c) or (d), also updates the rows whose strict comparison with this radius changes.
A block reads the
current values of the blocks with the same or a larger radius when it is itself selected. So no stored quantity is ever out of date.

\begin{lemma}[Cost of one update]\label{lem:cost}
At a clean state, let block $i$ be selected for a step. Computing $r_i$, moving $z_i$, refreshing $\hw_i$
and raising $\rad_i$ if necessary costs $O(J+DM/\rad_i)$ operations on blocks and one evaluation of
$F_i$. A trial on a block, and one cleanup change, each cost $O(J+m)$ operations on blocks and at most
one evaluation.
\end{lemma}
The proof counts the blocks of radius at least $\rad_i$ with \autoref{lem:inv}(a)
(Appendix~\ref{app:solver}).

\subsection{Drawing the event}\label{sec:sampler}

The probability of a step on block $i$ is $W_i/\Lambda=\rad_i^2/\Lambda+\norm{r_i}^2/\Lambda$. The first
part is known. A balanced binary tree over the blocks with the masses $\rad_i^2$ at its leaves and
partial sums at its inner nodes returns block $i$ with probability $\rad_i^2/\sum_j\rad_j^2$ in
$O(\log m)$ operations, and it is updated in $O(\log m)$ operations when a radius changes
\cite[Theorem~5.11]{JKZ26}. The second part is not known, because $r$ is not computed. For it we use a
sampler on the $n$ scalar coordinates of
\[
r=z-C\hw-h=\big[\,I\ \ {-C}\ \ {-h}\,\big]\,(z,\hw,1)^\top .
\]
It finds a scalar coordinate $j$ with probability $r_j^2/\Lambda$, and the step is then made on the block
that contains $j$.

\paragraph{The sketch tree.} Let $Y=\lceil\log_2(2n)\rceil$. Take a balanced binary tree whose leaves
are the $n$ scalar coordinates. It has fewer than $2n$ nodes and depth at most $Y$. A node $\cN$ is
identified with its set of coordinates, and its \emph{energy} is $E_\cN=\norm{r_\cN}^2$; the energy of
the root is $E=\norm r^2$. Every node has $V=V_{\mathrm g}V_{\mathrm a}$ independent uniformly random
sign vectors $\varsigma\in\{-1,+1\}^{\cN}$, in $V_{\mathrm g}$ groups of
\[
V_{\mathrm a}=160000\,Y^2
\]
vectors, where $V_{\mathrm g}=O(\log(2n))$ is the smallest odd number with
$2^{-V_{\mathrm g}/2}\le1/(256\,n^5(T+1))$. The \emph{estimate} $\widehat E_\cN$ is the median, over the
groups, of the average of $\ip\varsigma{r_\cN}^2$ over a group. For a leaf $\{j\}$ the estimate is
$r_j^2$ exactly. A state is \emph{accurate} for the sign vectors if
\begin{equation}\label{eq:accurate}
\Big(1-\frac1{100\,Y}\Big)E_\cN\ \le\ \widehat E_\cN\ \le\ \Big(1+\frac1{100\,Y}\Big)E_\cN
\qquad\text{for every node }\cN .
\end{equation}
For every node and every sign vector the structure stores the static row vector
$\varsigma^\top[\,I\ {-C}\ {-h}\,]_{\cN}$ of length $2n+1$, where the subscript selects the rows of
$\cN$. Its product with $(z,\hw,1)$ is $\ip\varsigma{r_\cN}$. The nodes of one depth are disjoint, so all
these vectors are computed in $O(Vn^2Y)$ operations and stored in $O(Vn^2)$ space. For the root the $V$
numbers $\ip\varsigma r$ and the estimate $\widehat E$ are kept up to date, at a cost of $O(V)$ per
changed block of $z$ or $\hw$. For the other nodes the estimates are computed on demand, in $O(Vn)$
operations per node. Here
$V=O(\log^3(2n))$.

\begin{figure}[t]
\centering
\fbox{\begin{minipage}{0.93\linewidth}
\textbf{Algorithm 2} (the event of line~3 of Algorithm~1, without the residual).

\smallskip
\begin{algolines}
\item $\widehat E\leftarrow$ the estimate of the root;\quad$\varSigma\leftarrow\sum_i\rad_i^2$.\quad
\textbf{if} $\varSigma+\gamma m+2\widehat E>\Lambda$ \textbf{then} abort.
\item Start a uniformly random number $t\in[0,1)$.
\item \textbf{if} $t<\varSigma/\Lambda$ \textbf{then return} ``step on block $i$'', with $i$ drawn with
probability $\rad_i^2/\varSigma$.
\item \textbf{if} $t<(\varSigma+\gamma m)/\Lambda$ \textbf{then return} ``trial on block $i$'', with $i$
uniformly random.
\item \textbf{if} $t\ge(\varSigma+\gamma m+2\widehat E)/\Lambda$ \textbf{then return} ``nothing''.
\item $\cN\leftarrow$ the root;\quad$\pi\leftarrow1$.\algocomment{walk}
\item \textbf{while} $\cN$ is not a leaf \textbf{do}
\begin{algobody}
\item Compute the estimates $\widehat E'$, $\widehat E''$ of the two children of $\cN$.\quad
\textbf{if} $\widehat E'+\widehat E''=0$ \textbf{then} abort.
\item Replace $\cN$ by its first child with probability $\widehat E'/(\widehat E'+\widehat E'')$ and by
its second child otherwise; multiply $\pi$ by the probability of the choice made.
\end{algobody}
\item Let $\{j\}=\cN$. Compute $r_j$ exactly.\quad\textbf{if} $r_j^2>2\widehat E\pi$ \textbf{then} abort.
\item With probability $r_j^2/(2\widehat E\pi)$ \textbf{return} ``step on the block that contains $j$'';
otherwise \textbf{return} ``nothing''.
\end{algolines}
\end{minipage}}
\end{figure}

When Algorithm~2 returns a step on block $i$, the step of line~4 of Algorithm~1 is made with the exact
block residual $r_i$ from \autoref{lem:rows} and the full weight $W_i=\rad_i^2+\norm{r_i}^2$, whichever
of the two branches selected the block. An abort ends the attempt, which then counts as failed.

\paragraph{Random numbers.} A uniformly random number is given by its binary digits. They are fair bits, and
they are revealed one at a time. After each digit the number is uniform on a dyadic interval, and its
comparison with a threshold is decided as soon as the threshold is not in the interior of this interval. A
further digit decides an open comparison with probability at least $\frac12$, whatever the earlier digits
and the threshold are. So a comparison ends with probability one and reveals at most two further digits in
expectation, but no number of digits suffices on every outcome. We therefore count separately: the digits,
for which we bound only the expectation, and all other operations, for which we also need bounds that hold on
every outcome. From here to the end of the section, \emph{operations} are the operations of the second kind.
Line~2 starts one random number for the comparisons of lines~3 to~5; the choice of the block in lines~3
and~4, every choice in line~9 and the test in line~11 use new numbers.

\begin{lemma}[Sampler]\label{lem:sampler}
\begin{enumerate}
\item[(a)] Let a clean state be chosen independently of the sign vectors. The probability that it is
not accurate is at most $1/(128\,n^4(T+1))$.
\item[(b)] At an accurate clean state, Algorithm~2 does not abort, and it returns a step on block $i$
with probability exactly $W_i/\Lambda$ and a trial on block $i$ with probability exactly
$\gamma/\Lambda$, for every $i$.
\item[(c)] On every outcome, Algorithm~2 makes $O(Y+\log m)$ comparisons of random numbers with thresholds, and
it takes $O(\log m)$ operations if it returns in lines~3 to~5 and $O(VnY)=\Otil(n)$ operations otherwise. At an
accurate clean state it reaches line~6 with probability at most $3E/\Lambda$.
\end{enumerate}
\end{lemma}
The proof is in Appendix~\ref{app:solver}. Part (a) is Chebyshev's inequality for the group averages and
a union bound over the nodes. For (b), the ratios of the energies of the nodes telescope along the path
to a leaf $\{j\}$, so at an accurate state the leaf is reached with a probability
$\pi_j\ge e^{-0.03}r_j^2/E$; the walk starts with probability $2\widehat E/\Lambda$, and the rejection
in line~11 cancels the estimates:
\begin{equation}\label{eq:reject}
\frac{2\widehat E}\Lambda\cdot\pi_j\cdot\frac{r_j^2}{2\widehat E\pi_j}=\frac{r_j^2}\Lambda .
\end{equation}

\begin{remark}[States that are not accurate]\label{rem:notaccurate}
At a clean state that is not accurate the returned event need not have the ideal law, also when
Algorithm~2 does not abort. Identity \eqref{eq:reject} needs that the leaf $\{j\}$ is reached with positive probability. Let a node $\cN=\{1,2\}$ have $r_\cN=(1,1)$, and let all its sign
vectors be $(+1,-1)$, which has positive probability. Then $\widehat E_\cN=0$ and $E_\cN=2$. If the
sibling of $\cN$ has a positive estimate, the walk never enters $\cN$, line~8 does not abort, and the
coordinates $1$ and $2$ are found with probability $0$ in place of $r_j^2/\Lambda$. What holds at every
clean state is this. If line~1 does not abort, lines~3 and~4 have their ideal probabilities. For every
coordinate $j$, the probability that the walk ends in $\{j\}$ and is accepted is $r_j^2/\Lambda$ if the
leaf is reached with a positive probability $\pi_j$ and $r_j^2\le2\widehat E\pi_j$, and it is $0$
otherwise. So every step has at most its ideal probability, with equality at accurate states. The
proofs below use the law of the events only at accurate states. The output is certified by the exact
test of line~9, and the work after a state that is not accurate, apart from the random digits, is bounded on
every outcome.
\end{remark}

\subsection{The coupling with the ideal chain}\label{sec:shadow}

\autoref{lem:sampler}(a) is a statement about a state that does not depend on the sign vectors. The
states of an attempt do depend on them, through the events that Algorithm~2 returns. The following
coupling removes the dependence, as in \cite[Lemma~A.4]{JKZ26}: by \autoref{lem:sampler}(b), an accurate
state hides the sign vectors completely.

Fix one attempt. Let $\boldsymbol\varsigma$ denote all sign vectors of the attempt, drawn at its start. For
$k=0,1,\dots$ let $\cR_k$ be an infinite sequence of fair bits, such that $\boldsymbol\varsigma$ and the
$\cR_k$ are independent; iteration $k$ takes all its random numbers from $\cR_k$. For a clean
state $\mathsf s=(z,\rad)$ let
\[
\mathrm{Impl}(\mathsf s,\boldsymbol\varsigma,\cR)\qquad\text{and}\qquad\mathrm{Ideal}(\mathsf s,\cR)
\]
be the results of one iteration from $\mathsf s$ with the bits $\cR$: for $\mathrm{Impl}$, line~3 of
Algorithm~1 is executed by Algorithm~2 with the sign vectors $\boldsymbol\varsigma$, and the result is the next
clean state or ``abort''; for $\mathrm{Ideal}$, the event of line~3 is drawn with its ideal
probabilities. (With probability one all comparisons of random numbers end. On the exceptional event of
probability zero let both results be $\mathsf s$.) Lines~4 to~7 are deterministic once the event is given. The cached values $\hw$ are a
deterministic function of $z$, so whether a state is accurate depends only on the state and on
$\boldsymbol\varsigma$. The \emph{attempt} is the sequence
\[
\widetilde X_0=\mathsf s_0,\qquad \widetilde X_{k+1}=\mathrm{Impl}(\widetilde X_k,\boldsymbol\varsigma,\cR_k),
\]
where $\mathsf s_0$ is the initial state and the sequence stays at ``abort'' once it is there. The \emph{shadow
chain} is the sequence
\[
X_0=\mathsf s_0,\qquad X_{k+1}=\begin{cases}\mathrm{Impl}(X_k,\boldsymbol\varsigma,\cR_k)&\text{if $X_k$ is accurate for
$\boldsymbol\varsigma$},\\ \mathrm{Ideal}(X_k,\cR_k)&\text{otherwise.}\end{cases}
\]
Let $k^*\le T+1$ be the first index $k\le T$ for which $X_k$ is not accurate, and $k^*=T+1$ if there is
none.

\begin{lemma}[Shadow chain]\label{lem:shadow}
\begin{enumerate}
\item[(a)] The shadow chain is well defined, it has the law of the ideal chain, and it is independent of
$\boldsymbol\varsigma$.
\item[(b)] $\Pr[k^*\le T]\le1/(128\,n^4)$.
\item[(c)] $\widetilde X_k=X_k$ for all $k\le\min\{k^*,T\}$. In particular the attempt does not abort before
iteration $k^*$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $k\ge0$. The states $X_0,\dots,X_k$ are functions of $\boldsymbol\varsigma$ and
$\cR_0,\dots,\cR_{k-1}$, so $\cR_k$ is independent of $(\boldsymbol\varsigma,X_0,\dots,X_k)$. Condition
on $(\boldsymbol\varsigma,X_0,\dots,X_k)$. If $X_k$ is accurate for $\boldsymbol\varsigma$, then
$\mathrm{Impl}(X_k,\boldsymbol\varsigma,\cR_k)$ is not an abort and has the ideal transition law at $X_k$, by
\autoref{lem:sampler}(b). If $X_k$ is not accurate, $\mathrm{Ideal}(X_k,\cR_k)$ has this law by
definition. So in both cases the conditional law of $X_{k+1}$ is the ideal transition law at $X_k$,
which does not depend on $\boldsymbol\varsigma$. By induction on $k$, the conditional law of $(X_0,\dots,X_k)$
given $\boldsymbol\varsigma$ is the law of the ideal chain, for every value of $\boldsymbol\varsigma$.

(b) By (a) each $X_k$ is a clean state that is independent of $\boldsymbol\varsigma$. By \autoref{lem:sampler}(a)
it is not accurate with probability at most $1/(128n^4(T+1))$. Sum over $k=0,\dots,T$.

(c) Let $k<k^*$ and $\widetilde X_k=X_k$. Then $X_k$ is accurate, so
$\widetilde X_{k+1}=\mathrm{Impl}(X_k,\boldsymbol\varsigma,\cR_k)=X_{k+1}$, and this is not an abort.
\end{proof}

All statements about the ideal chain, in particular \autoref{prop:horizon}, hold for the shadow chain
without any conditioning. The attempt itself need not have the law of the ideal chain, and the shadow
chain conditioned on $k^*>T$ need not have it either. The proof of \autoref{thm:solver} uses the shadow
chain for the probability of success and for the work before iteration $k^*$, and, apart from the random
digits, a bound that holds on every outcome for the work from iteration $k^*$ on.

\subsection{Total work}\label{sec:work}

\begin{proof}[Proof of \autoref{thm:solver}]
The algorithm repeats independent attempts until one returns a pair $(z,\hw)$. An attempt draws new
sign vectors, builds the structures of Sections~\ref{sec:rows} and~\ref{sec:sampler}, and runs
Algorithm~1 with line~3 executed by Algorithm~2 and with the residual of the selected block from
\autoref{lem:rows}. Line~9 is evaluated by one product of $C$ with a vector.

\emph{Output.} By \autoref{prop:horizon}(d) every returned pair satisfies the claims of the theorem:
$\norm{G(z)}\le\varepsilon$, $\norm{\hw-F(z)}\le\varepsilon/4$, $\norm{z-C\hw-h}\le\varepsilon/2$, and
the blocks of $z$ have norm at most $DM=4096\,M$. This holds with certainty, whatever the sign vectors
are: line~9 is an exact test, and by \autoref{lem:inv} the moves keep every state clean for every
choice of the events. The algorithm ends with probability one.

\emph{Success.} By \autoref{lem:shadow}(b) and (c), with probability at least $1-1/(128n^4)$ the final
state of the attempt is $X_T$. By \autoref{lem:shadow}(a) and \autoref{prop:horizon}(c), $X_T$ passes
the test of line~9 with probability at least $\frac78$. So an attempt succeeds with probability at least
$\frac78-\frac1{128}\ge\frac34$.

\emph{Work before iteration $k^*$.} Let $\mathsf w_k$ be the number of operations of iteration $k$ of
the attempt, without the digits of the random numbers, and $\mathsf w_k=0$ after an abort. The event
$\{k<k^*\}$ is determined by $(\boldsymbol\varsigma,X_0,\dots,X_k)$. On this event the attempt is at the accurate
state $X_k$ by \autoref{lem:shadow}(c), its iteration $k$ is $\mathrm{Impl}(X_k,\boldsymbol\varsigma,\cR_k)$,
and its event has the ideal law given $(\boldsymbol\varsigma,X_0,\dots,X_k)$. Let $r_k$ be the cached residual at
$X_k$ and $U_k$ the number of cleanup changes in the transition from $X_k$ to $X_{k+1}$. The costs of
the branches are as follows. By \autoref{lem:cost} and \autoref{lem:inv}(a), the steps that are selected
in line~3 of Algorithm~2 cost in expectation
\[
\sum_i\frac{\rad_i^2}\Lambda\cdot O\Big(J+\frac{DM}{\rad_i}\Big)
=O\Big(\frac{J\sum_i\rad_i^2+DM\sum_i\rad_i}\Lambda\Big)=O(J)
\]
operations on blocks, and $O(V+\log m)$ further operations and one evaluation each. A trial has
probability $\gamma m/\Lambda$ and costs $O(J+m)$ operations on blocks. A walk has probability at most
$3\norm{r_k}^2/\Lambda$ by \autoref{lem:sampler}(c) and costs $\Otil(n)$ operations, whether it ends in
a step or not. A cleanup change costs $O(J+m)$ operations on blocks, one evaluation, and $O(V+\log m)$
further operations, and finding the violating levels costs $O(J)$ per round. An evaluation costs
$\Otil(1)$ by hypothesis~(c), because its accuracy $\zeta/\sqrt m$ is an inverse polynomial in $n$
(\autoref{prop:horizon}(e)) and its input has norm at most $2DM$ (\autoref{lem:inv}). So
\[
\E\big[\mathbf 1_{\{k<k^*\}}\,\mathsf w_k\ \big|\ \boldsymbol\varsigma,X_0,\dots,X_k\big]\ \le\
\mathbf 1_{\{k<k^*\}}\Big(\Otil(1)+\Otil(n)\Big(\frac{\gamma m}\Lambda+\frac{3\norm{r_k}^2}\Lambda+
\E\big[U_k\ \big|\ \boldsymbol\varsigma,X_0,\dots,X_k\big]\Big)\Big).
\]
Drop the indicator on the right, take expectations and sum over $k<T$. The right side then refers to
the shadow chain alone, which has the ideal law. By \autoref{prop:horizon}(b), (e) and
$\gamma T/\Lambda\le3J(\log_2(8M/\cV_*)+1)+1$, the expected work before iteration $k^*$, with the
set-up, is
\[
\Otil\Big(n^2+T+n\Big(\frac{\gamma mT}\Lambda+960\,M+640\,M\Big)\Big)=\Otil(n^2).
\]
The set-up consists of $O(Vn^2Y)$ operations for the sketch tree, $O(n^2)$ for the initial residual and
the root sketches, and $m$ evaluations.

\emph{Work from iteration $k^*$ on.} Here the law of the events is not known, and we use bounds that hold on every
outcome; the digits are again not counted. On every outcome, an iteration costs $\Otil(n)$ operations plus
$\Otil(n)$ per cleanup change, and by \autoref{lem:inv} there are at most $T$ cleanup changes in the
attempt. So the work from iteration $k^*$ on is at most $\Otil(nT)=\Otil(n^3)$ on every outcome, and it is not
zero only if $k^*\le T$, which has probability at most $1/(128n^4)$. So its expectation is $\Otil(1)$. The test of line~9 costs $O(n^2)$.

\emph{Random digits.} By \autoref{lem:sampler}(c) an attempt makes at most $O(T\log(2n))$ comparisons on every
outcome. Given everything that happened before a comparison, it reveals at most two digits in expectation,
at accurate states and at others, and each digit costs $O(1)$ arithmetic operations. So the expected number of digits of
an attempt and the expected cost of handling them are $O(T\log(2n))=\Otil(n^2)$. The $O(Vn^2)$ bits of the
sign vectors are drawn in the set-up.

\emph{Restarts.} So one attempt succeeds with probability $\mathsf p\ge\frac34$ and has expected work
$\mathsf w=\Otil(n^2)$, failed attempts included. The attempts are independent and have the same law.
Attempt $j$ is made if and only if the attempts before it failed, which is independent of attempt $j$
and has probability $(1-\mathsf p)^{j-1}$. So the expected total work is
$\sum_{j\ge1}(1-\mathsf p)^{j-1}\mathsf w=\mathsf w/\mathsf p\le\frac43\mathsf w$. No independence
between the work and the success of one attempt is used.
\end{proof}

The integers $J$, $Y$ and $V_{\mathrm g}$ are defined with binary logarithms of numbers that are polynomial
in $n$ and $1/\varepsilon$, so they are found by doubling. The number $T$ is the smallest integer that is at
least a given real number; doubling and then binary search find it. This takes $O(\log(2n))$ operations.

Most iterations end in line~5 of Algorithm~2 with ``nothing''. They can be skipped exactly: the number of
consecutive iterations of this kind is geometric, with a parameter that the algorithm knows. An attempt can also
end as soon as the estimate $\widehat E$ is small. \autoref{rem:skip} in Appendix~\ref{app:solver} shows that
both changes keep \autoref{thm:solver}.

\section{Following the central path}\label{sec:path}

This section proves \autoref{thm:main}. The compact-block program is lifted to a program over cones with one
artificial variable (\autoref{sec:lift}). A few Newton steps from the given approximate centres lead to a point of
the lifted program that is nearly central at $\tau=1$, so there is no separate first phase (\autoref{sec:start}). A
stage halves $\tau$ with one call of the solver (\autoref{sec:stage}); it needs the evaluation of the block maps
(\autoref{sec:proxeval}). After $O(\log(n/\delta))$ stages the base point of the iterate is a $\delta$-solution
(\autoref{sec:round}). The proofs of
Lemmas~\ref{lem:exist}, \ref{lem:init}, \ref{lem:proxeval}, \ref{lem:stage} and~\ref{lem:round} are in Appendix~\ref{app:path}.

\subsection{The lifted problem}\label{sec:lift}

Two variables are added for two different purposes. The heights make every block a cone, which gives the curvature.
One artificial variable makes a known point feasible, which gives the start and the known direction of the final error.

Fix a compact-block program \eqref{eq:model} and $\delta\in(0,\frac12]$. For every block let $\hK_i$ and
$\Phi_i$ be the cone and the barrier of \autoref{lem:homog} for the given number $\nu_i$, with degree
$\mu_i=28\,\nu_i$. The lifted
variable is
\[
\hx=\big((u_1,\theta_1),\dots,(u_m,\theta_m),\kappa\big)\in\R^{n+m+1},\qquad(u_i,\theta_i)\in\hK_i,\quad
\kappa\ge0,
\]
and the \emph{lifted problem} is
\begin{equation}\label{eq:lifted}
\min\ \chi\,c^\top u+\kappa\qquad\text{subject to}\qquad Au+(b-Ax^0)\,\kappa=b,\qquad\theta_i=1\
\ (i=1,\dots,m),
\end{equation}
where $x^0$ is a point in the interior of $K$ that \autoref{sec:start} fixes, and $\chi=\delta/(10LR)$ is
the \emph{cost scale}. We write the problem as
$\min\{\hc^\top\hx:\hA\hx=\hb,\ \hx\in\hK\}$, where $\hK=\hK_1\times\dots\times\hK_m\times\R_{\ge0}$,
$\hA\in\R^{(d+m)\times(n+m+1)}$, and $\hc$ has the entries $\chi c$ in the coordinates $u$, $0$ in the
heights, and $1$ in the coordinate $\kappa$. The barrier is
\[
\hPhi(\hx)=\sum_{i=1}^m\Phi_i(u_i,\theta_i)-\log\kappa .
\]
The \emph{artificial variable} $\kappa$ measures the infeasibility: a lifted feasible point has
$Au-b=-\kappa\,(b-Ax^0)$. Its column makes $x^0$ feasible at $\kappa=1$, and its cost
keeps it small: at the end $\kappa\le\frac\delta4$ (\autoref{lem:round}). For a fixed $\delta$ the minimizer of the
lifted problem can have $\kappa>0$, and the method does not need $\kappa=0$. This is the construction of \cite[Lemma~D.2]{LSZ19}, combined with the
homogenization.

The lifted problem has $n+m+1$ variables, $d+m$ equations, and $m+1$ blocks of dimension at most
$n_{\max}+1$. The matrix $\hA$ has full row
rank, because $A$ has and the $m$ rows $\theta_i=1$ involve separate columns. The barrier is a sum of
self-concordant, logarithmically homogeneous barriers with the degrees $\mu_1,\dots,\mu_m$ and $1$. We
put
\[
N=1+\sum_{i=1}^m\mu_i,\qquad\mu_{\max}=\max_i\mu_i,\qquad M=4N,\qquad\beta=\tfrac1{10}.
\]
Then $N=O(n)$, because $m\le n$ and $\nu_i\le\nu_{\max}$, and $m+1\le N$. The results of
Sections~\ref{sec:fixed} and~\ref{sec:root} apply to the lifted problem, with $\hPhi$ in the place of
$\phi$ and of $\Phi$.

\begin{lemma}[Centres exist]\label{lem:exist}
For every $\tau>0$ the lifted problem has exactly one $\tau$-central pair.
\end{lemma}
\subsection{The start}\label{sec:start}

The base point $x^0$ must be close to the analytic centres of all blocks together. The given approximate
centres have a decrement of at most $\frac14$ in every block, and Newton's method converges
quadratically from there.

\begin{lemma}[Refined centres]\label{lem:refine}
Let $x_i^{\mathrm c}$ be interior points of $K_i$ with $\dec_{\phi_i}(x_i^{\mathrm c})\le\frac14$ for
$i=1,\dots,m$. Repeat Newton steps for all $\phi_i$, starting at the $x_i^{\mathrm c}$, until the points
$x_i^0$ satisfy
\begin{equation}\label{eq:refined}
\sum_{i=1}^m\dec_{\phi_i}(x_i^0)^2\ \le\ 10^{-4} .
\end{equation}
All points are interior, and at most $\lceil\log_2\log_2(50\sqrt m)\rceil$ rounds are made, each with one
Newton step per block. Every round, and the last test, takes one oracle call and $O(1)$ operations per block. No round is made if \eqref{eq:refined} holds for the given
points, in particular if they are the exact centres.
\end{lemma}
\begin{proof}
By \autoref{lem:newton} the points stay in the interior, and a decrement $\mathsf d\le\frac14$ becomes at
most $\mathsf d^2/(1-\mathsf d)^2\le\frac{16}9\mathsf d^2\le2\mathsf d^2$. So twice the decrement is at
most squared in a round. It is at most $\frac12$ at the start, so after $j$ rounds every decrement is at
most $\frac12\,2^{-2^j}$. If $2^j\ge\log_2(50\sqrt m)$, this is at most $1/(100\sqrt m)$, and
\eqref{eq:refined} holds.
\end{proof}

\begin{lemma}[Start]\label{lem:init}
Let $x_i^0$ be interior points of $K_i$ with \eqref{eq:refined}. Let $\hx^0$ be the point with
$(u_i,\theta_i)=(x_i^0,1)$ for all $i$ and $\kappa=1$, and let $s^0$ be the vector with the entries
$\chi c_i$ in the coordinates $u_i$, the entry $\mu_i-\chi\ip{c_i}{x_i^0}$ in the height of block $i$, and
the entry $1$ in the coordinate $\kappa$. Then
\[
\dnorm{s^0+\nabla\hPhi(\hx^0)}{\hx^0}\ \le\
\frac\delta{10}+\sqrt{14}\,\Big(\sum_{i=1}^m\dec_{\phi_i}(x_i^0)^2\Big)^{1/2}\ <\ 0.0875 ,
\]
and $(\hx^0,s^0)$ is $\beta$-central at $\tau=1$.
\end{lemma}
The proof is in Appendix~\ref{app:path}. The condition \eqref{eq:refined} is a condition on the sum over
the blocks, and a bound on the decrement of each block does not replace it. For $c=0$ the left side of
the last display is at least $\sqrt7\,\big(\sum_i\dec_{\phi_i}(x_i^0)^2\big)^{1/2}$: this is the value of the
pairing for the direction in which $\dot\theta=0$, $\dot\kappa=0$ and
$\dot u_i=\phi_i''(x_i^0)^{-1}\nabla\phi_i(x_i^0)$, divided by the local norm of the direction. So for
$m\ge1429$ blocks that all have the decrement $10^{-3}$ the start is not $\frac1{10}$-central.

\subsection{Evaluating the block maps}\label{sec:proxeval}

Hypothesis~(c) of \autoref{thm:solver} asks for a procedure that evaluates the maps $F_i$. For the
artificial variable the barrier in a frame is $-\log$ up to a constant, and $F(a)=\sqrt{a^2+4}$ is a
formula. For a lifted block the proximal point is the minimizer of a self-concordant function of
bounded dimension, and we compute it by a short path-following method of its own, which starts at a
multiple of the frame point.

\begin{lemma}[Evaluation of a reflected proximal map]\label{lem:proxeval}
Let $g$ be a self-concordant, logarithmically homogeneous barrier of degree $\mu$ for a proper cone in
$\R^{n_0}$, and let $e$ be an interior point with $g''(e)=I$. Let $z\in\R^{n_0}$ and $\zeta'\in(0,1)$. For
$t\in(0,1]$ let $g_t(\xi)=g(\xi)+\frac t2\norm{\xi-z}^2$. The following procedure is deterministic.
\begin{enumerate}
\item[1.] Put $t=t_0=\big(100\,(1+\norm z)\big)^{-2}$ and $\xi=e/\sqrt{t_0}$.
\item[2.] While $t<1$: replace $t$ by $\min\{1,\ (1+\frac1{100(1+\sqrt\mu)})\,t\}$, then replace $\xi$ by
$\xi-g_t''(\xi)^{-1}\nabla g_t(\xi)$.
\item[3.] Replace $\xi$ by $\xi-g_1''(\xi)^{-1}\nabla g_1(\xi)$ until $\dec_{g_1}(\xi)\le\zeta'/3$. Return
$2\xi-z$.
\end{enumerate}
All points $\xi$ are interior points of the cone. The procedure returns a point within $\zeta'$ of
$F(z)=2\prox_g(z)-z$, after
$O\big((1+\sqrt\mu)\log(100(1+\norm z))+\log\log(4/\zeta')\big)$ Newton steps.
\end{lemma}
The procedure uses only gradients and Hessians of $g$ at interior points, and it has no free choice,
so its output is a function of $z$ and $\zeta'$. In a stage, $g$ is a block of $\hPhi\circ S^{-1}$ for a
homogenized barrier $\Phi_i$ of \autoref{lem:homog}, and its gradient and Hessian follow from those of
the given barrier $\phi_i$ by the chain rule, with one oracle call and $O(1)$ arithmetic operations.
Function values of the barriers are never used. The parameter $t$ is increased by multiplications and
compared with $1$, so no logarithm is needed. The whole cone is the domain of every evaluation: no
height is fixed inside it.

\subsection{One stage}\label{sec:stage}

A stage takes a pair $(\hx,s)$ that is $\beta$-central at $\tau$ and returns such a pair for $\tau/2$. It has four
steps; \autoref{tab:stage} lists the quantities.
\begin{enumerate}
\item[1.] \emph{Frame.} Factor the Hessian of the lifted barrier at $\hx$ block by block, $S^\top S=\hPhi''(\hx)$,
and put $e=S\hx$ and $\tilde\sigma=\frac1\tau S^{-\top}s$.
\item[2.] \emph{Reflection.} Compute the orthogonal projection $P$ onto the row space of $\hA S^{-1}$,
with one inversion, and put $Q=I-P$, $C=Q-P$ and $h=2Pe-4Q\tilde\sigma$. The heights are fixed to $1$
here, inside $C$ and $h$, and nowhere else.
\item[3.] \emph{Solve.} Call \autoref{thm:solver} for $z=CF(z)+h$. It returns an approximate solution $z$ and
values $\hw\approx F(z)$.
\item[4.] \emph{Recover.} Return the pair $(\bar\xi,\bar\sigma)$ of \eqref{eq:cayley} for $w=\hw$, in the original coordinates.
\end{enumerate}
Step~4 deserves a comment. The pair \eqref{eq:pair} of $z$ satisfies the nonlinear condition exactly and the
linear conditions approximately. The pair \eqref{eq:cayley} of $\hw$ satisfies the linear conditions exactly and
the nonlinear condition approximately, and the cone estimates convert the Euclidean accuracy of the solver into
the local norm. In \autoref{tab:stage}, $(\xi_z,\sigma_z)$ is the pair \eqref{eq:pair} of $z$, and $\beta_1$, $\beta_2$
are the errors $\bar\xi-\xi_z$ and $\bar\sigma-\sigma_z$ in the local norms at $\xi_z$. So the linear conditions never drift. This is the block form of the recovery step of
\cite{JKZ26,Song26,Companion}.

\begin{table}[t]
\caption{One stage of the method: every quantity, its order for bounded $n_{\max}$ and $\nu_{\max}$, and
its value for a small instance (two blocks with $\nu_i=2$). The orders are in the number $n$ of
variables.}\label{tab:stage}
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
quantity & definition & order & two blocks, $\nu_i=2$\\
\midrule
variables, blocks, equations & $n+m+1$,\ \ $m+1$,\ \ $d+m$ & $O(n)$ & \\
inversion & Schur complement of order $d$ & $O(n)$ & \\
heights & $\theta_i=1$, $m$ rows of $\hA$ & exact & \\
artificial variable & $\kappa>0$, barrier $-\log\kappa$, degree $1$ & & \\
total degree & $N=1+28\sum_i\nu_i$ & $\Theta(n)$ & $113$\\
frame & $S^\top S=\hPhi''(\hx)$,\ $e=S\hx$,\ $\tilde\sigma=\frac1\tau S^{-\top}s$ &
  $\norm e^2=N$,\ $\norm{\tilde\sigma-e}\le\frac1{10}$ & \\
equation & $C=Q-P$,\ $h=2Pe-4Q\tilde\sigma$ & & \\
budget of the solver & $M=4N\ \ge3.2N\ge\sum_i\norm{a_i}$ & $\Theta(n)$ & $452$\\
curvature constant & $c_0=1/(2\mu_{\max})$ & constant & $8.9\cdot10^{-3}$\\
bound on $\norm{H_i^{\pm1/2}}$ & $\Omega=\sqrt{\mu_{\max}(D^2M^2+2\mu_{\max})}$ & $\Theta(n)$ &
  $1.4\cdot10^7$\\
accuracy of the solver & $\varepsilon=1/(100(1+\Omega))$ & $\Theta(n^{-1})$ & $7.2\cdot10^{-10}$\\
target of the potential & $\cV_*=\varepsilon^2/(2048D^2M^2)$ & $\Theta(n^{-4})$ & $7.4\cdot10^{-35}$\\
accuracy, all evaluations & $\zeta$ of \autoref{tab:const} & $\Theta(n^{-5}/\log n)$ & $3.8\cdot10^{-48}$\\
accuracy, one evaluation & $\zeta/\sqrt{m+1}$ & $\Theta(n^{-5.5}/\log n)$ & $2.2\cdot10^{-48}$\\
errors of the new pair & $\norm{\bar\xi-\xi_z},\norm{\bar\sigma-\sigma_z}\le\frac38\varepsilon$;\ \
  $\beta_1,\beta_2<\frac3{800}$ & & \\
centrality of the new pair & $<0.0076$ at $\tau/2$ & & \\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[One stage]\label{lem:stage}
Let $(\hx,s)$ be $\beta$-central at $\tau$ for the lifted problem, $\beta=\frac1{10}$. One can compute a
pair $(\hx^+,s^+)$ that is $0.0076$-central at $\tau/2$ with one inversion of a symmetric positive
definite matrix of order $d$, $O(1)$ products of matrices with at most $n+m+1$ rows and columns, and
$\Otil(n^2)$ further expected time. The output is $0.0076$-central at $\tau/2$ with certainty.
\end{lemma}
The proof is in Appendix~\ref{app:path}. It checks the hypotheses of \autoref{thm:solver} with \autoref{lem:root},
\autoref{prop:star} and \autoref{lem:proxeval}. The accuracy $\varepsilon$ of the solver is chosen with the number
\begin{equation}\label{eq:Omega}
\Omega=\sqrt{\mu_{\max}\,(D^2M^2+2\mu_{\max})},\qquad\varepsilon=\frac1{100\,(1+\Omega)},
\end{equation}
so that Euclidean errors of size $\varepsilon$ are small in the local norms.

The output of a stage is central up to $0.0076$, far inside the tolerance $\frac1{10}$ of the next
stage, and it satisfies the linear conditions exactly. So the errors of the stages do not add up. The
accuracy $\varepsilon$ that a stage asks of the solver is of order $1/n$, whatever $\delta$ is. It
comes from the bound $\norm{z_i}\le DM$ on the output of the solver, through $\Omega$. This number bounds the
square roots of the Hessians of the block barriers and of their inverses in the frame, at the proximal point of $z$.
In the original coordinates there is no such bound in terms of $n$ alone, because $\kappa\le\frac\delta4$ at the end.

\subsection{Rounding, and the proof of the main theorem}\label{sec:round}

\begin{lemma}[Rounding]\label{lem:round}
Let $(\hx,s)$ be $\beta$-central at $\tau$ for the lifted problem, with $\beta\le\frac1{10}$ and
$\tau\,(N+\beta\sqrt N)\le\delta^2/10$. Then the base point $u=(u_1,\dots,u_m)$ of $\hx$ lies in the
interior of $K$, its coordinate $\kappa$ lies in $(0,\frac\delta4]$, and
\[
c^\top u\le\OPT+LR\,\delta\qquad\text{and}\qquad Au-b=-\kappa\,(b-Ax^0).
\]
In particular $\norm{Au-b}_1\le\frac\delta4\big(\norm b_1+R\sum_{i,j}|A_{ij}|\big)$.
\end{lemma}
The proof compares $\hx$ with an optimal solution of \eqref{eq:model}, lifted with $\kappa=0$, by weak
duality (Appendix~\ref{app:path}).

\begin{theorem}[Detailed form of \autoref{thm:main}]\label{thm:detail}
In the setting of \autoref{thm:main} the algorithm has the following steps and output.
\begin{enumerate}
\item[(a)] It computes a point $x^0$ in the interior of $K$ by at most $\lceil\log_2\log_2(50\sqrt m)\rceil$ Newton
steps per block from the given centres; this does not depend on $\delta$. If the given centres satisfy
\eqref{eq:refined}, in particular if they are exact, $x^0$ is the given point.
\item[(b)] It has $\lceil\log_2(10(N+\frac1{10}\sqrt N)/\delta^2)\rceil$ stages, where $N=1+28\sum_i\nu_i$. Each
stage makes one inversion of a symmetric positive definite matrix of order $d$ and $O(1)$ products of matrices
with at most $n+m+1$ rows and columns, and it takes $\Otil(n^2)$ further expected time.
\item[(c)] It returns $x^0$, a point $x$ in the interior of $K$ and a number $\kappa\in[0,\frac\delta4]$ with
\eqref{eq:signed}. In particular $\norm{Ax-b}_1\le\frac\delta4\big(\norm b_1+R\sum_{i,j}|A_{ij}|\big)$.
\end{enumerate}
\end{theorem}
\begin{proof}[Proof of \autoref{thm:main} and \autoref{thm:detail}]
Compute $x^0$ by \autoref{lem:refine}. Start with the pair of \autoref{lem:init} at $\tau=1$, and apply \autoref{lem:stage} until
$\tau(N+\frac1{10}\sqrt N)\le\delta^2/10$. Every stage starts from a pair that is $\frac1{10}$-central,
by \autoref{lem:init} for the first stage and by \autoref{lem:stage} for the later ones. The number of
stages is
\[
\Big\lceil\log_2\frac{10\,(N+\frac1{10}\sqrt N)}{\delta^2}\Big\rceil=O\Big(\log\frac n\delta\Big).
\]
By \autoref{lem:round} the base point $x=u$ of the last pair and its coordinate $\kappa$ satisfy
\eqref{eq:signed} for the refined point $x^0$, so $x$ is a $\delta$-solution, with $\frac14$ in place of $3$. No bound on
$c^\top x$ from below is claimed. Each stage costs what \autoref{lem:stage} states; its expected time bound holds for every
starting pair that is $\beta$-central, so the expected times of the stages add up. The refinement costs
$O(m\log\log(4m))$ operations. A symmetric positive
definite matrix is inverted by block elimination: invert the leading block of half the order and its
Schur complement, which are again positive definite, and combine them with $O(1)$ products. So the
inversion of a matrix of order at most $n$ costs $n^{\omega+o(1)}$. This gives the total expected time
$O\big((n^{\omega+o(1)}+\Otil(n^2))\log(n/\delta)\big)$.
\end{proof}

\section{Applications}\label{sec:apps}

This section solves empirical risk minimization over a box with regularizers,
\begin{equation}\label{eq:ermreg}
\min_{\vartheta\in\mathcal X}\ \mathcal F(\vartheta),\qquad
\mathcal F(\vartheta)=\sum_{i=1}^mf_i\big(X_i\vartheta+o_i\big)+\sum_{j=1}^pf_{m+j}(\vartheta_j),
\qquad\mathcal X=\mathcal X_1\times\dots\times\mathcal X_p ,
\end{equation}
to any accuracy, with matrices of order $O(m+p)$ (\autoref{thm:erm}). Here $f_{m+j}$ is a convex \emph{regularizer} of
the coordinate $\vartheta_j$ on a compact interval $\mathcal X_j$ with interior points, and $f_{m+j}=0$ is allowed. A
loss or a regularizer must have a \emph{block}: a compact convex set of small dimension, with an explicit barrier,
that describes the part of its epigraph over a compact set exactly. The proof puts all blocks into one compact-block
program and turns the error of the equations into an error of the objective. Power regression
(\autoref{sec:power}) and cone programs (\autoref{sec:socp}) use \autoref{thm:main} directly. Longer verifications
are in Appendix~\ref{app:apps}.

In this section and in Appendix~\ref{app:apps}, sans-serif letters denote the coordinates and the
parameters of one block: $\mathsf t$ is the score, $\mathsf v$ the value, $\mathsf w$ an auxiliary
variable, $\mathsf U$ an upper bound on the value, and $\mathsf T$ a bound on the score.

\subsection{Blocks for losses and regularizers}\label{sec:blocks}

\begin{definition}[Block for a function]\label{def:block}
Let $Z\subseteq Z'\subseteq\R^{n^{\mathrm s}}$ be compact convex sets and $f:Z'\to\R$ a continuous convex
function. A \emph{block for $(f,Z)$} is a compact convex set $K\subseteq\R^{n_0}$ with nonempty interior
in which every point $x$ has a \emph{score} $x^{\mathrm s}=\mathsf Ex$, where
$\mathsf E\in\R^{n^{\mathrm s}\times n_0}$ has full row rank, and a \emph{value} $x^{\mathrm v}$, which is
one of the coordinates of $x$, such that
\begin{enumerate}
\item[(a)] if $x\in K$, then $x^{\mathrm s}\in Z'$ and $f(x^{\mathrm s})\le x^{\mathrm v}$;
\item[(b)] for every $\mathsf t\in Z$ there is a point $x\in K$ with $x^{\mathrm s}=\mathsf t$ and
$x^{\mathrm v}=f(\mathsf t)$.
\end{enumerate}
For $f=0$ the value may be omitted from the definition.
\end{definition}

So for every score in $Z$, the smallest value in the block is $f$ of the score, and no function is
approximated. A block may have \emph{auxiliary} coordinates besides the score and the value; they make
it possible to write epigraphs with several exponentials. If $K$ is a block for $f$ and $\mathsf a>0$,
let $\mathsf D$ be the diagonal matrix that multiplies the value coordinate by $\mathsf a$. Then $\mathsf DK$ is a block
for $\mathsf af$, with the score matrix $\mathsf E\mathsf D^{-1}$, the barrier $\phi\circ\mathsf D^{-1}$ with the same
parameter, and the centre $\mathsf Dx^{\mathrm c}$ if $\phi$ and $x^{\mathrm c}$ belong to $K$. So weights need no
separate discussion.

\begin{lemma}[Barriers from atoms]\label{lem:atoms}
Let $\mathcal O\subseteq\R^{n_0}$ be the set of the points $x$ that satisfy finitely many conditions of
the following four kinds, where $\mathsf s$ and $\mathsf t$ are affine functions of $x$ and $\mathsf y$ is
an affine map, and let $\phi$ be the sum of the functions, the \emph{atoms}, that belong to the conditions.
\begin{center}
\begin{tabular}{@{}lll@{}}
condition & atom & parameter\\
\midrule
$\mathsf s>0$, with $\mathsf s$ not constant & $-\log\mathsf s$ & $1$\\
$\mathsf p>0$, with a concave quadratic function $\mathsf p$ of $x$ & $-\log\mathsf p$ & $1$\\
$\mathsf s>\norm{\mathsf y}_2$ & $-\log(\mathsf s^2-\norm{\mathsf y}_2^2)$ & $2$\\
$\mathsf s>0$ and $\mathsf h(\mathsf s)>\mathsf t$ & $-\log(\mathsf h(\mathsf s)-\mathsf t)-\log\mathsf s$ & $2$
\end{tabular}
\end{center}
In the last line $\mathsf h$ is one of the functions $\log\mathsf s$, $\mathsf s^{1/\mathsf q}$ with
$\mathsf q>1$, and $-\mathsf s\log\mathsf s$. If $\mathcal O$ is nonempty and bounded, then $\phi$ is a
self-concordant barrier for the closure of $\mathcal O$, and the sum of the parameters of its atoms is a
parameter of $\phi$.
\end{lemma}
The first three atoms are the standard ones \cite{NN94}. The proof for the last one reduces to an
inequality between three numbers (Appendix~\ref{app:apps}).

\begin{table}[t]
\caption{Blocks for losses and regularizers. A block is the closure of the set given by the conditions; its
barrier is the sum of the atoms of \autoref{lem:atoms}. The number $\mathsf U$ is any sufficiently large
number (\autoref{tab:blockdata}). The score is $\mathsf t$, except in the first row, where it is
$\mathsf v-\mathsf v'$; the value is $\mathsf v$. In rows 6 and 7 the score is a vector with
$n^{\mathrm s}$ entries. ``Newton'' means that an approximate centre is computed by
\autoref{lem:tilt}.}\label{tab:blocks}
\centering\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}rl>{\raggedright\arraybackslash}p{0.33\linewidth}ccl@{}}
\toprule
 & function $f$ & conditions & $n_0$ & $\nu$ & centre\\
\midrule
1 & logistic, $\log(1+e^{\mathsf t})-\log2$ & $\mathsf v>-\log(2-2\mathsf w)$,\ $\mathsf v'>-\log(2\mathsf w)$;\ \
  $\mathsf v,\mathsf v'<\mathsf U$ & $3$ & $6$ & $\mathsf v=\mathsf v'=\mathsf U/2$, $\mathsf w=\frac12$\\
2 & log-sum-exp, $\log\sum_{\mathsf j=1}^{\mathsf k}e^{\mathsf t_{\mathsf j}}$ &
  $\mathsf v>\mathsf t_{\mathsf j}-\log\mathsf w_{\mathsf j}$ $(\mathsf j\le\mathsf k)$ with
  $\sum_{\mathsf j}\mathsf w_{\mathsf j}=1$;\ \ $|\mathsf t_{\mathsf j}|<\mathsf T$,\ $\mathsf v<\mathsf U$ &
  $2\mathsf k$ & $4\mathsf k+1$ & Newton\\
3 & exponential, $e^{\mathsf t}-\mathsf y\,\mathsf t$ & $\log(\mathsf v+\mathsf y\,\mathsf t)>\mathsf t$;\ \
  $|\mathsf t|<\mathsf T$,\ $\mathsf v<\mathsf U$ & $2$ & $5$ & Newton\\
4 & logarithmic, $\mathsf t-\mathsf y\log\mathsf t$, $\mathsf y>0$ &
  $\log\mathsf t>(\mathsf t-\mathsf v)/\mathsf y$;\ \ $0<\mathsf a<\mathsf t<\mathsf b$,\ $\mathsf v<\mathsf U$ &
  $2$ & $5$ & Newton\\
5 & power, $|\mathsf t|^{\mathsf q}$, $\mathsf q>1$ & $\mathsf v^{1/\mathsf q}>\mathsf t$,\
  $\mathsf v^{1/\mathsf q}>-\mathsf t$;\ \ $\mathsf v<\mathsf U$ & $2$ & $5$ &
  $\big(0,\frac{2\mathsf q+2}{3\mathsf q+2}\,\mathsf U\big)$\\
6 & squared, $\frac12\norm{\mathsf t}_2^2$ & $\mathsf v>\frac12\norm{\mathsf t}_2^2$;\ \ $\mathsf v<\mathsf U$ &
  $n^{\mathrm s}+1$ & $2$ & $(0,\mathsf U/2)$\\
7 & norm, $\norm{\mathsf t}_2$ & $\mathsf v>\norm{\mathsf t}_2$;\ \ $\mathsf v<\mathsf U$ & $n^{\mathrm s}+1$ &
  $3$ & $(0,2\mathsf U/3)$\\
8 & elastic net, $\mathsf a|\mathsf t|+\frac{\mathsf b}2\mathsf t^2$ &
  $\mathsf v>\frac{\mathsf b}2\mathsf t^2+\mathsf a\mathsf t$,\
  $\mathsf v>\frac{\mathsf b}2\mathsf t^2-\mathsf a\mathsf t$;\ \ $\mathsf v<\mathsf U$ & $2$ & $3$ &
  $(0,2\mathsf U/3)$\\
9 & Huber, $\min_{\mathsf w}\{\frac12\mathsf w^2+\mathsf a|\mathsf t-\mathsf w|\}$ &
  $\mathsf v>\frac12\mathsf w^2+\mathsf a(\mathsf t-\mathsf w)$,\
  $\mathsf v>\frac12\mathsf w^2-\mathsf a(\mathsf t-\mathsf w)$;\ \ $\mathsf v<\mathsf U$ & $3$ & $3$ &
  $(0,2\mathsf U/3,0)$\\
10 & piecewise linear, $\max_{\mathsf j\le\mathsf k}(\mathsf a_{\mathsf j}\mathsf t+\mathsf b_{\mathsf j})$ &
  $\mathsf v>\mathsf a_{\mathsf j}\mathsf t+\mathsf b_{\mathsf j}$ $(\mathsf j\le\mathsf k)$;\ \
  $|\mathsf t|<\mathsf T$,\ $\mathsf v<\mathsf U$ & $2$ & $\mathsf k+3$ & Newton\\
11 & squared hinge, $\frac12\pplus{1-\mathsf t}^2$ & $\mathsf w>0$,\ $\mathsf w>1-\mathsf t$,\
  $\mathsf v>\frac12\mathsf w^2$;\ \ $|\mathsf t|<\mathsf T$,\ $\mathsf v<\mathsf U$ & $3$ & $6$ & Newton\\
12 & zero, on $[\mathsf a,\mathsf b]$ & $\mathsf a<\mathsf t<\mathsf b$ (no value) & $1$ & $2$ &
  $\frac12(\mathsf a+\mathsf b)$\\
13 & entropy, $\mathsf t\log\mathsf t$ on $[0,\mathsf b]$ & $\mathsf v>\mathsf t\log\mathsf t$,\
  $\mathsf t>0$;\ \ $\mathsf t<\mathsf b$,\ $\mathsf v<\mathsf U$ & $2$ & $4$ & Newton\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Parameters.} The table assumes the following. The bounds $\mathsf T$ and $\mathsf U$ are positive, except that
$\mathsf U$ can be any real number in row~4. In row~2, $\mathsf k\ge2$, and in row~10, $\mathsf k\ge1$. In row~4,
$0<\mathsf a<\mathsf b$ and $\mathsf y>0$. In row~5, $\mathsf q>1$. In row~8, $\mathsf a\ge0$ and $\mathsf b>0$; for
$\mathsf b=0$ use row~7 with the weight $\mathsf a>0$, or row~12 if both are $0$. In row~9, $\mathsf a>0$. In row~12,
$\mathsf a<\mathsf b$, and in row~13, $\mathsf b>0$. The scores are vectors in rows 2, 6 and 7 and numbers in all other
rows.

\begin{proposition}[Table of blocks]\label{prop:blocks}
Every row of \autoref{tab:blocks} is a block for its function, with the sets $Z$ and $Z'$ and the bounds on
$\mathsf U$ of \autoref{tab:blockdata}. The sum of the atoms is a self-concordant barrier with the
parameter in the table. A centre that is given by a formula in the last column is the exact analytic centre; in the
rows with ``Newton'', \autoref{tab:blockdata} gives a starting point for \autoref{lem:tilt}(a).
\end{proposition}
The verification is in Appendix~\ref{app:apps}. We explain the first row, where the block has an
auxiliary variable. The two exponential conditions say $e^{-\mathsf v}<2-2\mathsf w$ and
$e^{-\mathsf v'}<2\mathsf w$. Their sum is $e^{-\mathsf v}+e^{-\mathsf v'}<2$; multiplied by
$e^{\mathsf v}$ it says $1+e^{\mathsf v-\mathsf v'}<2e^{\mathsf v}$, that is,
$\mathsf v>f(\mathsf v-\mathsf v')$ for $f(\mathsf t)=\log(1+e^{\mathsf t})-\log2$. Conversely, for a score
$\mathsf t$ the point $\mathsf v=f(\mathsf t)$, $\mathsf v'=f(-\mathsf t)$,
$\mathsf w=e^{\mathsf t}/(1+e^{\mathsf t})$ satisfies both conditions with equality. The block is
symmetric under the exchange of $(\mathsf v,\mathsf w)$ and $(\mathsf v',1-\mathsf w)$, and this gives its
centre in closed form.

The rows cover the standard losses. With the \emph{response} $\mathsf y_i$ of sample $i$ moved into the
offset, $\mathsf t=X_i\vartheta-\mathsf y_i$, rows 5, 6, 7 and 9 give power, squared, absolute and Huber
regression. Row 10 contains the hinge loss $\pplus{1-\mathsf t}$, the quantile loss
$\max\{\mathsf a\mathsf t,(\mathsf a-1)\mathsf t\}$ and the $\mathsf b$-insensitive loss
$\pplus{|\mathsf t|-\mathsf b}$. A label $\mathsf y_i\in\{-1,1\}$ is moved into the features. Rows 3 and~4
are the negative Poisson log-likelihoods with the logarithmic and with the identity link. In the softmax
loss $\log\sum_{\mathsf j}e^{\mathsf t_{\mathsf j}}-\mathsf t_{\mathsf y}$ the score of the label
$\mathsf y$ can be subtracted from all scores, which gives row~2; the bound $\mathsf T$ refers to the scores after this
subtraction. For a regularizer on
$\mathcal X_j=[-\bar\vartheta_j,\bar\vartheta_j]$, rows 6, 7 and 8 with $n^{\mathrm s}=1$ and
$\mathsf U=f_{m+j}(\bar\vartheta_j)$ have $Z=Z'=\mathcal X_j$, and row 12 is the box constraint alone. The
relative entropy $\mathsf t\log(\mathsf t/\mathsf a)-\mathsf t+\mathsf a$ differs from row 13 by an affine
function of $\mathsf t$; it has the same block with $\mathsf v$ replaced by an affine function of
$(\mathsf t,\mathsf v)$.

\paragraph{What the oracle computes.} The barriers of rows 6 to 12 are logarithms of polynomials, so their
gradients and Hessians are rational functions. The derivatives of the barriers in rows 1 to 4 and 13
contain the logarithm of a coordinate, and those of row 5 contain a real power. By the convention of
\autoref{sec:problem} one oracle call includes the exact evaluations of this function that one gradient and one Hessian need, a number
that depends only on the block: two logarithms in row 1, $\mathsf k$ in row 2, and one evaluation in the other rows. Every statement
below says which functions its oracle evaluates. The numbers $\mathsf U$ and $\mathsf T$ are only upper
bounds. Where a formula contains $e^{\mathsf T}$ or $\log\mathsf k$, a larger number that is
found by rational operations serves as well, for instance $3^{\lceil\mathsf T\rceil}$ for $e^{\mathsf T}$.

\subsection{Centring and tilting}\label{sec:tilt}

Six rows of \autoref{tab:blocks} have no centre in closed form. The next lemma computes an approximate
centre, as \autoref{def:model} asks, from an inner and an outer radius of the block. It also shows that a
small linear change of the barrier turns a computed point into an exact centre.

\begin{lemma}[Centring and tilting]\label{lem:tilt}
Let $\phi$ be a self-concordant barrier with parameter $\nu$ for a compact convex set $K\subseteq\R^{n_0}$,
and let $x^{\mathrm{in}}\in K$ and $0<\mathsf r_{\mathrm{in}}\le\mathsf R$ be given such that $K$
contains the ball of radius $\mathsf r_{\mathrm{in}}$ around $x^{\mathrm{in}}$ and
$\norm x\le\mathsf R$ for all $x\in K$. Starting at $x^{\mathrm{in}}$, repeat the \emph{damped Newton step}
\[
x\ \leftarrow\ x-\frac1{1+\dec_\phi(x)}\,\phi''(x)^{-1}\nabla\phi(x) .
\]
\begin{enumerate}
\item[(a)] All points are interior points of $K$. After at most
$38\,\nu\log(1+2\mathsf R/\mathsf r_{\mathrm{in}})$ steps the decrement is at most $\frac14$.
\item[(b)] After at most $48\,\nu(\nu+2\sqrt\nu)^2\log(1+2\mathsf R/\mathsf r_{\mathrm{in}})$ steps the
decrement is at most $1/(4(\nu+2\sqrt\nu))$. Let $x^{\mathrm t}$ be such a point. Then
\[
\phi^{\mathrm t}(x)=\phi(x)-\ip{\nabla\phi(x^{\mathrm t})}x
\]
is a self-concordant barrier for $K$ with parameter $(\sqrt\nu+\frac{11}{40})^2<2\nu$, and
$x^{\mathrm t}$ is its exact analytic centre.
\end{enumerate}
\end{lemma}
The proof is in Appendix~\ref{app:apps}. Part (a) is what our method needs, and it keeps the parameter
$\nu$. Part (b) is of independent use: it supplies, for every block with known radii, the exact analytic
centre that the theorem of \cite{LSZ19} takes as an input. The gradient of $\phi^{\mathrm t}$ is that of
$\phi$ minus a fixed vector, and the Hessian is the same, so the oracle does not change. The decrement and the
damped Newton step do not change under an invertible affine change of coordinates, so the quotient
$\mathsf R/\mathsf r_{\mathrm{in}}$ may be computed in any affine coordinates of the block.

\subsection{The reduction theorem}\label{sec:ermthm}

For a set $Z'\subseteq\R^{n^{\mathrm s}}$ let $\operatorname{diam}_1Z'$ be its diameter in the $\ell_1$
norm.

\begin{theorem}[Empirical risk minimization with explicit blocks]\label{thm:erm}
In \eqref{eq:ermreg} let $m,p\ge1$ and suppose the following.
\begin{enumerate}
\item[(a)] For $i\le m$, $K_i$ is a block with a value for $(f_i,Z_i)$, with a set $Z_i'\supseteq Z_i$ as in
\autoref{def:block}, and $X_i\vartheta+o_i\in Z_i$ for all $\vartheta\in\mathcal X$. The function $f_i$ is
Lipschitz on $Z_i'$ with constant $\mathrm{Lip}$ in the $\ell_1$ norm.
\item[(b)] For $j\le p$, $K_{m+j}$ is a block for $(f_{m+j},\mathcal X_j)$ in which every score lies in
$\mathcal X_j$.
\item[(c)] Every $K_i$, $i\le m+p$, has dimension at most $n_{\max}$ and a self-concordant barrier with
parameter at most $\nu_{\max}$ and an oracle; $\norm x\le R_i$ for all $x\in K_i$; and either an approximate
analytic centre is given, or a point $x_i^{\mathrm{in}}$ and a number $\mathsf r_i>0$ such that $K_i$
contains the ball of radius $\mathsf r_i$ around $x_i^{\mathrm{in}}$. The numbers $\mathrm{Lip}$, $R_i$ and
$\mathsf r_i$ are given.
\end{enumerate}
Let $n\le n_{\max}(m+p)$ be the sum of the dimensions of the blocks, let $n^{\mathrm v}\le m+p$ be the
number of blocks with a value, let $R=\big(\sum_{i\le m+p}R_i^2\big)^{1/2}$, and
\[
\Delta=\sqrt{n^{\mathrm v}}\,R+\frac{\mathrm{Lip}}4\sum_{i=1}^m\operatorname{diam}_1Z_i' .
\]
For every $\delta>0$ one can compute $\hat\vartheta\in\mathcal X$ with
\[
\mathcal F(\hat\vartheta)\ \le\ \min_{\vartheta\in\mathcal X}\mathcal F(\vartheta)+\delta
\]
in expected time
\[
O\Big(\big(n^{\omega+o(1)}+\Otil(n^2)\big)\,\log\big(2n(1+\Delta/\delta)\big)+n\,\log(1+\mathsf R)\Big),
\]
where $\mathsf R$ is the largest quotient $R_i/\mathsf r_i$ of the blocks without a given centre. The
method makes $O(\log(2n(1+\Delta/\delta)))$ inversions, of matrices of order $\sum_{i\le m}n_i^{\mathrm s}$.
Both properties of $\hat\vartheta$ hold with certainty.
\end{theorem}
\paragraph{Idea of the proof.} Write $\vartheta_j=x_{m+j}^{\mathrm s}$, and consider the compact-block program
\begin{equation}\label{eq:ermprog}
\min\ \sum_ix_i^{\mathrm v}\qquad\text{subject to}\qquad\mathsf E_ix_i-X_i\vartheta=o_i\quad(i=1,\dots,m),
\end{equation}
over the product of the blocks. By \autoref{def:block} its optimal value is $\min_{\mathcal X}\mathcal F$. Compute first
the refined centres $x^0$, which do not depend on the accuracy, and let $\vartheta^0$ be the vector of their last $p$
scores. The accuracy is then chosen with the computable number
\begin{equation}\label{eq:scale}
\Delta_0=\sqrt{n^{\mathrm v}}\,R+\frac{\mathrm{Lip}}4\sum_{i=1}^m\norm{o_i+X_i\vartheta^0-x_i^{0,\mathrm s}}_1\ \le\ \Delta .
\end{equation}
The output $\hat x$ of \autoref{thm:main}, called with the accuracy $\delta'=\min\{\frac12,\delta/\Delta_0\}$, lies in the
blocks exactly. So $\hat\vartheta\in\mathcal X$, and every value is at least the function of the score in the block.
Only the equations hold approximately, and by \eqref{eq:signed}
\begin{equation}\label{eq:ermres}
\hat x_i^{\mathrm s}-\big(X_i\hat\vartheta+o_i\big)=-\kappa\,\big(o_i+X_i\vartheta^0-x_i^{0,\mathrm s}\big),
\qquad0\le\kappa\le\frac{\delta'}4 .
\end{equation}
The Lipschitz constant turns this error into an error of the objective, and \eqref{eq:scale} contains exactly this
error. The points $X_i\vartheta^0+o_i$ and $x_i^{0,\mathrm s}$ lie in $Z_i'$, which gives $\Delta_0\le\Delta$. The full proof is in Appendix~\ref{app:apps}.

The box constraint on $\hat\vartheta$ holds exactly, and the objective is evaluated at $\hat\vartheta$
itself. The algorithm does not need the diameters of the sets $Z_i'$; the theorem holds with $\Delta_0$ in the place of
$\Delta$. Both numbers enter only through a logarithm. The features may be linearly
dependent, and different samples may have different losses. The proof does not use that $\vartheta_j$ is a
number: a regularizer of a group of $O(1)$ coordinates, for instance the group lasso penalty
$\norm\cdot_2$ on a ball (row 7), is treated in the same way.

\subsection{Logistic regression and other losses}\label{sec:appcor}

\begin{corollary}[Logistic regression]\label{cor:logistic}
Let $X_i\in\R^{1\times p}$, $o_i\in\R$ and $\mathsf y_i\in\{-1,1\}$ for $i\le m$, let $\bar\vartheta>0$, and
let every $f_{m+j}$ be a function $\mathsf a|\vartheta_j|+\frac{\mathsf b}2\vartheta_j^2$ with
$\mathsf a,\mathsf b\ge0$. Consider
\[
\mathcal F(\vartheta)=\sum_{i=1}^m\log\big(1+e^{-\mathsf y_i(X_i\vartheta+o_i)}\big)
+\sum_{j=1}^pf_{m+j}(\vartheta_j)\qquad\text{on }\mathcal X=[-\bar\vartheta,\bar\vartheta]^p .
\]
For every $\delta>0$ one can compute $\hat\vartheta\in\mathcal X$ with
$\mathcal F(\hat\vartheta)\le\min_{\mathcal X}\mathcal F+\delta$ in expected time
\[
O\Big(\big((m+p)^{\omega+o(1)}+\Otil((m+p)^2)\big)\,\log\big(2(m+p)(1+\Delta/\delta)\big)\Big),\qquad
\Delta=\sqrt{m+p}\;R+\frac14\sum_{i=1}^m|o_i| ,
\]
where $R^2=m(2\mathsf U^2+1)+p\bar\vartheta^2+\sum_jf_{m+j}(\bar\vartheta)^2$ and
$\mathsf U=1+\max_i\big(|o_i|+\bar\vartheta\norm{X_i}_1\big)$. For every $\delta$ the program has at most
$3m+2p$ variables and $m$ equations, the barriers have parameters at most $6$, and all analytic centres
are known in closed form. The oracle evaluates logarithms.
\end{corollary}
\begin{proof}
Replace $(X_i,o_i)$ by $-\mathsf y_i(X_i,o_i)$ and subtract the constant $m\log2$. Then all losses are
those of row 1 of \autoref{tab:blocks}, whose blocks contain all scores in $[-\mathsf U,\mathsf U]$. For
the coordinates use row 12 if $f_{m+j}=0$, and otherwise row 8, or row 6 or 7 with a weight if one of the
coefficients is $0$, with $\mathsf U$ replaced by $f_{m+j}(\bar\vartheta)$. Their points have norm at most
$\big(\bar\vartheta^2+f_{m+j}(\bar\vartheta)^2\big)^{1/2}$, and \autoref{tab:blockdata} gives the bound for
row 1. The loss is $1$-Lipschitz. All centres are exact, so they are not changed by the algorithm (\autoref{thm:detail}(a)),
and they have score $0$. So
$o_i+X_i\vartheta^0-x_i^{0,\mathrm s}=o_i$ in \eqref{eq:scale}, and the stated $\Delta$ is $\Delta_0$ or an upper bound of it.
\end{proof}

No minimizer over $\R^p$ has to exist, so separable data are allowed. The matrices that the method
inverts have order $m$, and those that it multiplies have at most $4m+3p+1$ rows and columns, whatever
$\delta$ is. The accuracy enters only through the number of inversions.

\begin{table}[t]
\caption{Further instances of \autoref{thm:erm} (\autoref{cor:losses}). Here
$\mathsf T\ge\max\{1,\max_{i,\vartheta}\norm{X_i\vartheta+o_i}_\infty\}$ bounds the scores that enter the blocks,
$\mathsf Y\ge1+\max_i|\mathsf y_i|$, and
$\mathsf L=\log\big((m+p)(1+R_{\mathrm{reg}})\big)+1$, where $R_{\mathrm{reg}}^2=\sum_jR_{m+j}^2$. For $\delta\le1$ the
method makes $O(\log(n/\delta)+\log(2+\Delta))$ inversions; the last two columns give a bound on $\log(2+\Delta)$ up
to a constant factor and the functions that the oracle evaluates.}\label{tab:apps}
\centering\small\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}llcccl@{}}
\toprule
problem & rows of \autoref{tab:blocks} & $n\le$ & $\nu_{\max}$ & $\log(2+\Delta)$ & oracle\\
\midrule
(a) softmax regression, $\mathsf k=O(1)$ classes; & 2 & $2\mathsf km+2p$ & $4\mathsf k+1$ &
  $\mathsf L+\log\mathsf T$ & $\log$\\
\phantom{(a) }sums of log-sum-exp terms & & & & & \\
(b) Poisson regression (log link), & 3 & $2m+2p$ & $5$ & $\mathsf L+\mathsf T+\log\mathsf Y$ & $\log$\\
\phantom{(b) }exponential loss ($\mathsf y_i=0$) & & & & & \\
(c) Poisson regression (identity link), & 4, 12 & $2m+p$ & $5$ &
  $\mathsf L+\log\big(\mathsf T\mathsf Y(1+\mathsf a_{\min}^{-1})\big)$ & $\log$\\
\phantom{(c) }without regularizer & & & & & \\
(d) entropy regularizer, with the loss of & 13 & $3m+2p$ & $6$ & that of the losses & $\log$, and\\
\phantom{(d) }row 1 or of (b), (e), (f) & & & & & as for the loss\\
(e) power loss $|X_i\vartheta-\mathsf y_i|^{\mathsf q}$, real $\mathsf q>1$ & 5 & $2m+2p$ & $5$ &
  $\mathsf L+\mathsf q\log(2\mathsf T)$ & power $1/\mathsf q$\\
(f) squared, absolute, Huber, hinge, & 6, 7, 9--11 & $3m+2p$ & $6$ &
  $\mathsf L+\log\mathsf T$ & rational\\
\phantom{(f) }squared hinge, quantile, insensitive & & & & & \\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}[Other losses]\label{cor:losses}
In \eqref{eq:ermreg} let the losses and the regularizers be those of one line of \autoref{tab:apps}. In lines (a), (b),
(e) and (f) let every $f_{m+j}$ be a function
$\mathsf a|\vartheta_j|+\frac{\mathsf b}2\vartheta_j^2$, $\mathsf a,\mathsf b\ge0$, on an interval
$[-\bar\vartheta_j,\bar\vartheta_j]$. For every $\delta>0$ one can compute
$\hat\vartheta\in\mathcal X$ with $\mathcal F(\hat\vartheta)\le\min_{\mathcal X}\mathcal F+\delta$ in the
expected time of \autoref{thm:erm}, with $n$, $\nu_{\max}$ and $\log(2+\Delta)$ as in the table; for $\delta>1$ add
$O(\log(2\mathsf T))$ operations, and $O(\mathsf q\log(2\mathsf T))$ in line (e), for the bounds $\mathsf U$. Moreover:
\begin{enumerate}
\item[(c)] $X_i$ has nonnegative entries, $o_i=0$, $\mathsf y_i>0$ and $f_{m+j}=0$, and
$\mathcal X_j=[\mathsf a_j,\mathsf b_j]$ with $\mathsf a_j<\mathsf b_j$; the smallest score of sample $i$ over
$\mathcal X$ is positive and smaller than the largest one, and $\mathsf a_{\min}$ is the smallest score of all samples.
\item[(d)] $\mathcal X_j=[0,\bar\vartheta_j]$ and $f_{m+j}(\vartheta_j)=\mathsf c_j\vartheta_j\log\vartheta_j$ with
$\mathsf c_j>0$.
\end{enumerate}
In lines (b) to (f) the scores are numbers. The levels of the quantile losses lie in $[0,1]$, the parameters
$\mathsf a$ of the Huber losses in $(0,\mathsf T]$, and the thresholds $\mathsf b$ of the insensitive losses in
$[0,\mathsf T]$.
\end{corollary}
The proof is in Appendix~\ref{app:apps}. It chooses the bounds $\mathsf U$ of the blocks explicitly, by rational
operations and, for the power loss, by doubling, and it reads $\Delta$ off \autoref{tab:blockdata}.

An entropy regularizer can also be combined with vector scores, or with more linear pieces; then $n$ is at most the sum of
the dimensions of the loss blocks plus $2p$, and $\nu_{\max}$ is the maximum of $4$ and the parameters of the loss
blocks. In (a) the constants depend on $\mathsf k$. For losses of exponential growth, in (b), the number of
inversions grows linearly with the range $\mathsf T$ of the scores. In (c) a positive lower bound on the
scores is a hypothesis; without it the loss is not Lipschitz. A sample with $\mathsf y_i=0$ has a linear loss there
(row 10 with one piece). The entropy in (d) is not Lipschitz at $0$,
and it need not be, because the coordinates $\hat\vartheta_j$ are read off the blocks and not rounded. In
(e) the parameter of the barriers does not depend on $\mathsf q$. In (f) the problems contain the lasso, the
elastic net, support vector machines, and Huber and quantile regression.

\subsection{Power regression with a relative error}\label{sec:power}

For the power loss the box can be removed, and the error can be made relative to the optimal value.

\begin{corollary}[Power regression]\label{cor:power}
Let $\mathsf q>1$ be a real number, $X\in\R^{m\times p}$, $o\in\R^m$ and $0<\delta\le\frac12$. One can
compute $\hat\vartheta\in\R^p$ with
\[
\sum_{i=1}^m\big|(X\hat\vartheta+o)_i\big|^{\mathsf q}\ \le\ (1+\delta)\,\min_{\vartheta\in\R^p}
\sum_{i=1}^m\big|(X\vartheta+o)_i\big|^{\mathsf q}
\]
in expected time
\[
O\Big((m+p)^{\omega+o(1)}+\big(m^{\omega+o(1)}+\Otil(m^2)\big)\,\log\frac{2m\mathsf q}\delta\Big),
\]
with constants that do not depend on $\mathsf q$. No bound on $\vartheta$ and no assumption on the rank of
$X$ is needed. The oracle evaluates powers with the exponent $1/\mathsf q$.
\end{corollary}
So the number of inversions depends on $\mathsf q$ only through $\log\mathsf q$. The proof is in Appendix~\ref{app:apps}. It applies
\autoref{thm:main} to the residual $x=X\vartheta+o$ in place of $\vartheta$, and it uses the theorem twice. After a change of
units the set of all residuals is $\{x:\mathsf Nx=\mathsf Nw\}$ for a matrix $\mathsf N$ with orthonormal rows and a vector $w$ of
norm $1/m$. The optimal value of the power loss can be as small as $m^{1-3\mathsf q/2}$, and this would cost a factor
$\mathsf q$ in the number of stages. So the first call computes the smallest maximum norm of a residual up to the factor
$1+\frac1{\mathsf q}$. In this unit the optimal value lies between $e^{-1}$ and $m$, and the second call minimizes the power
loss. In both programs the exact centres have score $0$, so by \eqref{eq:signed} the scores of an output satisfy
$\mathsf N\hat{\mathsf t}=(1-\kappa)\,\mathsf Nw'$ with the right side $\mathsf Nw'$ of the program and a number $\kappa$ that the
algorithm returns. Division by $1-\kappa$ gives an exact residual, and it changes the objective only by a factor
$1+O(\mathsf q\kappa)$.

\subsection{Second-order cone and quadratically constrained programs}\label{sec:socp}

Here the blocks describe constraints and not losses, and the constraints hold up to a small error. Consider
\begin{equation}\label{eq:socp}
\OPT=\min\big\{\ip{c}\vartheta:\ X_i\vartheta+o_i\in\cK_i\ (i=1,\dots,m),\ \
\vartheta\in[-\bar\vartheta,\bar\vartheta]^p\big\},
\end{equation}
where every $\cK_i\subseteq\R^{n_i}$, $2\le n_i\le n_{\max}$, is a second-order cone
$\{(\mathsf t,\mathsf v):\norm{\mathsf t}_2\le\mathsf v\}$ or a paraboloid
$\{(\mathsf t,\mathsf v):\frac12\norm{\mathsf t}_2^2\le\mathsf v\}$. A convex quadratic constraint has the
second form if its quadratic part is given as $\frac12\norm{X'\vartheta+o'}_2^2$ with a matrix $X'$ of at most $n_i-1$
rows. Linear inequalities can be added as blocks $[0,\mathsf U_i]$ of dimension $1$ (row 12 of \autoref{tab:blocks}),
with the same error bound $\mathsf d_i$ as below.

\begin{corollary}[Cone programs with small cones]\label{cor:socp}
Let \eqref{eq:socp} be feasible with $c\ne0$, let $\mathsf U_i>0$ be an upper bound on the last coordinate
of $X_i\vartheta+o_i$ over the box, and let $R^2=p\bar\vartheta^2+\sum_i\big(2\mathsf U_i+2\mathsf U_i^2\big)$.
For every $\delta\in(0,\frac12]$ one can compute $\hat\vartheta\in[-\bar\vartheta,\bar\vartheta]^p$ and
$\hat x_i\in\cK_i$ with
\[
\ip c{\hat\vartheta}\le\OPT+\norm cR\,\delta\qquad\text{and}\qquad
\norm{\hat x_i-(X_i\hat\vartheta+o_i)}_1\ \le\ \mathsf d_i:=\frac\delta4\big(\norm{o_i}_1+\mathsf U_i\big)
\quad(i=1,\dots,m)
\]
in expected time $O\big((n^{\omega+o(1)}+\Otil(n^2))\log(n/\delta)\big)$ with $n=p+\sum_in_i$. Write
$X_i\hat\vartheta+o_i=(\mathsf t_i,\mathsf v_i)$. Then the constraints hold in the form
\[
\norm{\mathsf t_i}_2\le\mathsf v_i+\mathsf d_i\quad\text{(cone)},\qquad
\tfrac12\norm{\mathsf t_i}_2^2\le\mathsf v_i+\big(1+\sqrt{2\mathsf U_i}\big)\mathsf d_i+\tfrac12\mathsf d_i^2
\quad\text{(paraboloid)}.
\]
The oracle evaluates rational functions only.
\end{corollary}
The proof is in Appendix~\ref{app:apps}. The box holds exactly; the conic constraints hold approximately,
and a strictly feasible point is not needed and not produced.

\subsection{Comparison}\label{sec:compare}

\paragraph{The method of Lee, Song and Zhang.} Their theorem \cite[Theorem~C.3]{LSZ19} takes a compact-block
program with exact analytic centres and gives the guarantee of \autoref{def:sol} in the time
\eqref{eq:lsz}, with $O(\sqrt n\log^2n\,\log(n/\delta))$ short steps and a maintained approximate inverse. With the blocks of \autoref{sec:blocks} and the centres of \autoref{lem:tilt}(b) it applies to the
problems of this section with the same number $n$ of variables. So the sizes $n=O(m+p)$ in this section are
the parameter of \cite{LSZ19}, made explicit; their Corollary C.4, for \eqref{eq:erm} with scalar scores, does
not say how the epigraphs are truncated and does not construct barriers and centres. Since $\omega=\frac94$ \cite{OpenAI26ub,OpenAI26eq} and $\alpha\ge\frac12$ \cite{Uzn26}, both bounds have the
exponent $\frac94$; \cite{Song26} uses the same values. The differences are the number of inversions, which is
$O(\log(n/\delta))$ here, and the absence of terms other than $n^\omega$ and $n^2$.

\paragraph{The companion paper.} For six standard losses (squared, absolute, quantile, hinge, squared hinge,
Huber) and an elastic net penalty, the companion paper \cite{Companion} reduces the problem to a convex
quadratic program with at most $4p+8m$ variables. Its method needs no barrier oracle, and its further time per
inversion is $O(n^2\log n)$. Its output is compared with the minimum over the box but need not lie in the box;
the output of \autoref{thm:erm} does. For logistic regression
the companion paper uses a polyhedral lift of the loss. Its matrices have order
$O(p+m\log^2(m/\delta))$, and its arithmetic model has no logarithm. In \autoref{cor:logistic} the matrices
have order $O(m+p)$ for every $\delta$, and one oracle call includes the exact evaluation of two
logarithms. The two theorems are statements in different models. For $\delta\ge m^{-O(1)}$ and data of
polynomial size both running times are $(m+p)^{\omega+o(1)}$. The dual of a kernel support vector machine is treated in
\cite{Companion}; its dense quadratic form is not a sum over small blocks, and the present method does not
apply to it.

\paragraph{Power regression.} Bubeck, Cohen, Lee and Li \cite{BCLL18} solve power regression to an additive
error with $O^*(1)$ inversions and $O^*(m^{|1/2-1/\mathsf q|})$ products of a dense matrix with a vector. Adil,
Kyng, Peng and Sachdeva \cite{AKPS19,AKPS24} reach a relative error $1/m^{O(1)}$ in time
$m^{\max\{\omega,7/3\}}$, for matrices with polynomially bounded condition numbers. Both bounds hide factors that
depend on $\mathsf q$ and polylogarithmic factors. \autoref{cor:power} has the exponent $\omega$ for every
$\mathsf q>1$, and its time depends on $\mathsf q$ only through $\log\mathsf q$. Since $\omega=\frac94$, the bound of \cite{BCLL18} has the same exponent for
$\frac43\le\mathsf q\le4$, and the method of \cite{LSZ19} with the blocks of row 5 has it for every fixed
$\mathsf q$; the difference to the latter is again the number of inversions.

\section{Mirror maps}\label{sec:mirror}

This section explains and complements \autoref{thm:mirror}. The condition $\psi''\preceq c_\psi B$ is equivalent to the
inequality on which the analysis of the scalar solver rests (\autoref{prop:need}). We outline the proof of the
theorem, give an example, and prove the converse for circular cones (\autoref{prop:circular}). Complete proofs are
in Appendix~\ref{app:mirror}. Throughout, $g$ is a self-concordant, logarithmically homogeneous barrier of degree
$\mu$ for a proper cone $\cK\subseteq\R^{n_0}$, in a fixed frame, and for $a\in\R^{n_0}$
\[
\xi(a)=\prox_g(a),\qquad\sigma(a)=\xi(a)-a=-\nabla g(\xi(a)),\qquad H(a)=g''(\xi(a)),
\]
so that $B(a)=4\,(2I+H(a)+H(a)^{-1})^{-1}$ by \eqref{eq:B}.

\subsection{What domination means}\label{sec:need}

The analysis of the scalar solver rests on \cite[Lemma~2.9]{JKZ26}: twice the pairing of the residual
with the displacement, minus the squared residual, dominates the symmetrized Bregman divergence of the
mirror map. For blocks and an orthogonal matrix $C$, this inequality is the same as the domination of
$\psi''$ by the curvature.

\begin{proposition}[Domination and the residual inequality]\label{prop:need}
Let $\psi\in C^2(\R^{n_0})$ be convex, $c_\psi>0$, let $C$ be an orthogonal matrix, $h\in\R^{n_0}$ and
$G(z)=z-CF(z)-h$. Then $\psi''(a)\preceq c_\psi B(a)$ for all $a\in\R^{n_0}$ if and only if
\begin{equation}\label{eq:relmono}
2\,\ip{G(z)-G(a)}{z-a}-\norm{G(z)-G(a)}^2\ \ge\ \frac1{c_\psi}\,\ip{\nabla\psi(z)-\nabla\psi(a)}{z-a}
\qquad\text{for all }z,a\in\R^{n_0}.
\end{equation}
\end{proposition}
\begin{proof}
For an orthogonal $C$ the first inequality of \eqref{eq:chord} is an equality, so the left side of
\eqref{eq:relmono} equals $\norm{z-a}^2-\norm{F(z)-F(a)}^2$. If $\psi''\preceq c_\psi B$, then by the
second inequality of \eqref{eq:chord}
\[
\ip{\nabla\psi(z)-\nabla\psi(a)}{z-a}=\int_0^1(z-a)^\top\psi''\big(a+t(z-a)\big)(z-a)\,dt
\le c_\psi\big(\norm{z-a}^2-\norm{F(z)-F(a)}^2\big).
\]
Conversely, put $z=a+tv$ in \eqref{eq:relmono}, divide by $t^2$ and let $t\to0$. The left side tends to
$\norm v^2-\norm{F'(a)v}^2=v^\top B(a)v$ and the right side to $v^\top\psi''(a)v/c_\psi$.
\end{proof}

The right side of \eqref{eq:relmono} is the sum of the two Bregman divergences of $\psi$ between $z$ and
$a$, times $1/c_\psi$. So \autoref{thm:mirror} is a statement about this route: a fixed smooth mirror map for which the
residual inequality \eqref{eq:relmono} holds at all pairs of points.

\subsection{Outline of the proof}\label{sec:mirrorproof}

A \emph{complementary pair} is a pair $(\xi^\circ,\sigma^\circ)$ with $\xi^\circ\in\cK$,
$\sigma^\circ\in\cK^*$ and $\ip{\xi^\circ}{\sigma^\circ}=0$. Every vector $a\in\R^{n_0}$ is the
difference $a=\xi^\circ-\sigma^\circ$ of a complementary pair: $\xi^\circ$ is the projection of $a$ onto
$\cK$ and $-\sigma^\circ$ the projection of $a$ onto $-\cK^*$ (Moreau's decomposition \cite{BC17}). The
proof has five steps.
\begin{enumerate}
\item[1.] \emph{Decay.} For a complementary pair and $a=t(\xi^\circ-\sigma^\circ)$, the cone estimates give
$\xi^{\circ\top}B(a)\xi^\circ\le4\mu^2/t^2$ and $\sigma^{\circ\top}B(a)\sigma^\circ\le4\mu^2/t^2$. So the
curvature decays like $t^{-2}$ along every ray, in the direction of the ray.
\item[2.] \emph{Growth rate.} Subtract an affine function, so that $\psi(0)=0$ and $\nabla\psi(0)=0$. By Step~1, $\psi$
grows at most linearly, and the limit
$\psi_\infty(v)=\lim_{t\to\infty}\psi(tv)/t$ is a finite sublinear function that is positive for
$v\ne0$.
\item[3.] \emph{Linearity.} The decay is fast enough to make $\psi_\infty$ linear on $\cK$, linear on
$-\cK^*$, and additive on complementary pairs:
$\psi_\infty(\xi^\circ-\sigma^\circ)=\ip{\varpi_+}{\xi^\circ}-\ip{\varpi_-}{\sigma^\circ}$.
\item[4.] \emph{A vector in every plane.} A subgradient of $\psi_\infty$ at $\xi^\circ-\sigma^\circ$
differs from $\varpi_+$ by a normal of $\cK$ at $\xi^\circ$ and from $\varpi_-$ by a vector of the face
of $\xi^\circ$. For a smooth and strictly convex cone these are multiples of $\sigma^\circ$ and of
$\xi^\circ$. So $\varpi=\varpi_+-\varpi_-$ lies in the plane of every complementary pair.
\item[5.] \emph{Circularity.} Then $\ip\varpi v$ is constant on the unit vectors of the boundary of
$\cK$, and the section $\{v\in\cK:\ip\varpi v=1\}$ is a ball.
\end{enumerate}

\subsection{An example: the cone over the \texorpdfstring{$\ell_4$}{l4} ball}\label{sec:l4}

\begin{proposition}\label{prop:l4}
The cone $\cK_4=\{v\in\R^3:\ v_1^4+v_2^4\le v_3^4,\ v_3\ge0\}$ satisfies the hypotheses of
\autoref{thm:mirror} on the cone, and no invertible linear image of $\cK_4$ is a circular cone. So for
every self-concordant, logarithmically homogeneous barrier of $\cK_4$ and in every frame, no function
$\psi$ as in \autoref{thm:mirror} exists.
\end{proposition}
The proof is in Appendix~\ref{app:mirror}.

\subsection{Circular cones have a mirror map}\label{sec:circular}

The condition of \autoref{thm:mirror} is also sufficient. For the half-line, \eqref{eq:scalar-mirror} is a
mirror map; for a circular cone, two functions of one variable, one along each of the two boundary rays of
a plane through the axis, can be combined.

\begin{proposition}[Circular cones]\label{prop:circular}
Let $n_0\ge2$ and $\mathsf c>0$, and write the points of $\R^{n_0}$ as $(t,x)$ with $t\in\R$ and
$x\in\R^{n_0-1}$. Let $\cK=\{(t,x):t\ge\mathsf c\norm x\}$, let $g$ be any self-concordant, logarithmically
homogeneous barrier for $\cK$, and let $B$ be its curvature \eqref{eq:B}. Let
$\varphi(t)=t\arctan t-\frac12\log(1+t^2)$, so that $\varphi''(t)=1/(1+t^2)$, and
\begin{equation}\label{eq:circmirror}
\psi(t,x)=\varphi\big(t-\mathsf c\norm x\big)+\mathsf c^2\,\varphi\Big(t+\frac{\norm x}{\mathsf c}\Big).
\end{equation}
Then $\psi$ is of class $C^2$ with $\psi''(a)\succ0$ for all $a$, so it is strictly convex, and there is a number $c_\psi$,
which depends on $\mathsf c$ and on the degree of $g$, with $\psi''(a)\preceq c_\psi B(a)$ for all
$a\in\R^{n_0}$. There is also a function of class $C^\infty$ with these properties, with $3c_\psi$ in the place of
$c_\psi$.
\end{proposition}
The proof is in Appendix~\ref{app:mirror}. It first compares two barriers of the same cone at the same
input: their curvatures differ at most by the factor $(\mu_1+\mu_2)^2$, where $\mu_1$ and $\mu_2$ are the
degrees. So the existence of a mirror map is a property of the cone and the frame, and it can be
checked for the barrier $-\log(t^2-\mathsf c^2\norm x^2)$. Every circular cone has the form of the
proposition in suitable orthonormal coordinates. With \autoref{thm:mirror} this gives a characterization:
for a cone in dimension at least three whose boundary is a $C^1$ hypersurface away from the origin and whose
proper nonzero faces are rays, a strictly convex $C^2$ function with a Hessian that is dominated by the
curvature exists only if the cone is circular in the given frame, and then there is one of class $C^\infty$. In
dimension two every proper cone
is circular. The lifted cones $\hK_i$ of \autoref{sec:path} are not circular
in general, and a change of the frame can change circularity.

\subsection{What the theorem excludes}\label{sec:meaning}

\autoref{thm:mirror} excludes one fixed strictly convex function of class $C^2$ whose Hessian is dominated by
the curvature everywhere; by \autoref{prop:need} this is the residual inequality \eqref{eq:relmono} at all pairs
of points, for one orthogonal $C$. Polyhedral cones are not covered, because their faces are not rays; the
orthant has the mirror map \eqref{eq:scalar-mirror} in every coordinate. For one orthogonal $C$, the
inequality at all pairs of points already forces the domination. What the theorem leaves open are arguments that need
the inequality only at the root, only for the pairs that an algorithm visits, or only for a contraction $C$ that is not
orthogonal, and potentials that depend on a further state, not only on the iterate. The potential of \autoref{sec:potential} uses the first and the last possibility: up to terms that do not depend on the
iterate, its first part is a Euclidean divergence with one scale per block, and the scales change with the iterate.

\section{Numerical checks}\label{sec:numerics}

We checked the inequalities and constants numerically, one component at a time. Appendix~\ref{app:numerics} describes
the experiments. No experiment runs the algorithm of \autoref{thm:main} as a whole, because its constants put it out
of reach.

\emph{Inequalities.} The bounds of \autoref{lem:cone}, the constants in the proof of \autoref{prop:circular} and all
rows of \autoref{tab:blocks} were evaluated with $50$ or $60$ digits at random points, also very close to the
boundaries. No inequality failed, and the operator bounds of \autoref{lem:cone} were attained up to the relative
error $10^{-8}$.

\emph{Stages.} The stages of \autoref{sec:path}, with the solver replaced by a Newton solve and the largest
admissible error, were run on four small programs from the start to the end, in $71$ stages. Every new pair was central
up to $0.0053$, where \autoref{lem:stage} gives $0.0076$.

\emph{Solver.} The ideal chain of Algorithm~1 was run on the equations of three such stages. The residual fell below the
accuracy that a stage needs after about a thousand block updates, in at most $6.2\cdot10^{16}$ nominal iterations, where
the horizon is $6.1\cdot10^{23}$. At $750$ states the expected decrease of the potential, computed by enumeration,
was at least $4.1$ times the decrease that \autoref{prop:drift} requires.

Not tested are the sampler and the coupling at the parameters of the paper, inexact evaluations inside the solver,
and Steps~2 to~5 of the proof of \autoref{thm:mirror}.

\section{Related work and open problems}\label{sec:open}

\paragraph{Related work.} The algorithms of \cite{CLS21,vdB20} solve linear programs in time
$O^*(n^\omega+n^{2.5-\alpha/2}+n^{2+1/6})$, and \cite{JSWZ21} improves the last term to $n^{2+1/18}$.
Lee, Song and Zhang \cite{LSZ19} obtain the bound \eqref{eq:lsz} for compact-block programs, with the
construction of the artificial variable that we use in \autoref{sec:lift}; \autoref{thm:main} has their
output guarantee, under a weaker hypothesis on the centres. For the same
problem, Liu, Peng, Tang, Weng and Yang \cite{LPTWY25} obtain the time $\Otil(nd+d^6\sqrt n)$, which is better when
the number $d$ of equations is much smaller than $n$, and Jiang, Li, Sidford and Zhang \cite{JLSZ26} treat sums of
losses that depend on two coordinates each; both use short steps and dynamic data structures.
Long steps are due to \cite{JKZ26} and, independently, to \cite{Song26}, for linear programs. The companion paper
\cite{Companion} identifies the equation as a fixed point of two reflected resolvents and extends it to
monotone complementarity problems; its frames are diagonal and its barrier is the logarithm. Pereira
and Goulart \cite{PG26} describe the central points of conic programs as roots of one residual in
Minty's coordinates, in an arbitrary metric and for logarithmically homogeneous barriers, and they
prove local convergence of Douglas--Rachford and Newton iterations; barrier-based smoothings of the
projection onto a cone go back to Chua and Li \cite{CL13}. \autoref{thm:fp} is this description
for a product of blocks; the global results of this paper are the curvature bound, the bound on the
solution, and the solver. Self-concordant barriers and their calculus, including barriers for conic
hulls, are due to Nesterov and Nemirovskii \cite{NN94}; the optimal degree for conic hulls is studied in
\cite{FJS96,Hildebrand22}.

\paragraph{The solvers for linear programs.} No result of \cite{JKZ26} or \cite{Song26} is used as a black box, because their solvers are stated for
the scalar map $\sqrt{a^2+4}$. We use the ideas of the data structures of \cite[Section~5.4 and
Appendix~A]{JKZ26} and prove the block versions that we need. The labeled row-query structure
\cite[Theorem~5.13]{JKZ26} becomes \autoref{lem:rows}. The residual sampler with a sketch tree and a
rejection step \cite[Theorem~5.12 and Algorithm~6]{JKZ26}, which goes back to \cite{BLLSSSW21}, becomes
\autoref{lem:sampler}; we use random signs and medians of means in place of Gaussian sketches, so that
fair random bits suffice. The coupling argument for adaptive queries \cite[Lemma~A.4]{JKZ26} becomes
\autoref{lem:shadow}. The weights, the form of the step and the cleanup of overfull buckets are modelled on
\cite[Algorithms~3 and~4]{JKZ26}; the convergence analysis of \cite[Theorem~5.4, Lemma~5.9,
Theorem~5.10]{JKZ26} rests on the mirror map and is replaced by \autoref{sec:solver}.

\paragraph{Open problems.}
\begin{enumerate}
\item \emph{Finite precision and inexact oracles.} We do not prove a bit complexity bound. For linear programs, \cite{JKZ26} expects that the long-step method can be
implemented in finite precision with polylogarithmic overhead, and \cite{GPV23} bounds the bit complexity of
earlier fast algorithms. For the losses that contain a
logarithm or a power, the first step would be a version of \autoref{thm:main} for oracles with a small
error.
\item \emph{The number of updates.} The horizon $T$ is a worst-case bound. In the runs of
\autoref{sec:numerics} the residual falls below $\varepsilon$ after fewer than $180\,\Lambda$ nominal iterations,
where $T$ is about $2\cdot10^9\,\Lambda$. A bound on the expected stopping time
that explains this needs a drift argument for the residual and not for the potential.
\item \emph{Blocks of growing dimension.} Softmax regression with many classes, large second-order cones and
semidefinite blocks need a solver whose cost is a small polynomial in the block dimension.
\item \emph{Which other cones have mirror maps?} \autoref{thm:mirror} and \autoref{prop:circular} answer the question
for cones that are smooth and strictly convex. Polyhedral cones other than the orthant, and cones with
some flat faces, are open.
\item \emph{Monotone problems over cones.} The solver needs only $\norm C\le1$ (\autoref{rem:scalar}). A
long step for monotone complementarity problems over products of cones, which contain convex quadratic
objectives that couple the blocks, needs the block form of the path-following lemmas of \cite{Companion}.
\item \emph{Constraints on the parameters.} In \autoref{thm:erm} the parameters lie in a box, which the output
satisfies exactly. An exact correction for further linear constraints, as in \autoref{cor:power}, is open.
\end{enumerate}

\paragraph{Methodology.} This paper was produced with AI systems under the direction of the author. The first proof of
the main theorem, with the homogenization of the blocks, the solver with adaptive radii and the obstruction to mirror
maps, was drafted by GPT-6.3 Astra Pro (OpenAI). Claude (Anthropic), used through Claude Code, checked and reworked this
draft, constructed the barriers and the applications, wrote the text and the code, ran the numerical checks and
searched the literature. GPT-6.3 Astra Pro then reviewed two versions and suggested further results, among them the
optimality of the factor in the homogenization and the smooth mirror map for circular cones. The proofs were checked by
AI systems and, in part, numerically. They have not been checked by an independent human expert.

\bibliographystyle{alpha}
\bibliography{refs}

\appendix

\section[Barriers: proofs]{Barriers: proofs of the standard facts, the triangle and the homogenization}\label{app:barrier}

This appendix contains the proofs for Sections~\ref{sec:prelim} to~\ref{sec:geometry} that are calculations with
self-concordant functions.

\begin{proof}[Proof of \autoref{lem:local}]
(a) The derivative of $t\mapsto\norm v_{x+tv}^2=\phi''(x+tv)[v,v]$ is $\phi'''(x+tv)[v,v,v]$, which
is at most $2\norm v_{x+tv}^3$ in absolute value by \eqref{eq:sc}. So the derivative of
$t\mapsto\norm v_{x+tv}^{-1}$ lies in $[-1,1]$. The two bounds follow from
$1/\mathsf r-t\le\norm v_{x+tv}^{-1}\le1/\mathsf r+t$.

(b) Suppose that $x+v\notin\cD$, and let $t^*\le1$ be the first $t>0$ with $x+tv\notin\cD$. Because $\cD$
is open, $x+t^*v$ is a boundary point. On $[0,t^*)$ the second derivative of $t\mapsto\phi(x+tv)$ is
$\norm v_{x+tv}^2\le\mathsf r^2/(1-\mathsf r)^2$ by (a). So $\phi(x+tv)$ stays bounded as $t\to t^*$,
which contradicts the definition.

(c) By the change of variables $v\mapsto\phi''(x)^{-1/2}v$ we may assume $\phi''(x)=I$. Let $\mathsf T$ be
the symmetric trilinear form $\phi'''(x)$, and let $\mathsf T_0$ be the maximum of
$\mathsf T(v_1,v_2,v_2)$ over all unit vectors $v_1,v_2$. We show
$\mathsf T_0\le\max_{\norm v=1}\mathsf T(v,v,v)$; this and the same statement for $-\mathsf T$ give (c),
by \eqref{eq:sc}. Assume $\mathsf T_0>0$. Among the maximizers choose one for which $t=\ip{v_1}{v_2}$ is
largest; replacing $v_2$ by $-v_2$ does not change the value, so $t\ge0$. The conditions of Lagrange for
the two unit vectors read
\[
\mathsf T(\cdot,v_2,v_2)=\mathsf T_0\,\ip{v_1}\cdot\qquad\text{and}\qquad
\mathsf T(v_1,v_2,\cdot)=\mathsf T_0\,\ip{v_2}\cdot\ .
\]
They give $\mathsf T(v_2,v_2,v_2)=\mathsf T_0t$ and $\mathsf T(v_2,v_1,v_1)=\mathsf T_0t$. Suppose
$t<1$ and let $v_3=(v_1+v_2)/\sqrt{2+2t}$, a unit vector. Then
\[
\mathsf T(v_2,v_3,v_3)=\frac{\mathsf T(v_2,v_1,v_1)+2\,\mathsf T(v_2,v_1,v_2)+\mathsf T(v_2,v_2,v_2)}{2+2t}
=\frac{\mathsf T_0t+2\mathsf T_0+\mathsf T_0t}{2+2t}=\mathsf T_0 .
\]
So $(v_2,v_3)$ is also a maximizer, and $\ip{v_2}{v_3}=\sqrt{(1+t)/2}>t$. This contradicts the
choice of the maximizer. Thus $t=1$, that is, $v_1=v_2$.

(d) Fix $v'\in\R^{n_0}$; the segment from $x$ to $x+v$ lies in $\cD$ by (b). The derivative of
$t\mapsto\norm{v'}_{x+tv}^2$ is $\phi'''(x+tv)[v,v',v']$. By (c) and (a) its absolute value is at most
$2\norm v_{x+tv}\norm{v'}_{x+tv}^2\le\frac{2\mathsf r}{1-t\mathsf r}\norm{v'}_{x+tv}^2$. So
$\big|\log\big(\norm{v'}_{x+v}^2/\norm{v'}_x^2\big)\big|\le\int_0^1\frac{2\mathsf r}{1-t\mathsf r}\,dt
=-2\log(1-\mathsf r)$.

(e) For $v'$ with $\norm{v'}_x=1$, parts (a) and (d), applied to the step $tv$, give
$|\phi''(x+tv)[v,v']|\le\norm v_{x+tv}\norm{v'}_{x+tv}\le\mathsf r(1-t\mathsf r)^{-2}$. Thus
$|\ip{\nabla\phi(x+v)-\nabla\phi(x)}{v'}|\le\int_0^1\mathsf r(1-t\mathsf r)^{-2}dt=\mathsf r/(1-\mathsf r)$.

(f) The segment from $x$ to $x+v$ lies in $\cD$, and by (a)
$\ip{\nabla\phi(x+v)-\nabla\phi(x)}v=\int_0^1\norm v_{x+tv}^2\,dt
\ge\int_0^1\frac{\mathsf r^2}{(1+t\mathsf r)^2}\,dt=\frac{\mathsf r^2}{1+\mathsf r}$.
\end{proof}

\begin{proof}[Proof of \autoref{lem:newton}]
Let $v=x^+-x$ and $\mathsf r=\norm v_x=\dec_\phi(x)$. Then $x^+\in\cD$ by \autoref{lem:local}(b). Because
$\nabla\phi(x)=-\phi''(x)v$,
\[
\nabla\phi(x^+)=\nabla\phi(x)+\int_0^1\phi''(x+tv)\,v\,dt=\int_0^1\big(\phi''(x+tv)-\phi''(x)\big)v\,dt .
\]
By \autoref{lem:local}(d) the eigenvalues of $\phi''(x)^{-1/2}\phi''(x+tv)\phi''(x)^{-1/2}-I$ lie between
$(1-t\mathsf r)^2-1$ and $(1-t\mathsf r)^{-2}-1$, and both have absolute value at most
$(1-t\mathsf r)^{-2}-1$. So
$\dnorm{\nabla\phi(x^+)}x\le\mathsf r\int_0^1\big((1-t\mathsf r)^{-2}-1\big)dt=\mathsf r^2/(1-\mathsf r)$.
By \autoref{lem:local}(d) again, $\dnorm\cdot{x^+}\le(1-\mathsf r)^{-1}\dnorm\cdot x$, which gives the
first claim. For the second, let $\mathsf r^*=\norm{x^*-x}_x$. By \autoref{lem:local}(f) and
$\nabla\phi(x^*)=0$,
\[
\frac{(\mathsf r^*)^2}{1+\mathsf r^*}\le\ip{\nabla\phi(x^*)-\nabla\phi(x)}{x^*-x}=-\ip{\nabla\phi(x)}{x^*-x}
\le\dec_\phi(x)\,\mathsf r^* ,
\]
so $\mathsf r^*\le\dec_\phi(x)/(1-\dec_\phi(x))$, and $\norm{x-x^*}\le\mathsf r^*$ because
$\phi''(x)\succeq I$.
\end{proof}

\begin{proof}[Proof of \autoref{lem:hom}]
Differentiate $g(tx)=g(x)-\mu\log t$ once and twice in $x$ to get the first two identities. Differentiate
the first identity in $t$ at $t=1$ to get the third, and differentiate $g(tx)=g(x)-\mu\log t$ in $t$ at
$t=1$ to get the fourth. Then $x^\top g''(x)x=-\ip{\nabla g(x)}x=\mu$ and
$\nabla g(x)^\top g''(x)^{-1}\nabla g(x)=x^\top g''(x)x=\mu$. Finally
$|\ip{\nabla g(x)}v|=|x^\top g''(x)v|\le\norm x_x\norm v_x$. If $g$ is self-concordant, it is of class
$C^3$, and the third derivative of $g(tx)=g(x)-\mu\log t$ in $t$ at $t=1$ gives $g'''(x)[x,x,x]=-2\mu$. For
$x\ne0$, $\mu=\norm x_x^2>0$, and \eqref{eq:sc} reads $2\mu\le2\mu^{3/2}$, that is, $\mu\ge1$.
\end{proof}

\begin{proof}[Proof of \autoref{prop:triangle}]
The function $\phi_\ell$ is the sum of three negative logarithms of affine functions that are positive on the
triangle, so it is a self-concordant barrier with parameter $3$; its
Hessian is positive definite because the three gradients span the plane. Write
$\mathsf d_\pm=1-x_1/\ell\pm x_2$. Then
\[
\frac{\partial\phi_\ell}{\partial x_1}=-\frac1{1+x_1}+\frac1\ell\Big(\frac1{\mathsf d_+}+\frac1{\mathsf d_-}\Big),
\qquad
\frac{\partial\phi_\ell}{\partial x_2}=-\frac1{\mathsf d_+}+\frac1{\mathsf d_-},
\]
\[
\frac{\partial^2\phi_\ell}{\partial x_1^2}=\frac1{(1+x_1)^2}+\frac1{\ell^2}\Big(\frac1{\mathsf d_+^2}+\frac1{\mathsf d_-^2}\Big),
\qquad
\frac{\partial^2\phi_\ell}{\partial x_2^2}=\frac1{\mathsf d_+^2}+\frac1{\mathsf d_-^2},
\qquad
\frac{\partial^2\phi_\ell}{\partial x_1\partial x_2}=\frac1\ell\Big(\frac1{\mathsf d_-^2}-\frac1{\mathsf d_+^2}\Big).
\]
At $x=0$ this gives $\phi_\ell''(0)=\diag(1+2/\ell^2,\,2)$. At $x=(\ell-1/\ell,0)$ we have
$\mathsf d_+=\mathsf d_-=\ell^{-2}$, so the Hessian is diagonal with second entry $2\ell^4$, and the gradient
is $(2\ell-\frac1{1+\ell-1/\ell},\,0)$. In the frame, $H=g''(\xi)=S^{-1}\phi_\ell''(x)S^{-1}$ is diagonal
with second entry $2\ell^4/2=\ell^4$. By \eqref{eq:B}, $B(a)$ has the eigenvalue
$4/(2+\ell^4+\ell^{-4})$. The second coordinate of $a=Sx+S^{-1}\nabla\phi_\ell(x)$ is $0$, and with
$t=\sqrt{1+2/\ell^2}\in(1,1.23)$ the first is
\[
a_1=t\Big(\ell-\frac1\ell\Big)+\frac1t\Big(2\ell-\frac1{1+\ell-1/\ell}\Big).
\]
So $a_1\le1.23\,\ell+2\ell\le4\ell$ and $a_1\ge\ell-\frac1\ell+\frac{2\ell-0.4}{1.23}\ge2\ell$. Finally
$4\ell^{-4}(1+4\ell)^2\le4\ell^{-4}(4.5\,\ell)^2=81/\ell^2$.

For the last statement, let \eqref{eq:star-intro} hold for $G$, the root $a$ and $c_0$. For an
orthogonal $C$ the first inequality of \eqref{eq:chord} is an equality, so for all $z$
\[
\norm{z-a}^2-\norm{F(z)-F(a)}^2=2\,\ip{G(z)}{z-a}-\norm{G(z)}^2\ \ge\
\frac{2c_0\,\norm{z-a}^2}{(1+\norm z)(1+\norm a)} .
\]
Put $z=a+tv$ with a unit eigenvector $v$ of $B(a)$ for its smallest eigenvalue, divide by $t^2$ and let
$t\to0$. The left side tends to $v^\top B(a)v=\lambda_{\min}(B(a))$, and the right side to
$2c_0/(1+\norm a)^2$. So $2c_0\le\lambda_{\min}(B(a))(1+\norm a)^2\le81/\ell^2$.
\end{proof}

\begin{proof}[Proof of \autoref{lem:homog}]
\emph{The cone.} $\hK$ is convex and closed under multiplication by $\theta\ge0$. It is closed: if
$(\theta_jx_j,\theta_j)$ converges and $\lim\theta_j>0$ then $x_j$ converges in $K$, and if
$\lim\theta_j=0$ then $\theta_jx_j\to0$ because $K$ is bounded. It contains no line, because
$\theta\ge0$ on $\hK$ and $\theta=0$ only at the origin. Its interior is the set
$\{\theta>0,\ u/\theta\in\interior K\}$, which is nonempty.

\emph{Derivatives along a line.} Fix a point $(u,\theta)$ of the interior and a direction
$(\dot u,\dot\theta)$, and consider the line $t\mapsto(u+t\dot u,\theta+t\dot\theta)$. Along the line
let $\bar x=u/\theta$, $\upsilon=(\dot u-\dot\theta\,\bar x)/\theta$ and $\iota=\dot\theta/\theta$; all
three depend on $t$. A direct computation gives
\[
\frac{d\bar x}{dt}=\upsilon,\qquad\frac{d\iota}{dt}=-\iota^2,\qquad\frac{d\upsilon}{dt}=-2\iota\,\upsilon .
\]
Let $\Psi(t)=\phi(\bar x)-4\nu\log\theta$, so that $\Phi=7\,\Psi$ along the line. With all
differentials of $\phi$ taken at $\bar x$,
\begin{align*}
\Psi'&=\ip{\nabla\phi}\upsilon-4\nu\iota,\\
\Psi''&=\phi''[\upsilon,\upsilon]-2\iota\,\ip{\nabla\phi}\upsilon+4\nu\iota^2,\\
\Psi'''&=\phi'''[\upsilon,\upsilon,\upsilon]-6\iota\,\phi''[\upsilon,\upsilon]
+6\iota^2\ip{\nabla\phi}\upsilon-8\nu\iota^3 .
\end{align*}
For the third line, differentiate the second: the term $\phi''[\upsilon,\upsilon]$ gives
$\phi'''[\upsilon,\upsilon,\upsilon]-4\iota\phi''[\upsilon,\upsilon]$, the term
$-2\iota\ip{\nabla\phi}\upsilon$ gives
$2\iota^2\ip{\nabla\phi}\upsilon-2\iota\phi''[\upsilon,\upsilon]+4\iota^2\ip{\nabla\phi}\upsilon$, and the
last term gives $-8\nu\iota^3$. The first two lines at $t=0$ are \eqref{eq:homgrad} and the equality in
\eqref{eq:homhess}.

\emph{Self-concordance.} Put $\mathsf a=\norm\upsilon_{\bar x}$ and $\mathsf b=\sqrt\nu\,|\iota|$. By
\eqref{eq:nu} there is a number $\mathsf s\in[-1,1]$ with
$\iota\,\ip{\nabla\phi}\upsilon=\mathsf s\,\mathsf a\mathsf b$. So
\[
\Psi''=\mathsf D:=\mathsf a^2-2\mathsf s\mathsf a\mathsf b+4\mathsf b^2\ \ge\
\mathsf a^2-2\mathsf a\mathsf b+4\mathsf b^2\ \ge\ \tfrac12\big(\mathsf a^2+\mathsf b^2\big),
\]
because $\frac12\mathsf a^2-2\mathsf a\mathsf b+\frac72\mathsf b^2\ge0$. This is the inequality in
\eqref{eq:homhess}. In particular $\Phi''\succ0$: if $\mathsf a=\mathsf b=0$ then $\dot\theta=0$ and
$\dot u=0$. In the third derivative, the sum of the three terms that contain $\iota$ has the sign opposite to $\iota$:
\[
\Psi'''-\phi'''[\upsilon,\upsilon,\upsilon]=-\frac{2\operatorname{sgn}(\iota)}{\sqrt\nu}\,
\big(3\mathsf a^2\mathsf b-3\mathsf s\mathsf a\mathsf b^2+4\mathsf b^3\big),
\]
and the bracket is $\mathsf b\,(3\mathsf a^2-3\mathsf s\mathsf a\mathsf b+4\mathsf b^2)\ge0$. With
\eqref{eq:sc} and $\nu\ge1$,
\[
\tfrac12|\Psi'''|\ \le\ \mathsf P:=\mathsf a^3+3\mathsf a^2\mathsf b-3\mathsf s\mathsf a\mathsf b^2+4\mathsf b^3
=\mathsf Q+\tfrac32\mathsf b\,\mathsf D,\qquad\mathsf Q=\mathsf a^3+\tfrac32\mathsf a^2\mathsf b-2\mathsf b^3 .
\]
We claim $\mathsf P\le\sqrt7\,\mathsf D^{3/2}$. The number $\mathsf Q$ does not depend on $\mathsf s$,
and $\mathsf D\ge\mathsf D_1:=\mathsf a^2-2\mathsf a\mathsf b+4\mathsf b^2\ge3\mathsf b^2$. If
$\mathsf Q\le0$, then $\mathsf P\le\frac32\mathsf b\mathsf D\le\frac{\sqrt3}2\mathsf D^{3/2}$. If
$\mathsf Q>0$, then $\mathsf P\,\mathsf D^{-3/2}=\mathsf Q\,\mathsf D^{-3/2}+\frac32\mathsf b\,\mathsf D^{-1/2}$
decreases in $\mathsf D$, so it is largest for $\mathsf s=1$, where it equals
\[
\frac{1+3t-3t^2+4t^3}{(1-2t+4t^2)^{3/2}}\qquad\text{with }t=\mathsf b/\mathsf a
\]
(and $\frac12$ for $\mathsf a=0$). The derivative of this function of $t\ge0$ has the sign of
$-(t+2)(3t-1)$, so its maximum is at $t=\frac13$, where the numerator is $\frac{49}{27}$ and the
denominator is $(\frac79)^{3/2}$; the maximum is $\sqrt7$. This proves the claim. Thus
$|\Phi'''|=7|\Psi'''|\le14\sqrt7\,(\Psi'')^{3/2}=2\,(\Phi'')^{3/2}$ along the line. This is \eqref{eq:sc}
for $\Phi$.

\emph{Boundary and homogeneity.} Let a sequence of interior points converge to a boundary point
$(u,\theta)$ of $\hK$. If $\theta>0$ then $u/\theta$ is a boundary point of $K$, so $\phi\to\infty$
while $\log\theta$ stays bounded. If $\theta=0$ then $-\log\theta\to\infty$, while $\phi$ is bounded
below on $\interior K$: it tends to infinity at the boundary of the compact set $K$, so it attains its
minimum. In both cases $\Phi\to\infty$. Homogeneity of degree $7\cdot4\nu$ is immediate from the
formula. By \autoref{lem:hom}, $\Phi$ is a barrier with parameter $\mu$.
\end{proof}

\begin{proof}[Proof of \autoref{prop:seven}]
Let $0<\mathsf e<1$, and let $\mathsf r$ be the function on $(-1,1+\mathsf e)$ with
\[
\mathsf r(x)=\begin{cases}1+x,&x\le0,\\1+x-x^2/\mathsf e,&0\le x\le\mathsf e,\\1+\mathsf e-x,&x\ge\mathsf e .\end{cases}
\]
It is positive and of class $C^1$, $|\mathsf r'|\le1$, and $\mathsf r\ge1$ on $[0,\mathsf e]$. Let $\phi$ be the function with
$\phi''=\mathsf r^{-2}$ and $\phi'(0)=1-\mathsf e$. It is of class $C^3$, it tends to infinity at both endpoints, and
$|\phi'''|=2|\mathsf r'|\,\mathsf r^{-3}\le2(\phi'')^{3/2}$. So $\phi$ is self-concordant.

\emph{The parameter is $1$,} that is, $|\phi'|\le1/\mathsf r$. The derivative of $1/\mathsf r+\phi'$ is
$(1-\mathsf r')/\mathsf r^2\ge0$, and $1/\mathsf r+\phi'$ is constant for $x\le0$, with the value $2-\mathsf e>0$; so it is positive.
The derivative of $1/\mathsf r-\phi'$ is $-(1+\mathsf r')/\mathsf r^2\le0$, and $1/\mathsf r-\phi'$ is constant for $x\ge\mathsf e$, with
the value $1-\phi'(\mathsf e)=\mathsf e-\int_0^\mathsf e\mathsf r^{-2}\ge0$; so it is nonnegative.

\emph{The third derivative.} Take $\nu=1$, the point $(u,\theta)=(0,1)$ and the direction $(\dot u,\dot\theta)=(1,\frac13)$ in the
formulas for $\Psi''$ and $\Psi'''$ in the proof of \autoref{lem:homog}. There $\upsilon=1$, $\iota=\frac13$, $\phi'(0)=1-\mathsf e$,
$\phi''(0)=1$ and $\phi'''(0)=-2$, so
\[
\Psi''=1-\tfrac23(1-\mathsf e)+\tfrac49=\tfrac79+\tfrac23\mathsf e,\qquad
\Psi'''=-2-2+\tfrac23(1-\mathsf e)-\tfrac8{27}=-\tfrac{98}{27}-\tfrac23\mathsf e .
\]
If $\mathsf k\Psi$ satisfies \eqref{eq:sc}, then $\mathsf k\ge(\Psi''')^2/\big(4(\Psi'')^3\big)$. For $\mathsf e\to0$ the right side tends to
$\big(\frac{98}{27}\big)^2\big/\big(4\big(\frac79\big)^3\big)=7$. So for every $\mathsf k<7$ some $\mathsf e$ gives a counterexample.
\end{proof}

\paragraph{The third bound of \autoref{lem:cone}.} For a self-concordant function $g$ and points $x,y$ of its
domain let $D_g(y,x)=g(y)-g(x)-\ip{\nabla g(x)}{y-x}\ge0$ be the Bregman divergence.

\begin{lemma}[Hessians and Bregman divergences]\label{lem:bregman}
Let $g$ be self-concordant on $\cD$, and let $\mathsf b=\log2-\frac12$, so that $8\mathsf b<1.55$. For all
$x,y\in\cD$ and all $v\in\R^{n_0}$,
\[
\norm v_y\ \le\ \big(4\,D_g(x,y)+8\mathsf b\big)\,\norm v_x .
\]
\end{lemma}
\begin{proof}
\emph{Two bounds.} Let $x,z\in\cD$ and $\mathsf r=\norm{z-x}_x$. Because
$D_g(z,x)=\int_0^1(1-t)\norm{z-x}_{x+t(z-x)}^2\,dt$, \autoref{lem:local}(a) gives
\[
D_g(z,x)\ \ge\ \int_0^1\frac{(1-t)\,\mathsf r^2}{(1+t\mathsf r)^2}\,dt=\mathsf r-\log(1+\mathsf r)
\ \ge\ \frac{\mathsf r}2-\mathsf b ,
\]
where the last step holds because $\mathsf r/2-\log(1+\mathsf r)$ is smallest at $\mathsf r=1$. If
$\mathsf r<1$, the same lemma gives
$D_g(z,x)\le\int_0^1(1-t)\mathsf r^2(1-t\mathsf r)^{-2}dt=-\mathsf r-\log(1-\mathsf r)$.

\emph{The comparison.} Let $\norm v_x=1$. The points $z_\pm=x\pm\frac12v$ lie in $\cD$ by
\autoref{lem:local}(b). For every $z\in\cD$,
$D_g(z,y)=D_g(z,x)+D_g(x,y)+\ip{\nabla g(x)-\nabla g(y)}{z-x}$. Take the mean over $z=z_+$ and $z=z_-$:
the linear terms cancel, and the upper bound with $\mathsf r=\frac12$ gives
\[
\tfrac12\big(D_g(z_+,y)+D_g(z_-,y)\big)\ \le\ D_g(x,y)-\tfrac12+\log2=D_g(x,y)+\mathsf b .
\]
By the lower bound at the point $y$, the left side is at least
$\frac14(\norm{z_+-y}_y+\norm{z_--y}_y)-\mathsf b\ge\frac14\norm v_y-\mathsf b$, because
$z_+-z_-=v$. So $\norm v_y\le4D_g(x,y)+8\mathsf b$.
\end{proof}

\begin{proof}[Proof of the third bound of \eqref{eq:cone}]
Let $\mathsf r=\norm a$, $\mathsf d=\xi-e$ and $\mathsf w=\nabla g(\xi)-\nabla g(e)$. By \autoref{lem:hom},
$\nabla g(e)=-e$, and $\xi+\nabla g(\xi)=a$, so $\mathsf d+\mathsf w=a$. Therefore
\[
D_g(e,\xi)+D_g(\xi,e)=\ip{\mathsf w}{\mathsf d}\ \le\ \tfrac14\norm{\mathsf d+\mathsf w}^2=\tfrac14\mathsf r^2 ,
\]
and each of the two divergences is at most $\mathsf r^2/4$. By \autoref{lem:bregman} for the pairs
$(e,\xi)$ and $(\xi,e)$, and because $g''(e)=I$,
\begin{equation}\label{eq:opsharp}
\norm{H^{1/2}}\le\mathsf r^2+2\qquad\text{and}\qquad\norm{H^{-1/2}}\le\mathsf r^2+2 .
\end{equation}
Let $t$ be an eigenvalue of $H$. By \eqref{eq:B} the claim is $2+t+1/t\le4\mu(1+\mathsf r)^2$. There are
three cases; each uses $\mu\ge1$.

\emph{Case $\mathsf r\le1$.} For a vector $v\ne0$, the derivative of
$t'\mapsto\log\norm v_{e+t'\mathsf d}^2$ is at most $2\norm{\mathsf d}_{e+t'\mathsf d}$ in absolute
value, by \autoref{lem:local}(c). So
\[
\Big|\log\frac{\norm v_\xi^2}{\norm v^2}\Big|\le2\int_0^1\norm{\mathsf d}_{e+t'\mathsf d}\,dt'
\le2\Big(\int_0^1\norm{\mathsf d}_{e+t'\mathsf d}^2\,dt'\Big)^{1/2}=2\sqrt{\ip{\mathsf w}{\mathsf d}}\le\mathsf r .
\]
Thus $e^{-\mathsf r}\le t\le e^{\mathsf r}$ and
$2+t+1/t\le2+2\cosh\mathsf r\le4+2\mathsf r^2\le4\mu(1+\mathsf r)^2$.

\emph{Case $1\le\mathsf r\le\sqrt\mu$.} By \eqref{eq:opsharp}, $t$ and $1/t$ are at most
$(\mathsf r^2+2)^2$, and one of them is at most $1$. So
$2+t+1/t\le3+(\mathsf r^2+2)^2=7+4\mathsf r^2+\mathsf r^4\le4\mathsf r^2(1+\mathsf r)^2$, because
$3\mathsf r^4+8\mathsf r^3\ge7$. And $\mathsf r^2\le\mu$.

\emph{Case $\mathsf r\ge\sqrt\mu$.} By \eqref{eq:coneweak},
$2+t+1/t\le2+\mu\mathsf r^2+2\mu^2\le2+3\mu\mathsf r^2\le4\mu(1+\mathsf r)^2$.
\end{proof}

\begin{proof}[Proof of \autoref{prop:order}]
The function $-\mathsf p\log$ is self-concordant for $\mathsf p\ge1$, so $f$ is a sum of self-concordant
functions of linear forms. Its Hessian is $\diag(y_i^{-2})+\mathsf p\,(y_1+y_2+y_3)^{-2}\one\one^\top\succ0$,
it tends to infinity at the boundary of the orthant, and it is logarithmically homogeneous of degree
$\mathsf p+3$.

\emph{An eigenvalue.} Let $t>0$, $y=(t,t,1)$, $\xi=Sy$ and $a=\xi+\nabla g(\xi)=Sy+S^{-1}\nabla f(y)$, so
that $\xi=\prox_g(a)$ and $H=g''(\xi)=S^{-1}f''(y)S^{-1}$. Let $v=(1,-1,0)$. Because $\one^\top v=0$,
$f''(y)v=t^{-2}v$ and $f''(y^0)v=v$. So $S^{-1}v=Sv$ and $H\,(Sv)=S^{-1}f''(y)v=t^{-2}Sv$: the matrix $H$
has the eigenvalue $t^{-2}$, and by \eqref{eq:B}
\[
\lambda_{\min}\big(B(a)\big)\le\frac4{2+t^2+t^{-2}}=\frac{4t^2}{(1+t^2)^2} .
\]

\emph{The norm of $a$.} As $t\to0$, $t\,Sy\to0$ and
$t\,\nabla f(y)=-(1,1,t)-\frac{\mathsf pt}{2t+1}\one\to-\mathsf w$ with $\mathsf w=(1,1,0)$. So
$t^2\norm a^2\to\mathsf w^\top f''(y^0)^{-1}\mathsf w$. With
$f''(y^0)=\diag(1,1,\mathsf d^{-2})+\mathsf p(2+\mathsf d)^{-2}\one\one^\top$ and the formula for the
inverse of a rank-one change,
\[
\mathsf w^\top f''(y^0)^{-1}\mathsf w
=2-\frac{\mathsf p(2+\mathsf d)^{-2}\cdot4}{1+\mathsf p(2+\mathsf d)^{-2}(2+\mathsf d^2)}
=2-\frac{4\mathsf p}{(2+\mathsf d)^2+\mathsf p(2+\mathsf d^2)} .
\]
So $\lambda_{\min}(B(a))(1+\norm a)^2$ has a limit superior of at most four times this number as
$t\to0$, which is \eqref{eq:order}. For $\mathsf d\to0$ the number tends to
$2-4\mathsf p/(4+2\mathsf p)=4/(\mathsf p+2)$.

\emph{The constant.} Let $C$ be orthogonal, fix $a$, and let $h=a-CF(a)$, so that $a$ is a root of
$G$. As in the proof of \autoref{prop:triangle}, \eqref{eq:star} for $z=a+t'v'$ and $t'\to0$ gives
$2c_0\le\lambda_{\min}(B(a))(1+\norm a)^2$. Take the infimum over $a$ and let $\mathsf d\to0$, with
$\mathsf p=\mu_{\max}-3$.
\end{proof}

\begin{proof}[Proof of \autoref{lem:prox}]
(a) The function $g$ is convex, so it is bounded below by an affine function, and
$g(v)+\frac12\norm{v-a}^2$ tends to infinity as $\norm v\to\infty$. It also tends to infinity at the
boundary of $\cD_g$. So its sublevel sets are compact subsets of $\cD_g$, a minimizer exists, and it is
unique because the function is strictly convex. The minimizer is the point where the gradient
$\nabla g(v)+v-a$ vanishes. So $\xi\mapsto\xi+\nabla g(\xi)$ is a bijection from $\cD_g$ onto $\R^{n_0}$ with
inverse $\prox_g$. Its derivative $I+g''(\xi)$ is invertible, so the inverse is of class $C^1$ by the
inverse function theorem.

(b) Because $F(a)-F(a')=2(\xi-\xi')-(a-a')$,
\[
\norm{a-a'}^2-\norm{F(a)-F(a')}^2=4\,\ip{\xi-\xi'}{(a-a')-(\xi-\xi')}
=4\,\ip{\xi-\xi'}{\nabla g(\xi)-\nabla g(\xi')},
\]
where the last step uses $a-\xi=\nabla g(\xi)$ and $a'-\xi'=\nabla g(\xi')$. The right side is positive
for $\xi\ne\xi'$ because $g$ is strictly convex, and $\xi=\xi'$ implies $a=a'$ by (a).

(c) Differentiating $\xi+\nabla g(\xi)=a$ gives $\prox_g'(a)=(I+H)^{-1}$, so
$F'(a)=2(I+H)^{-1}-I=(I-H)(I+H)^{-1}$. This is a function of the symmetric matrix $H$, so it is
symmetric, and $I-F'(a)^2=\big((I+H)^2-(I-H)^2\big)(I+H)^{-2}=4H(I+H)^{-2}$.
\end{proof}

\begin{proof}[Proof of \autoref{lem:frame}]
(a) A linear change of variables keeps self-concordance and homogeneity, and
$g''(e)=S^{-\top}\Phi''(x)S^{-1}=I$. By \autoref{lem:rays}(c), $\norm{e_i}^2=\mu_i$.

(b) $\nabla g(e)=S^{-\top}\nabla\Phi(x)$ and $\nabla g(e)=-e$, so
$\tilde\sigma-e=S^{-\top}(\frac1\tau s+\nabla\Phi(x))$, and
$\norm{S^{-\top}v'}^2=v'^\top\Phi''(x)^{-1}v'$ for every $v'$.

(c) For $v\in S\cK$, \autoref{lem:rays}(c) gives $\norm v\le\sum_i\norm{v_i}\le\ip ev$, so
$\ip{\tilde\sigma}v\ge\ip ev-\beta\norm v\ge(1-\beta)\ip ev$. Thus $\tilde\sigma$ is positive on
$S\cK\setminus\{0\}$, which says that $s=\tau S^\top\tilde\sigma$ is positive on $\cK\setminus\{0\}$.
Finally $\ip xs=\ip{S^{-1}e}{\tau S^\top\tilde\sigma}=\tau\ip e{\tilde\sigma}$ and
$\ip e{\tilde\sigma}\le\norm e^2+\beta\norm e$.
\end{proof}

\begin{proof}[Proof of \autoref{lem:root}]
The pair $(e,2\tilde\sigma)$ is the image of $(x,s)$ under \eqref{eq:frame} with $\tau'=\tau/2$, so it
satisfies the linear conditions. Let $\xi=Sx'$ and $\sigma=\frac2\tau S^{-\top}s'$, so that $a=\xi-\sigma$
and $\sigma=-\nabla g(\xi)$. By \eqref{eq:affine}, with $P$ and $Q$ from \eqref{eq:PQ}, $\xi-e$ lies in the range of $Q$ and
$\sigma-2\tilde\sigma$ in the range of $P$. These are orthogonal, so
\[
0=\ip{\xi-e}{\sigma-2\tilde\sigma}=\ip\xi\sigma-2\,\ip\xi{\tilde\sigma}-\ip e\sigma+2\,\ip e{\tilde\sigma}.
\]
Here $\ip\xi\sigma=\sum_i\ip{\xi_i}{\sigma_i}=N$ by \autoref{lem:hom}, and
$\ip e{\tilde\sigma}\le N+\beta\sqrt N$ by \autoref{lem:frame}. Thus
\[
\ip\xi{\tilde\sigma}+\tfrac12\ip e\sigma=\tfrac12N+\ip e{\tilde\sigma}\le\tfrac32N+\beta\sqrt N .
\]
The block $\xi_i$ lies in
$S_i\cK_i$, so $\ip\xi{\tilde\sigma}\ge(1-\beta)\sum_i\norm{\xi_i}$ by \autoref{lem:frame}(c). The block
$\sigma_i=-\nabla g_i(\xi_i)$ lies in the dual cone of $S_i\cK_i$ by \autoref{lem:rays}(a), so
$\ip{e_i}{\sigma_i}\ge\norm{\sigma_i}$ by \autoref{lem:rays}(c). Therefore
\[
\sum_i\norm{a_i}\le\sum_i\big(\norm{\xi_i}+\norm{\sigma_i}\big)
\le\frac{\frac32N+\beta\sqrt N}{\min\{1-\beta,\frac12\}}=3N+2\beta\sqrt N .\qedhere
\]
\end{proof}

\section{The solver: verifications}\label{app:solver}

This appendix proves the lemmas of Sections~\ref{sec:solver} and~\ref{sec:impl}. It ends with the exact skipping of
iterations and with a smaller choice of the constants.

\begin{proof}[Proof of \autoref{lem:inv}]
The initial state is clean, because $m\le M\le DM$. Suppose the state at the start of an iteration is
clean.

(a) A nonempty bucket of level $\rad$ has $\rad\le DM$ by \eqref{eq:Bk}. There are at most
$1+\lfloor\log_2(DM)\rfloor\le J$ such levels, and they sum to less than $2DM$. So
$\sum_i\rad_i^2=\sum_\rad\rad\cdot\rad|\{i:\rad_i=\rad\}|\le DM\sum_\rad\rad\le2D^2M^2$,
$\sum_i\rad_i\le DM\cdot J$, and the number of blocks with $\rad_i\ge\rad$ is at most
$\sum_{\rad'\ge\rad}DM/\rad'\le2DM/\rad$.

(b) By \eqref{eq:R} and (a), $\norm z^2\le\sum_i\rad_i^2\le2D^2M^2$, and
$\norm a\le\sum_i\norm{a_i}\le M$. Because $G(a)=0$, $\norm C\le1$ and $F$ is nonexpansive,
$\norm{G(z)}=\norm{(z-a)-C(F(z)-F(a))}\le2\norm{z-a}$. Finally $r-G(z)=C(F(z)-\hw)$.

(c) By (b) and $\zeta\le1\le M$, $\norm r\le2(\sqrt2D+1)M+1\le(2\sqrt2D+3)M$, so
$4\norm r^2\le(32D^2+68D+36)M^2$. With (a) and $\gamma m\le M^2$ the sum is at most
$(34D^2+68D+37)M^2\le\Lambda$.

\emph{The moves.} In line~4 the displacement has norm $\rad_i^2\norm{r_i}/(8W_i)\le\rad_i/16$, because
$W_i\ge2\rad_i\norm{r_i}$. So the new $z_i$ has norm at most $\frac{17}{16}\rad_i\le2DM$, and one doubling
restores \eqref{eq:R}. Line~5 keeps \eqref{eq:R} by the definition of eligibility. In the cleanup, the
level $1$ is never violating because $m\le DM$, so every halved radius stays at least $1$, and halving
$z_i$ together with $\rad_i$ keeps \eqref{eq:R}. When the largest violating level $\rad$ has been
processed, its bucket is empty and the buckets of larger levels have not changed. So the largest
violating level decreases strictly from round to round. A violating level is a power of two between $2$ and $2DM$,
so there are at most $J$ rounds, and the state after the loop is clean.

\emph{Counting.} The integer $\sum_i\log_2\rad_i$ is $0$ at the start and never negative. It increases
by at most $1$ per iteration, in line~4, and it decreases by $1$ with every cleanup change.
\end{proof}

\begin{proof}[Proof of \autoref{lem:compare}]
Use the notation \eqref{eq:units}; then $\norm{\bar z}\le1$.

\emph{Case $q\le4$.} Here $\Pi_i=\norm{z_i-a_i}^2/(2\rad^2)$, which gives the left inequality. For the
right one, $(1+\norm{z_i})(1+\norm{a_i})\le(1+\rad)(1+4\rad)\le10\rad^2$.

\emph{Case $q>4$.} By \eqref{eq:pot2}, $|\ip{\bar z}{\bar a}|\le q$ and $\eta(q)=4q-8$,
\[
q\le3q-8\le\Pi_i\le\tfrac12+q+4q-8=5q-\tfrac{15}2 .
\]
Also $q-1\le\norm{\bar z-\bar a}\le q+1$. So the left side of \eqref{eq:compare} is at most
$(q+1)^2/(2q)\le q\le\Pi_i$. For the right side, $(1+\norm{z_i})(1+\norm{a_i})\le2\rad\cdot\frac54q\rad$,
because $1\le\rad$ and $1\le\frac14q\rad$. So the right side is at least $8(q-1)^2/q$, and
\[
\frac{8(q-1)^2}q-\Big(5q-\frac{15}2\Big)=3q-\frac{17}2+\frac8q>0 ,
\]
because the polynomial $3q^2-\frac{17}2q+8$ has a negative discriminant.

\emph{Consequences.} Summing \eqref{eq:compare} over the blocks of a clean state gives
$0\le\Pi_\Sigma\le20\,\cW(z,a)$. By the left inequality,
$\norm{z_i-a_i}^2\le2\rad_i^2\max\{2,q\}\,\Pi_i=2\max\{2\rad_i^2,\ \rad_i\norm{a_i}\}\,\Pi_i$, and
$\rad_i\le DM$, $\norm{a_i}\le M$ give the second bound of \eqref{eq:PiW}. At the initial state $z=0$
and $\rad_i=1$, so $\Pi_i=\eta(\norm{a_i})\le4\norm{a_i}$ and $\Upsilon_i=0$.
\end{proof}

\begin{proof}[Proof of \autoref{lem:double}]
Use \eqref{eq:units} for the level $\rad$, so that $1<\norm{\bar z}\le\frac{17}{16}$. By \eqref{eq:pot},
\[
\Pi_i(z_i,\rad)-\Pi_i(z_i,2\rad)=\tfrac38\norm{\bar z-\bar a}^2-\tfrac12\pplus{q-4}^2+\tfrac18\pplus{q-8}^2 .
\]
For $q\le4$ this is $\frac38\norm{\bar z-\bar a}^2\ge0$. For $q\ge4$ we have
$\norm{\bar z-\bar a}\ge q-\frac{17}{16}>0$, so the difference is at least
\[
\tfrac38\big(q-\tfrac{17}{16}\big)^2-\tfrac12(q-4)^2+\tfrac18\pplus{q-8}^2 .
\]
On $[4,8]$ this function of $q$ is concave, with the values $\frac{6627}{2048}$ at $q=4$ and
$\frac{20579}{2048}$ at $q=8$, so it is positive. For $q\ge8$ the quadratic terms cancel, and the
function is affine with slope $\frac{77}{64}>0$. So $\Pi_i$ does not increase. The term $\Upsilon_i$
increases by at most $\frac1{64}$, and it increases only if $2\rad>8\norm{a_i}$, that is, $q<\frac14$.
In that case $\Pi_i$ decreases by at least $\frac38(1-\frac14)^2=\frac{27}{128}>\frac1{64}$.
\end{proof}

\begin{proof}[Proof of \autoref{lem:halve}]
In \eqref{eq:pot} the numerator of $\Pi_i(z_i,\rad/2)$ is at most that of $\Pi_i(z_i,\rad)$, because
$\pplus{\norm{a_i}-2\rad}\ge\pplus{\norm{a_i}-4\rad}$, and the denominator is smaller by the factor $4$.
For the second claim, $\Upsilon_i(\rad)=\frac1{64}\pplus t$ and $\Upsilon_i(\rad/2)=\frac1{64}\pplus{t-1}$
with $t=\log_2(\rad/\max\{1,8\norm{a_i}\})$, and $\pplus t-\pplus{t-1}=\min\{1,\pplus t\}$.

For \eqref{eq:stale}, note that $\Upsilon_i(\rad_i)\le\frac1{64}\log_2(DM)\le\frac{J-1}{64}$ at a clean
state. For an eligible block this gives $\Upsilon_i\le J\min\{\frac1{64},\Upsilon_i\}$. Let block $i$ be
not eligible and $\Upsilon_i>0$. Then $\rad_i>\max\{1,8\norm{a_i}\}$, so $\rad_i\ge2$ and $q<\frac18$,
and because the block is not eligible, $\norm{\bar z}>\frac14$. So
$\Pi_i=\frac12\norm{\bar z-\bar a}^2\ge\frac12(\frac14-\frac18)^2=\frac1{128}$, and
$\Upsilon_i\le\frac J{64}\le2J\,\Pi_i$. Summing over the blocks,
$\cV\le\Pi_\Sigma+J\Upsilon^{\downarrow}+2J\Pi_\Sigma\le3J(\Pi_\Sigma+\Upsilon^{\downarrow})$.
\end{proof}

\begin{proof}[Proof of \autoref{lem:cleanup}]
$\rad\ge2$ because $m\le DM$. Fix $i\in\mathcal I$ and use \eqref{eq:units} for the level $\rad$. Halving $z_i$
and $\rad$ keeps $\bar z$ and doubles $\bar a$ and $q$. By \eqref{eq:pot2} the change of $\Pi_i$ is
\[
-\ip{\bar z}{\bar a}+\eta(2q)-\eta(q)\ \le\ q+4q=5q ,
\]
because $\norm{\bar z}\le1$ and $\eta$ is $4$-Lipschitz. The term $\Upsilon_i$ does not increase. If
$q\le\frac1{16}$ it decreases by exactly $\frac1{64}$: then $8\norm{a_i}\le\frac\rad2$, and $1\le\frac\rad2$, so
$\max\{1,8\norm{a_i}\}\le\frac\rad2$ and the logarithm in \eqref{eq:pot} is at least $1$ before the halving. Now sum over the bucket. Because $\rad|\mathcal I|>DM$ and $\sum_i\norm{a_i}\le M$,
\[
\sum_{i\in\mathcal I}q_i\le\frac M\rad<\frac{|\mathcal I|}D ,
\]
and so fewer than $16|\mathcal I|/D$ members have $q_i>\frac1{16}$. The total change is less than
\[
\Big(\frac5D-\frac1{64}\Big(1-\frac{16}D\Big)\Big)|\mathcal I|=-\frac{235}{16384}\,|\mathcal I|\le-\frac{|\mathcal I|}{128}.\qedhere
\]
\end{proof}

\paragraph{Two supermartingales.} Two statements replace the supermartingale property of the potential
when the evaluations are inexact (\autoref{rem:inexact}), and both follow from \eqref{eq:drift}. The
sequence $(1-\lambda)^{-k}(\cV_k-b_0/\lambda)$ is a supermartingale. And the nonnegative sequence
$\cV_k+(T-k)\,b_0+\sum_{j<k}\big(\lambda\cV_j+\norm{r_j}^2/(64\Lambda)+U_j/128\big)$, $k\le T$, is a
supermartingale.

\begin{proof}[Proof of \autoref{prop:horizon}]
Let $\mathsf t=M/\cV_*$; then $\mathsf t\ge2048$. First, $b_0\le\lambda\cV_*/2$ by the choice of $\zeta$:
this inequality reads $\zeta\le4\Lambda\lambda\cV_*/(3(D+1)M)=4\gamma\cV_*/(9J(D+1)M)$. Second,
$T\ge\lambda^{-1}\log_2(8\mathsf t)\ge\lambda^{-1}\log(8\mathsf t)$. Third,
$T\le\lambda^{-1}(\log_2(8\mathsf t)+1)+1\le\lambda^{-1}(\log_2(8\mathsf t)+2)\le2\mathsf t/\lambda$,
because $\lambda\le1$ and $\log_2(8\mathsf t)+2\le2\mathsf t$ for $\mathsf t\ge8$. So
$b_0\le\lambda\cV_*/2\le M/T$.

(a) Taking expectations in \eqref{eq:drift} and dropping two negative terms gives
$\E\cV_{k+1}\le(1-\lambda)\E\cV_k+b_0$. With $\cV_0\le4M$ from \autoref{lem:compare},
\[
\E\cV_T\le4M(1-\lambda)^T+\frac{b_0}\lambda\le4Me^{-\lambda T}+\frac{\cV_*}2\le\cV_* .
\]

(b) Sum \eqref{eq:drift} over $k<T$ and use $\cV_k\ge0$:
$\E\sum_{k<T}(U_k/128+\norm{r_k}^2/(64\Lambda))\le\cV_0+Tb_0\le5M$.

(c) By \autoref{lem:inv}(b) and \eqref{eq:PiW},
$\norm{G(z_T)}^2\le4\norm{z_T-a}^2\le16D^2M^2\,\cV_T$. By Markov's inequality and (a),
\[
\Pr\big[\norm{G(z_T)}>\varepsilon/4\big]\le\frac{16\cdot16D^2M^2\,\cV_*}{\varepsilon^2}=\frac18 .
\]
If $\norm{G(z_T)}\le\varepsilon/4$ then $\norm{r_T}\le\varepsilon/4+\zeta\le\varepsilon/2$.

(d) $\norm{G(z)}\le\norm r+\zeta$ and $\zeta\le\varepsilon/4$; the last claim is \autoref{lem:inv}(a).

(e) $\lambda^{-1}=3\Lambda J/\gamma=576000\,(D+1)^2M^2J/c_0$, $J=O(\log(2n))$, and
$\log_2(8M/\cV_*)=O(\log(2n))$ because $M=O(n)$ and $\log(1/\varepsilon)=O(\log(2n))$. The bound on
$1/\zeta$ follows from its definition.
\end{proof}

\begin{proof}[Proof of \autoref{lem:rows}]
(a) By \eqref{eq:cache} the returned vector is $z_i-h_i-\sum_jC_{ij}\hw_j=r_i$. (b) The value $\hw_i$
appears in $\cache_j$ exactly for the $j$ with $\rad_j>\rad_i$. (c) After the change, the blocks with a
radius smaller than that of $i$ are the old ones and the other blocks of level $\rad$; and $i$ is no
longer smaller than the blocks of level $2\rad$, while its relation to all other blocks is unchanged.
(d) is the reverse of (c). At the initial state no block has a smaller radius than another.
\end{proof}

\begin{proof}[Proof of \autoref{lem:cost}]
By \autoref{lem:rows} the first three operations touch only blocks with $\rad_j\ge\rad_i$, and a raise
touches the levels $\rad_i$ and $2\rad_i$. By \autoref{lem:inv}(a) at most $2DM/\rad_i$ blocks have
radius at least $\rad_i$. The second statement uses only that there are $m$ blocks. A cleanup round is
processed serially from a saved list of the members of the bucket: for each member, the new value of
$\hw_i$ for $z_i/2$ by (b), then (d).
\end{proof}

\begin{proof}[Proof of \autoref{lem:sampler}(a)]
Fix a node $\cN$ and write $r_\cN=(r_j)_{j\in\cN}$. For one sign vector,
$\E\ip\varsigma{r_\cN}^2=E_\cN$ and
$\E\ip\varsigma{r_\cN}^4=3E_\cN^2-2\sum_{j\in\cN}r_j^4$, so the variance of the square is at most
$2E_\cN^2$. The average over a group has variance at most $2E_\cN^2/V_{\mathrm a}$. By Chebyshev's
inequality it deviates from $E_\cN$ by more than $E_\cN/(100Y)$ with probability at most
$2\cdot(100Y)^2/V_{\mathrm a}=\frac18$. (If $E_\cN=0$ every square is $0$.) The median violates
\eqref{eq:accurate} only if at least half of the groups deviate, which has probability at most
$2^{V_{\mathrm g}}(\frac18)^{V_{\mathrm g}/2}=2^{-V_{\mathrm g}/2}$. A union bound over fewer than $2n$
nodes and the choice of $V_{\mathrm g}$ give the claim.
\end{proof}

\begin{proof}[Proof of \autoref{lem:sampler}(b) and (c)]
(b) By \eqref{eq:accurate} at the root and \autoref{lem:inv}(c),
$\varSigma+\gamma m+2\widehat E\le\varSigma+\gamma m+4E\le\Lambda$, so line~1 does not abort, and
lines~3 and~4 return a step on block $i$ with probability $\rad_i^2/\Lambda$ and a trial on block $i$
with probability $\gamma/\Lambda$. The walk starts with probability $2\widehat E/\Lambda$. If $E=0$
then $\widehat E=0$ and there is no walk. Let $E>0$. A node with positive energy has a child with
positive energy, and by \eqref{eq:accurate} a node has a positive estimate exactly if it has positive
energy. So the walk is defined, it stays in nodes of positive energy, and it ends in a leaf $\{j\}$ with
$r_j\ne0$. The energies of the two children of a node add up to the energy of the node. So the
probability $\pi_j$ that the walk ends in $\{j\}$, which is the value of $\pi$ in line~10, satisfies
\[
\pi_j\ \ge\ \Big(\frac{1-\frac1{100Y}}{1+\frac1{100Y}}\Big)^{Y}\frac{r_j^2}E\ \ge\ e^{-0.03}\,\frac{r_j^2}E ,
\]
because the ratios of the energies telescope along the path and
$\log\frac{1+t}{1-t}\le3t$ for $0\le t\le\frac12$. So
$2\widehat E\pi_j\ge2\cdot0.99\,e^{-0.03}r_j^2\ge r_j^2$: line~10 does not abort, and the probability in
line~11 is at most $1$. The probability that the walk starts, ends in $\{j\}$ and is accepted is
\[
\frac{2\widehat E}\Lambda\cdot\pi_j\cdot\frac{r_j^2}{2\widehat E\pi_j}=\frac{r_j^2}\Lambda .
\]
Summing over the coordinates of block $i$ gives $\norm{r_i}^2/\Lambda$, and together with line~3 the
probability of a step on block $i$ is $W_i/\Lambda$.

(c) Line~1 reads the stored root estimate. The choice of a block and a walk make at most one comparison per level
of a tree. A walk visits at most $Y$ inner nodes and computes two estimates at each, in $O(Vn)$ operations per
estimate; the exact value of $r_j$ takes $O(n)$ operations. The walk starts with probability
$2\widehat E/\Lambda\le2.02\,E/\Lambda\le3E/\Lambda$.
\end{proof}

\begin{remark}[Skipping the iterations that do nothing]\label{rem:skip}
There are two different savings: iterations that do nothing need not be carried out one by one, and an attempt can
end before the horizon. Most iterations end in line~5 of Algorithm~2 with ``nothing'', and they can be skipped without
a change of the law of the attempt. Suppose that line~1 passes at a state, put
$\mathsf p=(\varSigma+\gamma m+2\widehat E)/\Lambda\in(0,1]$, and let $\mathsf k$ iterations remain. While
line~5 returns ``nothing'', neither the state nor an estimate changes, so the outcomes of these iterations
are independent and each has the probability $1-\mathsf p$. So the index $\mathsf j$ of the first iteration
with another outcome is geometric, $\Pr[\mathsf j>j]=(1-\mathsf p)^j$. Draw $\min\{\mathsf j,\mathsf k+1\}$. If it
is $\mathsf k+1$, go to the test of line~9 of Algorithm~1. Otherwise count $\mathsf j$ iterations, and draw the
outcome of the last one from lines~3, 4 and 6 to~11, with probabilities proportional to $\varSigma$,
$\gamma m$ and $2\widehat E$. Given the state and the sign vectors this is the conditional law of the
original iterations, also at states that are not accurate, and it includes the aborts. The number
$\min\{\mathsf j,\mathsf k+1\}$ is found by binary search for one random number among the thresholds
$1-(1-\mathsf p)^j$, $j\le\mathsf k$. Repeated squaring computes a threshold in $O(\log(2T))$ operations,
and after $\mathsf b$ digits the dyadic interval of the random number contains a threshold with probability
at most $\mathsf k2^{-\mathsf b}$, so $O(\log(2T))$ random bits suffice in expectation.

The second saving lowers the number of iterations of the chain. At the first state with $\widehat E\le\varepsilon^2/5$, compute the cached
residual, make the test of line~9, and end the attempt. If the state is accurate,
$\norm r^2\le\widehat E/(1-\frac1{100Y})<\varepsilon^2/4$, and the test succeeds. So if all states of the
shadow chain are accurate, the changed attempt succeeds whenever the original one does; this is all that
the proof of \autoref{thm:solver} uses for the probability of success. The output is still certified, and the
extra work is one product of $C$ with a vector.
\end{remark}

\paragraph{Smaller constants.} The proofs of this appendix and of \autoref{sec:solver} also hold for the
following choice: $D=64$, the factor $\frac18$ in place of $\frac1{64}$ in the definition of $\Upsilon_i$ and
in \autoref{lem:halve}, $\Lambda=35(D+1)^2M^2$, $\gamma=c_0/640$, $\lambda=\gamma/(17\Lambda J)$ and
$\zeta=\min\{\varepsilon/4,\ 4\Lambda\lambda\cV_*/(3(D+1)M)\}$. The places where the constants enter are these.
In \autoref{lem:inv}(c), $34D^2+68D+37\le35(D+1)^2$. In \autoref{lem:double}, the rise $\frac18$ of $\Upsilon_i$ is
less than $\frac{27}{128}$. In \autoref{lem:halve}, $\Upsilon_i\le\frac J8\le16J\,\Pi_i$ for a stale block that is not
eligible, so $\cV\le17J(\Pi_\Sigma+\Upsilon^\downarrow)$. The total probability of the steps and trials is at most
$(10D^2+17D+10)M^2/\Lambda\le\frac27$. In \autoref{lem:cleanup}, the change per member is at
most $\frac5D-\frac18(1-\frac{16}D)=-\frac1{64}$. In \autoref{prop:drift}, $c_0/160-3\gamma=\gamma$. For the example
of \autoref{tab:stage} the horizon becomes $6.0\cdot10^{19}$.

\section{The stages: verifications}\label{app:path}

This appendix proves the lemmas of \autoref{sec:path}.

\begin{proof}[Proof of \autoref{lem:exist}]
By the first part of the proof of \autoref{lem:init} below, the lifted problem has a feasible point in the interior of $\hK$. On the
feasible points in the interior of $\hK$ we have $\theta_i=1$, so by \autoref{lem:homog} the function
$\hc^\top\hx+\tau\hPhi(\hx)$ equals
\[
\chi\,c^\top u+\kappa+\tau\Big(7\sum_i\phi_i(u_i)-\log\kappa\Big),\qquad u_i\in\interior K_i,\ \kappa>0 .
\]
Here $c^\top u$ is bounded, the $\phi_i$ are bounded below and tend to infinity at the boundary of
$K_i$, and $\kappa-\tau\log\kappa$ tends to infinity for $\kappa\to0$ and for $\kappa\to\infty$. So the
sublevel sets are compact, and a minimizer $\hx$ exists. It is unique because $\hPhi''\succ0$. At the
minimizer the gradient $\hc+\tau\nabla\hPhi(\hx)$ is orthogonal to $\ker\hA$, so
$s=-\tau\nabla\hPhi(\hx)$ lies in $\hc-\im\hA^\top$, and $(\hx,s)$ is a $\tau$-central pair. Conversely
the first half of a $\tau$-central pair is this minimizer, by convexity.
\end{proof}

\begin{proof}[Proof of \autoref{lem:init}]
\emph{Linear conditions.} $\hx^0$ is an interior point of $\hK$, and
$Ax^0+(b-Ax^0)\cdot1=b$. A vector of $\im\hA^\top$ has an arbitrary vector $y'\in\R^m$ in the heights
when the multipliers of the first $d$ rows are $0$, and then it vanishes in all other coordinates. With
$y'_i=\chi\ip{c_i}{x_i^0}-\mu_i$ this gives $s^0\in\hc-\im\hA^\top$.

\emph{Centrality.} Consider a direction $\dot{\hx}=((\dot u_i,\dot\theta_i)_i,\dot\kappa)$ and put
$\upsilon_i=\dot u_i-\dot\theta_i\,x_i^0$. By \eqref{eq:homgrad} at $(x_i^0,1)$,
$\ip{\nabla\Phi_i}{(\dot u_i,\dot\theta_i)}=7\ip{\nabla\phi_i(x_i^0)}{\upsilon_i}-\mu_i\dot\theta_i$. The
terms $\mu_i\dot\theta_i$ and the terms of $\kappa$ cancel, so
\[
\ip{s^0+\nabla\hPhi(\hx^0)}{\dot{\hx}}=\chi\,\ip c\upsilon+7\sum_i\ip{\nabla\phi_i(x_i^0)}{\upsilon_i} .
\]
Let $\norm{\dot{\hx}}_{\hx^0}<1$. By \eqref{eq:homhess},
$\frac72\sum_i\norm{\upsilon_i}_{x_i^0}^2\le\norm{\dot{\hx}}_{\hx^0}^2<1$. So
$\sum_i\norm{\upsilon_i}_{x_i^0}^2<\frac27<1$, and $x^0+\upsilon$ and $x^0-\upsilon$ lie in $K$ by
\autoref{lem:local}(b) for $\phi=\sum_i\phi_i$. Both have norm at most $R$, so $\norm\upsilon\le R$ and
$|\chi\ip c\upsilon|\le\chi LR=\frac\delta{10}$. By the Cauchy--Schwarz inequality the second term is at
most
\[
7\sum_i\dec_{\phi_i}(x_i^0)\,\norm{\upsilon_i}_{x_i^0}\le7\,\sqrt{\tfrac27}\,
\Big(\sum_i\dec_{\phi_i}(x_i^0)^2\Big)^{1/2}
=\sqrt{14}\,\Big(\sum_i\dec_{\phi_i}(x_i^0)^2\Big)^{1/2} .
\]
The supremum over these directions is the dual local norm. With $\delta\le\frac12$ and \eqref{eq:refined}
it is at most $0.05+0.0375$.
\end{proof}

\begin{proof}[Proof of \autoref{lem:proxeval}]
Each $g_t$ is self-concordant on the interior of the cone, because a convex quadratic function is added.
Its Hessian is $g''+tI$, and the minimizer of $g_1$ is $\prox_g(z)$ (\autoref{lem:prox}). We show that
$\dec_{g_t}(\xi)\le\frac1{100}$ holds after step~1 and after every round of step~2.

\emph{Start.} By \autoref{lem:hom} and \autoref{lem:rays}(c), $\nabla g(e/\sqrt{t_0})=-\sqrt{t_0}\,e$ and
$g''(e/\sqrt{t_0})=t_0I$. So $\nabla g_{t_0}(\xi)=-\sqrt{t_0}\,e+t_0(e/\sqrt{t_0}-z)=-t_0z$ and
$g_{t_0}''(\xi)=2t_0I$, and the decrement is $\sqrt{t_0/2}\,\norm z\le\frac1{100}$.

\emph{One round.} Let $\dec_{g_t}(\xi)\le\frac1{100}$, and let $t^+\le(1+\frac1{100(1+\sqrt\mu)})t$ be
the new parameter. Then $\nabla g_{t^+}(\xi)=\nabla g_t(\xi)+(t^+-t)(\xi-z)$, and
$t(\xi-z)=\nabla g_t(\xi)-\nabla g(\xi)$. The dual local norm of $g_t$ at $\xi$ is at most that of $g$,
because $g_t''\succeq g''$, and the dual local norm of $\nabla g(\xi)$ for $g$ is $\sqrt\mu$
(\autoref{lem:hom}). So the dual local norm of $t(\xi-z)$ for $g_t$ is at most $\frac1{100}+\sqrt\mu$.
The dual local norm of $g_{t^+}$ is at most that of $g_t$. Therefore
\[
\dec_{g_{t^+}}(\xi)\le\frac1{100}+\frac{\frac1{100}+\sqrt\mu}{100\,(1+\sqrt\mu)}\le\frac1{50}.
\]
By \autoref{lem:newton} the Newton step for $g_{t^+}$ leads to an interior point with decrement at most
$(\frac1{50})^2/(\frac{49}{50})^2<\frac1{100}$.

\emph{Count and accuracy.} Step~2 has at most
$1+\log(1/t_0)/\log(1+\frac1{100(1+\sqrt\mu)})=O((1+\sqrt\mu)\log(100(1+\norm z)))$ rounds. In step~3
the decrement $\dec_{g_1}$ starts at most at $\frac1{100}$, and by \autoref{lem:newton} a Newton step
maps a decrement of at most $\frac1{100}$ to at most $1.03$ times its square. So after $j$ steps the
decrement is at most $0.0103^{2^j}$, and $O(\log\log(4/\zeta'))$ steps suffice. Because $g_1''\succeq I$,
\autoref{lem:newton} gives $\norm{\xi-\prox_g(z)}\le\frac{\zeta'/3}{1-\zeta'/3}\le\frac{\zeta'}2$ at the
end, so $2\xi-z$ is within $\zeta'$ of $F(z)$.
\end{proof}

\begin{proof}[Proof of \autoref{lem:stage}]
\emph{Setting up the equation.} Compute a frame $S$ that is normalized at $\hx$, by Cholesky
factorizations of the $m+1$ blocks of $\hPhi''(\hx)$; this takes one oracle call and $O(1)$ operations
per block. Let $e=S\hx$, $g=\hPhi\circ S^{-1}$ and $\tilde\sigma=\frac1\tau S^{-\top}s$. Form
$\hA S^{-1}$, the matrices $P$, $Q$, $C$ of \eqref{eq:PQ} with $\hA$ in the place of $A$, and
$h=2Pe-4Q\tilde\sigma$. This takes the inverse of the Gram matrix $\hA S^{-1}S^{-\top}\hA^\top$, which is
positive definite because $\hA$ has full row rank, $O(1)$ products, and $O(n^2)$ further operations. The
row $\theta_i=1$ of $\hA$ involves only block $i$ and $S$ is block-diagonal, so the $m\times m$ block of
these rows in the Gram matrix is diagonal. Eliminate it first; what remains to be inverted is its Schur
complement, which is positive definite of order $d$. By
\autoref{thm:fp} and \autoref{lem:root}, with the pair $(\xi^0,\sigma^0)=(e,2\tilde\sigma)$, the equation
$a=CF(a)+h$ describes the $\frac\tau2$-central pair, which exists by \autoref{lem:exist}.

\emph{The hypotheses of \autoref{thm:solver}.} The theorem is applied with $n+m+1$, $m+1$ and
$n_{\max}+1$ in the places of $n$, $m$ and $n_{\max}$. The matrix $C$ is orthogonal, and every $F_i$ is nonexpansive (\autoref{lem:prox}). By
\autoref{lem:frame}(a) every $g_i$ is a self-concordant, logarithmically homogeneous barrier of degree
at most $\mu_{\max}$ with $g_i''(e_i)=I$; the block of $\kappa$ has $S=1/\kappa$ and $g=-\log$ up to a constant. So (a)
holds with $M=4N$ by \autoref{lem:root}, and $m+1\le M=O(n)$. Hypothesis~(b) holds with $c_0=1/(2\mu_{\max})$ by \autoref{prop:star}. Hypothesis~(c)
holds by \autoref{lem:proxeval}: an evaluation with $\norm{z_i}\le2DM$ and an error that is an inverse
polynomial in $n$ takes $O(\log n)$ Newton steps in bounded dimension.

\emph{The call.} With \eqref{eq:Omega}, $\log(1/\varepsilon)=O(\log n)$. \autoref{thm:solver} returns $z$ and $\hw$ with
$\norm{\hw-F(z)}\le\varepsilon/4$, $\norm{z-C\hw-h}\le\varepsilon/2$ and $\norm{z_i}\le DM$ for all
blocks, in $\Otil(n^2)$ expected time.

\emph{The new pair.} Put
\[
\bar\xi=\tfrac12\big(\hw+C\hw+h\big),\qquad\bar\sigma=\tfrac12\big(\hw-C\hw-h\big),\qquad
\hx^+=S^{-1}\bar\xi,\qquad s^+=\tfrac\tau2\,S^\top\bar\sigma .
\]
By \autoref{lem:cayley} with $w=\hw$, the pair $(\bar\xi,\bar\sigma)$ satisfies \eqref{eq:affine}
exactly. So $\hA\hx^+=\hb$ and $s^+\in\hc-\im\hA^\top$.

\emph{Distance to the graph.} Let $\xi_z=\prox_g(z)$ and $\sigma_z=\xi_z-z=-\nabla g(\xi_z)$. By
\eqref{eq:pair}, $\xi_z=\frac12(F(z)+z)$ and $\sigma_z=\frac12(F(z)-z)$, so
\[
\bar\xi-\xi_z=\tfrac12\big(\hw-F(z)\big)-\tfrac12\big(z-C\hw-h\big),\qquad
\bar\sigma-\sigma_z=\tfrac12\big(\hw-F(z)\big)+\tfrac12\big(z-C\hw-h\big).
\]
Both have Euclidean norm at most $\frac12(\frac\varepsilon4+\frac\varepsilon2)=\frac38\varepsilon$. Let
$H_i=g_i''(\xi_{z,i})$. By \autoref{lem:cone} and \autoref{lem:rays}(c),
$\norm{H_i^{1/2}}\le\ip{e_i}{\sigma_{z,i}}\le\sqrt{\mu_i}\,\norm{\sigma_{z,i}}$ and
$\norm{H_i^{-1/2}}\le\sqrt{\mu_i}\,\norm{\xi_{z,i}}$, and
$\norm{\xi_{z,i}}^2+\norm{\sigma_{z,i}}^2=\norm{z_i}^2+2\mu_i\le D^2M^2+2\mu_{\max}$. So both operator norms
are at most $\Omega$ for every block. In the local norms of $g$ at $\xi_z$,
\[
\beta_1:=\norm{\bar\xi-\xi_z}_{\xi_z}\le\tfrac38\varepsilon\,\Omega<\tfrac3{800},\qquad
\beta_2:=\dnorm{\bar\sigma-\sigma_z}{\xi_z}\le\tfrac38\varepsilon\,\Omega<\tfrac3{800}.
\]

\emph{Centrality.} By \autoref{lem:local}(b), $\bar\xi$ is an interior point of the cone $S\hK$, so
$\hx^+$ is an interior point of $\hK$. By \autoref{lem:local}(d) and (e), and because
$\sigma_z=-\nabla g(\xi_z)$,
\[
\dnorm{\bar\sigma+\nabla g(\bar\xi)}{\bar\xi}\le\frac{\dnorm{\bar\sigma-\sigma_z}{\xi_z}+
\dnorm{\nabla g(\bar\xi)-\nabla g(\xi_z)}{\xi_z}}{1-\beta_1}\le\frac{\beta_2+\beta_1/(1-\beta_1)}{1-\beta_1}
<0.0076 .
\]
The left side equals $\dnorm{\frac2\tau s^++\nabla\hPhi(\hx^+)}{\hx^+}$, as in
\autoref{lem:frame}(b). So $(\hx^+,s^+)$ is $0.0076$-central at $\tau/2$. The bounds on $\hw$ and $z$
that this argument uses hold for every output of \autoref{thm:solver}, so the conclusion holds with
certainty.
\end{proof}

\begin{proof}[Proof of \autoref{lem:round}]
Because $(u_i,\theta_i)$ is an interior point of $\hK_i$ and $\theta_i=1$, the point $u_i$ lies in the
interior of $K_i$. Let $x^*$ be an optimal solution of \eqref{eq:model}; it exists because the feasible
set is compact and nonempty. The point $\hx^*$ with $(u_i,\theta_i)=(x_i^*,1)$ and $\kappa=0$ is feasible
for the lifted problem, and $\hc^\top\hx^*=\chi\,\OPT$. By \autoref{lem:frame}(c), $s$ lies in the dual
cone of $\hK$ and $\ip{\hx}s\le\tau(N+\beta\sqrt N)$. Because $\hA(\hx-\hx^*)=0$ and
$\hc-s\in\im\hA^\top$,
\[
\hc^\top\hx-\hc^\top\hx^*=\ip s{\hx-\hx^*}\le\ip s{\hx}\le\frac{\delta^2}{10}.
\]
So $\chi\,c^\top u+\kappa\le\chi\,\OPT+\delta^2/10$. Because $\kappa\ge0$,
$c^\top u\le\OPT+\delta^2/(10\chi)=\OPT+LR\delta$. Because $|c^\top x|\le LR$ on $K$,
$\kappa\le2\chi LR+\frac{\delta^2}{10}=\frac\delta5+\frac{\delta^2}{10}\le\frac\delta4$. The equation $Au-b=-\kappa(b-Ax^0)$ is the first equation of \eqref{eq:lifted}, $\kappa>0$
because $\hx$ is an interior point of $\hK$, and
$\norm{Ax^0}_1\le\sum_{i,j}|A_{ij}||x_j^0|\le R\sum_{i,j}|A_{ij}|$.
\end{proof}

\section{Applications: proofs}\label{app:apps}

\subsection{Atoms and blocks}

\begin{proof}[Proof of \autoref{lem:atoms}]
Let $\cD\subseteq\R^{n_0}$ be open and convex. We call a convex function $\phi\in C^3(\cD)$ a \emph{weak
barrier} with parameter $\nu\ge1$ if it satisfies \eqref{eq:sc} and \eqref{eq:nu} with
$\norm v_x^2=\phi''(x)[v,v]\ge0$ and tends to infinity along every sequence in $\cD$ that converges to a
boundary point of $\cD$. The Hessian may be singular. The conditions \eqref{eq:sc} and \eqref{eq:nu} are
conditions on the restrictions of $\phi$ to lines.

\emph{Sums.} Let $\phi_{\mathsf j}$ be weak barriers with parameters $\nu_{\mathsf j}$ on sets
$\cD_{\mathsf j}$ whose intersection $\cD$ is nonempty, and let $\phi=\sum_{\mathsf j}\phi_{\mathsf j}$. Fix
$x$ and $v$ and let $\mathsf b_{\mathsf j}^2=\phi_{\mathsf j}''(x)[v,v]$. Then
$|\phi'''(x)[v,v,v]|\le2\sum_{\mathsf j}\mathsf b_{\mathsf j}^3\le2\big(\sum_{\mathsf j}\mathsf b_{\mathsf j}^2\big)^{3/2}$
and $|\ip{\nabla\phi(x)}v|\le\sum_{\mathsf j}\sqrt{\nu_{\mathsf j}}\,\mathsf b_{\mathsf j}
\le\big(\sum_{\mathsf j}\nu_{\mathsf j}\big)^{1/2}\big(\sum_{\mathsf j}\mathsf b_{\mathsf j}^2\big)^{1/2}$. Along a
sequence in $\cD$ that converges to a boundary point of $\cD$, at least one $\phi_{\mathsf j}$ tends to
infinity, and the others are bounded below, because a convex function has an affine minorant. So $\phi$
is a weak barrier with parameter $\sum_{\mathsf j}\nu_{\mathsf j}$.

\emph{Bounded domains.} Let $\phi$ be a weak barrier on a bounded set $\cD$, and suppose that
$\phi''(x)[v,v]=0$ for some $v\ne0$. Let $\mathsf b(t)=\phi''(x+tv)[v,v]$ on the open interval of all $t$
with $x+tv\in\cD$. By \eqref{eq:sc}, $|\mathsf b'|\le2\mathsf b^{3/2}$, and on a compact subinterval this
is at most a constant times $\mathsf b$. With $\mathsf b(0)=0$, Gronwall's inequality gives
$\mathsf b=0$ on the interval, and $t\mapsto\phi(x+tv)$ is affine. The interval has a finite endpoint,
which is a boundary point of $\cD$, and there an affine function does not tend to infinity. This is a
contradiction. So $\phi''\succ0$, and $\phi$ is a self-concordant barrier for the closure of $\cD$. It
remains to show that every atom is a weak barrier on the set given by its condition; the affine change of
variables does not matter for statements about lines.

\emph{The first three atoms.} The set of the condition is open and convex, the argument of the logarithm is
positive on it, and it tends to $0$ at the boundary. On a line it is a polynomial $\mathsf p(t)$ of degree at
most $2$ that is positive on an interval. We claim that $\mathsf p$ is constant or has only real zeros. This is
clear if the leading coefficient of a polynomial of degree $2$ is negative, as in the second line. In the third line
$\mathsf p(t)=(\mathsf s+t\dot{\mathsf s})^2-\norm{\mathsf y+t\dot{\mathsf y}}^2$; if the coefficient of $t^2$
is positive, then $\dot{\mathsf s}\ne0$, and $\mathsf p\le0$ at $t=-\mathsf s/\dot{\mathsf s}$, so there is a
real zero. Let $t_1$ and possibly $t_2$ be the zeros and $\mathsf a_{\mathsf j}=1/(t-t_{\mathsf j})$. Then
$(-\log\mathsf p)'=-\sum\mathsf a_{\mathsf j}$, $(-\log\mathsf p)''=\sum\mathsf a_{\mathsf j}^2$ and
$(-\log\mathsf p)'''=-2\sum\mathsf a_{\mathsf j}^3$. This gives \eqref{eq:sc}, and \eqref{eq:nu} with $\nu=2$.
If the leading coefficient is negative, the interval lies between the zeros, so
$\mathsf a_1\mathsf a_2<0$ and $(\mathsf a_1+\mathsf a_2)^2\le\mathsf a_1^2+\mathsf a_2^2$; then $\nu=1$, as for
an affine function.

\emph{The last atom.} The functions $\mathsf h$ are concave on $(0,\infty)$, and
$|\mathsf h'''(\mathsf s)|\le2|\mathsf h''(\mathsf s)|/\mathsf s$: the quotient
$\mathsf s|\mathsf h'''|/|\mathsf h''|$ is $2$, $2-1/\mathsf q$ and $1$ for the three functions. On a line let
$\mathsf g(t)=\mathsf h(\mathsf s(t))-\mathsf t(t)>0$, and put
\[
\mathsf a=\frac{\mathsf g'}{\mathsf g},\qquad\mathsf b^2=-\frac{\mathsf g''}{\mathsf g}
=\frac{|\mathsf h''(\mathsf s)|\,\dot{\mathsf s}^2}{\mathsf g}\ge0,\qquad
\mathsf c=\frac{\dot{\mathsf s}}{\mathsf s} .
\]
Then $|\mathsf g'''|/\mathsf g=|\mathsf h'''(\mathsf s)||\dot{\mathsf s}|^3/\mathsf g\le2\mathsf b^2|\mathsf c|$,
and the derivatives of $\varphi=-\log\mathsf g-\log\mathsf s$ are
\[
\varphi'=-\mathsf a-\mathsf c,\qquad\varphi''=\mathsf a^2+\mathsf b^2+\mathsf c^2,\qquad
\varphi'''=-2\mathsf a^3-3\mathsf a\mathsf b^2-\frac{\mathsf g'''}{\mathsf g}-2\mathsf c^3 .
\]
So $(\varphi')^2\le2\varphi''$, and \eqref{eq:sc} follows from
\begin{equation}\label{eq:threenumbers}
2\mathsf a^3+3\mathsf a\mathsf b^2+2\mathsf b^2\mathsf c+2\mathsf c^3\le
2\,(\mathsf a^2+\mathsf b^2+\mathsf c^2)^{3/2}\qquad\text{for all }\mathsf a,\mathsf b,\mathsf c\ge0 .
\end{equation}
Fix $\mathsf a$ and $\mathsf c$, and let $\mathsf f(t)$ be the right side minus the left side for
$\mathsf b^2=t$. The function $\mathsf f$ is convex in $t\ge0$, and
$\mathsf f(0)=2(\mathsf a^2+\mathsf c^2)^{3/2}-2\mathsf a^3-2\mathsf c^3\ge0$. Its derivative
$3(\mathsf a^2+\mathsf c^2+t)^{1/2}-3\mathsf a-2\mathsf c$ vanishes at
$t_*=\frac19(12\mathsf a\mathsf c-5\mathsf c^2)$. If $t_*\le0$, $\mathsf f$ is increasing on $t\ge0$ and
$\mathsf f\ge\mathsf f(0)\ge0$. If $t_*>0$, then $12\mathsf a>5\mathsf c>0$ and
\[
\mathsf f(t_*)=\tfrac1{27}(3\mathsf a+2\mathsf c)(18\mathsf a^2-12\mathsf a\mathsf c+23\mathsf c^2)
-2\mathsf a^3-2\mathsf c^3=\tfrac1{27}\,\mathsf c^2\,(45\mathsf a-8\mathsf c)>0 .
\]
This proves \eqref{eq:threenumbers}. At a boundary point of the set with $\mathsf s>0$ the difference
$\mathsf h(\mathsf s)-\mathsf t$ tends to $0$. At a boundary point with $\mathsf s=0$, $-\log\mathsf s$ tends to
infinity and $\mathsf h(\mathsf s)-\mathsf t$ is bounded above. So the atom tends to infinity.
\end{proof}

\begin{table}[t]
\caption{Data for the blocks of \autoref{tab:blocks}. The Lipschitz constant refers to the $\ell_1$ norm on
$Z'$, and $R_K$ bounds the norms of the points of the block. In row 1,
$Z'=[-\mathsf U-1,\mathsf U+1]$; in all other rows $Z'=Z$. In rows 5 to 9, $\mathsf U$ is any positive number,
and $Z$ contains $[-\mathsf T,\mathsf T]$ if $\mathsf U\ge f(\mathsf T)$. In row 8, $\mathsf U^2/\mathsf a^2=\infty$ for $\mathsf a=0$. The last column gives, for the blocks
without a centre in closed form, a point $x^{\mathrm{in}}$ and the radius of a ball around it in the
block.}\label{tab:blockdata}
\centering\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}rllllp{0.27\linewidth}@{}}
\toprule
 & $Z$ & $\mathsf U$ at least & $\mathrm{Lip}$ & $R_K$ & $x^{\mathrm{in}}$; radius\\
\midrule
1 & $[-\mathsf U,\mathsf U]$ & $1$ & $1$ & $(2\mathsf U^2+1)^{1/2}$ & \\
2 & $[-\mathsf T,\mathsf T]^{\mathsf k}$ & $\mathsf T+\log\mathsf k+3$ & $1$ &
  $\sqrt{\mathsf k}\,(\mathsf T+1)+\mathsf U$ & $\mathsf t=0$, $\mathsf v=\mathsf U-\frac32$,
  $\mathsf w_{\mathsf j}=\frac1{\mathsf k}$;\ \ $\min\{\mathsf T,\frac1{2\mathsf k(\mathsf k-1)}\}$\\
3 & $[-\mathsf T,\mathsf T]$ & $e^{\mathsf T}+|\mathsf y|\mathsf T+2$ & $e^{\mathsf T}+|\mathsf y|$ &
  $\mathsf T+\mathsf U$ & $(0,\mathsf U-1)$;\ \ $\min\{\mathsf T,1\}$\\
4 & $[\mathsf a,\mathsf b]$ & $\max\{f(\mathsf a),f(\mathsf b)\}+2$ & $1+\mathsf y/\mathsf a$ &
  $\mathsf b+\max\{|\mathsf U|,|f(\mathsf y)|\}$ & $(\frac{\mathsf a+\mathsf b}2,\mathsf U-1)$;\ \
  $\min\{\frac{\mathsf b-\mathsf a}2,1\}$\\
5 & $\{f\le\mathsf U\}$ & & $\mathsf q\,\mathsf U^{1-1/\mathsf q}$ &
  $(\mathsf U^{2/\mathsf q}+\mathsf U^2)^{1/2}$ & \\
6 & $\{f\le\mathsf U\}$ & & $\sqrt{2\mathsf U}$ & $(2\mathsf U+\mathsf U^2)^{1/2}$ & \\
7 & $\{f\le\mathsf U\}$ & & $1$ & $\sqrt2\,\mathsf U$ & \\
8 & $\{f\le\mathsf U\}$ & & $\mathsf a+\sqrt{2\mathsf b\mathsf U}$ &
  $\big(\min\{\frac{\mathsf U^2}{\mathsf a^2},\frac{2\mathsf U}{\mathsf b}\}+\mathsf U^2\big)^{1/2}$ & \\
9 & $\{f\le\mathsf U\}$ & & $\mathsf a$ &
  $\big((\frac{\mathsf U}{\mathsf a}+\frac{\mathsf a}2)^2+\mathsf U^2+2\mathsf U\big)^{1/2}$ & \\
10 & $[-\mathsf T,\mathsf T]$ & $\max_{\mathsf j}(|\mathsf a_{\mathsf j}|\mathsf T+|\mathsf b_{\mathsf j}|)+2$ &
  $\max_{\mathsf j}|\mathsf a_{\mathsf j}|$ & $\mathsf T+\mathsf U$ & $(0,\mathsf U-1)$;\ \ $\min\{\mathsf T,1\}$\\
11 & $[-\mathsf T,\mathsf T]$ & $\frac12(\mathsf T+3)^2+2$ & $1+\mathsf T$ &
  $\mathsf T+\mathsf U+\sqrt{2\mathsf U}$ & $(0,\mathsf U-1,\mathsf T+2)$;\ \ $\min\{\mathsf T,1\}$\\
12 & $[\mathsf a,\mathsf b]$ & & $0$ & $\max\{|\mathsf a|,|\mathsf b|\}$ & \\
13 & $[0,\mathsf b]$ & $\pplus{\mathsf b\log\mathsf b}+2$ & (not used) & $\mathsf b+\mathsf U$ &
  $(\frac{\mathsf b}2,\mathsf U-1)$;\ \ $\min\{\frac{\mathsf b}2,1\}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of \autoref{prop:blocks}]
In every row the conditions are of the four kinds of \autoref{lem:atoms}, and the parameter is the sum
over the atoms. An exponential condition of rows 1 to 3 is of the last kind with $\mathsf h=\log$; row 4 has
$\mathsf h=\log$ and $\mathsf s=\mathsf t$, row 5 has two atoms with $\mathsf h=\mathsf s^{1/\mathsf q}$, and
row 13 has one with $\mathsf h=-\mathsf s\log\mathsf s$ and the affine function $-\mathsf v$. The conditions
$\mathsf w>0$, $1-\mathsf w>0$, $\mathsf w_{\mathsf j}>0$ in rows 1 and 2 and $\mathsf t>0$ in rows 4 and 13
belong to these atoms. We check that the sets are bounded and nonempty, (a) and (b) of
\autoref{def:block}, and the centres. The bounds $R_K$ and $\mathrm{Lip}$ follow from the bounds on the
coordinates that we state. Since $f$ is continuous on $Z'$, it suffices to check (a) for points that
satisfy the strict conditions; for (b) we give a point that satisfies them with ``$\ge$'', and it lies in
the closure, because the segment to an interior point satisfies the strict conditions.

\emph{Row 1.} (a) and (b) were shown after \autoref{prop:blocks}; the caps hold in (b) because
$f(\mathsf t)\le\pplus{\mathsf t}\le\mathsf U$ for $|\mathsf t|\le\mathsf U$. The conditions imply
$-\log2<\mathsf v,\mathsf v'<\mathsf U$ and $0<\mathsf w<1$, so the score lies in $Z'$. The function $f$ has a
derivative in $(0,1)$. At the point of the table the derivative of the barrier in $\mathsf w$ is
$-\frac1{\mathsf w}+\frac1{1-\mathsf w}-\frac{1/\mathsf w}{\mathsf v'+\log(2\mathsf w)}
+\frac{1/(1-\mathsf w)}{\mathsf v+\log(2-2\mathsf w)}=0$, and the derivatives in $\mathsf v$ and
$\mathsf v'$ are $-\frac1{\mathsf U/2}+\frac1{\mathsf U-\mathsf U/2}=0$.

\emph{Row 2.} (a) The conditions say $\mathsf w_{\mathsf j}>e^{\mathsf t_{\mathsf j}-\mathsf v}$, and the
$\mathsf w_{\mathsf j}$ sum to $1$. (b) Take $\mathsf v=f(\mathsf t)$ and
$\mathsf w_{\mathsf j}=e^{\mathsf t_{\mathsf j}-\mathsf v}$; also $f(\mathsf t)\le\mathsf T+\log\mathsf k$. The
partial derivatives of $f$ lie in $[0,1]$. The ball: let $\norm{\mathsf t}_\infty\le\mathsf T$,
$\mathsf v\ge\mathsf U-2$ and $|\mathsf w_{\mathsf j}-\frac1{\mathsf k}|\le\frac1{2\mathsf k(\mathsf k-1)}$ for
$\mathsf j<\mathsf k$. Then all $\mathsf w_{\mathsf j}$, $\mathsf j\le\mathsf k$, are at least
$\frac1{2\mathsf k}$, and
$\mathsf t_{\mathsf j}-\mathsf v\le\mathsf T-\mathsf U+2\le-\log\mathsf k-1<-\log(2\mathsf k)$. Here
$\mathsf k\ge2$.

\emph{Rows 3 and 4.} The condition of row 3 says $\mathsf v+\mathsf y\,\mathsf t>e^{\mathsf t}$, that is,
$\mathsf v>f(\mathsf t)$, and that of row 4 says $\mathsf v>\mathsf t-\mathsf y\log\mathsf t=f(\mathsf t)$. So
the block is $\{\mathsf t\in Z,\ f(\mathsf t)\le\mathsf v\le\mathsf U\}$, and (a) and (b) are clear. The number
$\mathsf U-2$ bounds $f$ on $Z$, because $f$ is convex in row 4. So the block contains all points with
$\mathsf t\in Z$ and $\mathsf U-2\le\mathsf v\le\mathsf U$, and with them the ball. In row 4, $f$ is smallest at
$\mathsf t=\mathsf y$.

\emph{Rows 5 to 9.} The conditions say $\mathsf v>f(\mathsf t)$ in rows 5 to 8 and
$\mathsf v>\frac12\mathsf w^2+\mathsf a|\mathsf t-\mathsf w|\ge f(\mathsf t)$ in row 9, where equality holds for
the minimizing $\mathsf w$. So the scores of the block are the points with $f\le\mathsf U$. The sets are bounded:
$\mathsf v$ lies in $[0,\mathsf U]$ and $f(\mathsf t)\le\mathsf U$; in row 9, $\mathsf w^2\le2\mathsf U$ and
$|\mathsf t|\le|\mathsf w|+(\mathsf U-\frac12\mathsf w^2)/\mathsf a\le\frac{\mathsf U}{\mathsf a}+\frac{\mathsf a}2$.
The centres have $\mathsf t=0$, and in row 9 $\mathsf w=0$, because the derivatives in these coordinates
vanish there: the barriers of rows 5 to 8 are even in $\mathsf t$, and in row 9 the two terms
$\mp\mathsf a/\mathsf v$ cancel. In $\mathsf v$ the barrier at $\mathsf t=0$, $\mathsf w=0$ is
$-\mathsf c\log\mathsf v-\log(\mathsf U-\mathsf v)$ with $\mathsf c=2+\frac2{\mathsf q}$ in row 5,
$\mathsf c=1$ in row 6, and $\mathsf c=2$ in rows 7 to 9, and its minimizer is
$\frac{\mathsf c}{\mathsf c+1}\mathsf U$.

\emph{Rows 10 and 11.} (a) In row 11, $\mathsf w>\pplus{1-\mathsf t}$ and
$\mathsf v>\frac12\mathsf w^2>f(\mathsf t)$. (b) Take $\mathsf w=\pplus{1-\mathsf t}$ and
$\mathsf v=f(\mathsf t)$. The balls: in row 10, $\mathsf v\ge\mathsf U-2$ bounds all linear pieces; in row
11, let $|\mathsf t|\le\mathsf T$, $\mathsf T+1\le\mathsf w\le\mathsf T+3$ and
$\mathsf v\ge\mathsf U-2\ge\frac12(\mathsf T+3)^2$; then $\mathsf w\ge1-\mathsf t$ and
$\mathsf v\ge\frac12\mathsf w^2$. In row 11 $0\le\mathsf w\le\sqrt{2\mathsf U}$.

\emph{Rows 12 and 13.} Row 12 is clear. In row 13 the function $f$ is convex and continuous on
$[0,\mathsf b]$ with $f(0)=0$ and $f\ge-e^{-1}$, so $\mathsf U-2$ bounds it, and the block contains all
points with $\mathsf t\in[0,\mathsf b]$ and $\mathsf U-2\le\mathsf v\le\mathsf U$.
\end{proof}

\subsection{Centring and tilting}

\begin{lemma}[Barriers of compact sets]\label{lem:compact}
Let $\phi$ be a self-concordant barrier with parameter $\nu$ for a compact convex set $K$, let $x^*$ be its
analytic centre, and let $x$ be an interior point of $K$.
\begin{enumerate}
\item[(a)] $\ip{\nabla\phi(x)}{x'-x}\le\nu$ for all $x'\in K$.
\item[(b)] $\norm{x'-x^*}_{x^*}\le\nu+2\sqrt\nu$ for all $x'\in K$.
\item[(c)] $\dnorm{v'}x\le(\nu+2\sqrt\nu)\,\dnorm{v'}{x^*}$ for all vectors $v'$.
\item[(d)] If $0<t\le1$ and $x-t(x'-x)\in K$ for all $x'\in K$, then
$\phi(x)-\phi(x^*)\le\nu\log(1+\frac1t)$.
\item[(e)] The point $x^+$ of a damped Newton step from $x$ is an interior point, and
$\phi(x^+)\le\phi(x)-\dec_\phi(x)+\log(1+\dec_\phi(x))$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $x_t=x+t(x'-x)$ and $\mathsf p(t)=\ip{\nabla\phi(x_t)}{x'-x}$ for $0\le t<1$. By \eqref{eq:nu},
$\mathsf p'=\norm{x'-x}_{x_t}^2\ge\mathsf p^2/\nu$. If $\mathsf p(0)>\nu$, then $1/\mathsf p$ decreases at rate
at least $1/\nu$ from a value below $1/\nu$, so $\mathsf p$ becomes infinite at some $t<1$. But $x_t$ is an
interior point for $t<1$, a contradiction.

(b) Use the notation of (a) with $x=x^*$, so that $\mathsf p(0)=0$, and let
$\mathsf r=\norm{x'-x^*}_{x^*}$. By \autoref{lem:local}(a), $\mathsf p(t)\ge t\mathsf r^2/(1+t\mathsf r)$, and
(a) at the point $x_t$ gives $(1-t)\,\mathsf p(t)\le\nu$. So $t(1-t)\mathsf r^2\le\nu(1+t\mathsf r)$ for
$0\le t<1$. If $\mathsf r>\nu$, take $t=(\mathsf r-\nu)/(2\mathsf r)$; the inequality becomes
$(\mathsf r-\nu)^2\le4\nu$.

(c) Let $\norm v_x<1$. Then $x+v$ and $x-v$ lie in $K$, and by (b) both have distance at most
$\nu+2\sqrt\nu$ from $x^*$ in the norm $\norm\cdot_{x^*}$. So $\norm v_{x^*}\le\nu+2\sqrt\nu$. This means
$\norm v_{x^*}\le(\nu+2\sqrt\nu)\norm v_x$ for all $v$, and (c) is the dual statement.

(d) Let $x\ne x^*$. The point $x^*+(1+t)(x-x^*)=x-t(x^*-x)$ lies in $K$. Let $\mathsf t_*\ge1+t$ be the
largest number with $x'=x^*+\mathsf t_*(x-x^*)\in K$, and $\mathsf f(t')=\phi(x^*+t'(x-x^*))$. By (a) at the
point $x^*+t'(x-x^*)$, $(\mathsf t_*-t')\,\mathsf f'(t')\le\nu$. So
$\phi(x)-\phi(x^*)=\int_0^1\mathsf f'\le\nu\log\frac{\mathsf t_*}{\mathsf t_*-1}\le\nu\log\frac{1+t}t$.

(e) Let $\mathsf d=\dec_\phi(x)$ and $v=x^+-x$, so $\norm v_x=\mathsf r:=\mathsf d/(1+\mathsf d)<1$ and
$x^+$ is an interior point by \autoref{lem:local}(b). By \autoref{lem:local}(a),
$\phi(x^+)-\phi(x)-\ip{\nabla\phi(x)}v\le\int_0^1(1-t)\frac{\mathsf r^2}{(1-t\mathsf r)^2}dt
=-\mathsf r-\log(1-\mathsf r)=\log(1+\mathsf d)-\frac{\mathsf d}{1+\mathsf d}$, and
$\ip{\nabla\phi(x)}v=-\frac{\mathsf d^2}{1+\mathsf d}$. The sum of the two is
$\log(1+\mathsf d)-\mathsf d$.
\end{proof}

\begin{proof}[Proof of \autoref{lem:tilt}]
\emph{The number of steps.} For $x'\in K$ we have $\norm{x'-x^{\mathrm{in}}}\le2\mathsf R$, so with
$t=\mathsf r_{\mathrm{in}}/(2\mathsf R)\le\frac12$ the point $x^{\mathrm{in}}-t(x'-x^{\mathrm{in}})$ lies in
the inner ball. By \autoref{lem:compact}(d), $\phi(x^{\mathrm{in}})$ exceeds the minimum of $\phi$ by at most
$\nu\log(1+2\mathsf R/\mathsf r_{\mathrm{in}})$. The function $\mathsf d-\log(1+\mathsf d)$ increases. So by
\autoref{lem:compact}(e) every step from a point with decrement above $\frac14$ lowers $\phi$ by at least
$\frac14-\log\frac54>\frac1{38}$. This proves (a). For (b) let $\mathsf d_0=1/(4(\nu+2\sqrt\nu))$, which is at most
$\frac1{12}$; then every step from a point with decrement above $\mathsf d_0$ lowers $\phi$ by at least
$\frac12\mathsf d_0^2-\frac13\mathsf d_0^3\ge\frac13\mathsf d_0^2$, and
$3/\mathsf d_0^2=48(\nu+2\sqrt\nu)^2$.

\emph{The tilted barrier.} Let $\mathsf g=\nabla\phi(x^{\mathrm t})$ and
$\mathsf d=\dec_\phi(x^{\mathrm t})\le\mathsf d_0$. The functions $\phi^{\mathrm t}$ and $\phi$ have the same
second and third differentials, and the linear term is bounded on $K$. So $\phi^{\mathrm t}$ is
self-concordant, it tends to infinity at the boundary, and $\nabla\phi^{\mathrm t}(x^{\mathrm t})=0$. For an
interior point $x$,
\[
|\ip{\nabla\phi^{\mathrm t}(x)}v|\le|\ip{\nabla\phi(x)}v|+|\ip{\mathsf g}v|\le
\big(\sqrt\nu+\dnorm{\mathsf g}x\big)\norm v_x ,
\]
so it remains to bound $\dnorm{\mathsf g}x$ by $\frac{11}{40}$. Let $x^*$ be the analytic centre of $\phi$ and
$\mathsf r=\norm{x^*-x^{\mathrm t}}_{x^{\mathrm t}}$. By \autoref{lem:local}(f),
$\mathsf r^2/(1+\mathsf r)\le-\ip{\mathsf g}{x^*-x^{\mathrm t}}\le\mathsf d\,\mathsf r$, so
$\mathsf r\le\mathsf d/(1-\mathsf d)<1$. By \autoref{lem:local}(d),
$\dnorm{\mathsf g}{x^*}\le\dnorm{\mathsf g}{x^{\mathrm t}}/(1-\mathsf r)\le
\mathsf d\,(1-\mathsf d)/(1-2\mathsf d)\le\frac{11}{10}\mathsf d_0$. With \autoref{lem:compact}(c),
$\dnorm{\mathsf g}x\le(\nu+2\sqrt\nu)\cdot\frac{11}{10}\mathsf d_0=\frac{11}{40}$. Finally
$(\sqrt\nu+\frac{11}{40})^2=\nu+\frac{11}{20}\sqrt\nu+\frac{121}{1600}<2\nu$ for $\nu\ge1$.
\end{proof}

\subsection{The reduction theorem}

\begin{proof}[Proof of \autoref{thm:erm}]
\emph{Centres.} For the blocks without a given centre compute one by \autoref{lem:tilt}(a). This takes
$O(\log(1+\mathsf R))$ steps per block, each with one oracle call and $O(1)$ operations.

\emph{The program.} The variables of \eqref{eq:ermprog} are $x=(x_1,\dots,x_{m+p})\in K_1\times\dots\times K_{m+p}$, and
the sum runs over the blocks with a value. The columns of $x_1,\dots,x_m$ contain the
block-diagonal matrix with the blocks $\mathsf E_i$, which have full row rank. So the constraint matrix
has full row rank, whatever the $X_i$ are. The cost vector has $n^{\mathrm v}\ge m\ge1$ entries $1$ and
otherwise zeros, so its norm is $L=\sqrt{n^{\mathrm v}}$, and $\norm x\le R$ on the product of the blocks.

\emph{The value.} Let $\vartheta\in\mathcal X$. By (a), (b) and \autoref{def:block}(b) there are points
$x_i\in K_i$ with the scores $X_i\vartheta+o_i$ and $\vartheta_j$ and with the values
$f_i(X_i\vartheta+o_i)$ and $f_{m+j}(\vartheta_j)$. They are feasible and have the objective value
$\mathcal F(\vartheta)$. Conversely, let $x$ be feasible. By (b), $\vartheta\in\mathcal X$, and by
\autoref{def:block}(a) the objective value is at least $\mathcal F(\vartheta)$. So the program is
feasible, it has an optimal solution by compactness, and its optimal value is
$\min_{\mathcal X}\mathcal F$.

\emph{Rounding.} Compute the refined centres $x^0$ by \autoref{lem:refine}, the vector $\vartheta^0$ of their last $p$ scores,
and $\Delta_0$. The points $X_i\vartheta^0+o_i$ and $x_i^{0,\mathrm s}$ lie in $Z_i'$ by (a) and
\autoref{def:block}(a), because $\vartheta^0\in\mathcal X$ by (b). So $0<\Delta_0\le\Delta$. Apply \autoref{thm:main} with the
given centres $x^0$ and the accuracy $\delta'=\min\{\frac12,\delta/\Delta_0\}$; by \autoref{thm:detail}(a) the centres do
not change. Let $\hat x$ be the point that it returns, and $\hat\vartheta$ the vector of its last $p$ scores. Because
$\hat x$ lies in the product of the blocks exactly, $\hat\vartheta\in\mathcal X$, and every value of $\hat x$ is at least
the function of the score. The equations \eqref{eq:signed} for \eqref{eq:ermprog} are \eqref{eq:ermres}. The points
$X_i\hat\vartheta+o_i$ and $\hat x_i^{\mathrm s}$ lie in $Z_i'$, so
\[
f_i\big(X_i\hat\vartheta+o_i\big)\le f_i(\hat x_i^{\mathrm s})+\mathrm{Lip}\,\kappa\,
\norm{o_i+X_i\vartheta^0-x_i^{0,\mathrm s}}_1\le\hat x_i^{\mathrm v}+\frac{\mathrm{Lip}\,\delta'}4\,
\norm{o_i+X_i\vartheta^0-x_i^{0,\mathrm s}}_1 .
\]
Sum over $i$ and add the regularizers. By \autoref{thm:main} the values of $\hat x$ sum to at most
$\min_{\mathcal X}\mathcal F+LR\,\delta'$, so
$\mathcal F(\hat\vartheta)\le\min_{\mathcal X}\mathcal F+\delta'\Delta_0\le\min_{\mathcal X}\mathcal F+\delta$.

\emph{Time.} The time of \autoref{thm:main} contains the factor $\log(n/\delta')$, and
$1/\delta'\le2(1+\Delta_0/\delta)\le2(1+\Delta/\delta)$. The number of equations is $\sum_{i\le m}n_i^{\mathrm s}$.
\end{proof}

\begin{proof}[Proof of \autoref{cor:losses}]
All blocks are rows of \autoref{tab:blocks}, and \autoref{prop:blocks} gives the hypotheses of \autoref{thm:erm}. The piecewise linear
losses of line (f) have at most three pieces, so the entries of $n$ and $\nu_{\max}$ can be read off
\autoref{tab:blocks}. It remains to choose the bounds $\mathsf U$ and to bound $\Delta$ and the quotient $\mathsf R$ of the
radii. With the bounds $\mathsf U$ below, the $\ell_1$ diameter of $Z_i'$ is at most $4n_i^{\mathrm s}\mathsf T$. So
\[
\Delta\le\sqrt{m+p}\,\Big(\sum_{i\le m}R_i+R_{\mathrm{reg}}\Big)+\mathrm{Lip}\,m\,\mathsf T\max_in_i^{\mathrm s},
\]
and $\log(2+\Delta)=O\big(\mathsf L+\log\mathsf T+\log(1+\mathrm{Lip})+\log\max_iR_i\big)$. We use $\mathsf T\ge1$ throughout.

\emph{Regularizers.} For $\mathsf a|\vartheta_j|+\frac{\mathsf b}2\vartheta_j^2$ use rows 6, 7, 8 or 12 with
$\mathsf U=f_{m+j}(\bar\vartheta_j)$, as in \autoref{cor:logistic}; $R_{m+j}=(\bar\vartheta_j^2+\mathsf U^2)^{1/2}$. In
(c) use row 12 with $R_{m+j}=\max\{|\mathsf a_j|,|\mathsf b_j|\}$. In (d) use row 13 with $\mathsf b=\bar\vartheta_j$ and $\mathsf U=\bar\vartheta_j^2+2$, which is at least
$\pplus{\mathsf b\log\mathsf b}+2$, and multiply the value by $\mathsf c_j$;
$R_{m+j}=(\bar\vartheta_j^2+\mathsf c_j^2\mathsf U^2)^{1/2}$.

\emph{Losses.} The bounds are as follows; in each case $\mathsf U$ satisfies the condition of \autoref{tab:blockdata}.
\begin{enumerate}
\item[(a)] $\mathsf U=\mathsf T+\mathsf k+3$, $\mathrm{Lip}=1$, $R_i\le\sqrt{\mathsf k}\,(\mathsf T+1)+\mathsf U$.
\item[(b)] $\mathsf U=3^{\lceil\mathsf T\rceil}+|\mathsf y_i|\mathsf T+2$,
$\mathrm{Lip}=3^{\lceil\mathsf T\rceil}+\max_i|\mathsf y_i|$, $R_i\le\mathsf T+\mathsf U$. The logarithms of these numbers are
$O(\mathsf T+\log\mathsf Y)$.
\item[(c)] Let $[\mathsf a,\mathsf b]$ be the interval of the scores of the sample; $\mathsf b\le\mathsf T$. For
$f(\mathsf t)=\mathsf t-\mathsf y\log\mathsf t$ and $\mathsf t\in[\mathsf a,\mathsf b]$ we have
$f(\mathsf t)\le\mathsf b+\mathsf y\pplus{-\log\mathsf a}\le\mathsf b+\mathsf y/\mathsf a$. So
$\mathsf U=\mathsf b+\mathsf y/\mathsf a+2$ is allowed. The minimum is $f(\mathsf y)=\mathsf y(1-\log\mathsf y)$, and
$|f(\mathsf y)|\le1+\mathsf y^2$, because $0\le f(\mathsf y)\le1$ for $\mathsf y\le e$, and $|f(\mathsf y)|\le\mathsf y\log\mathsf y\le\mathsf y^2$ for $\mathsf y\ge e$. So
$R_i\le\mathsf b+\mathsf U+\mathsf y^2$, and $\mathrm{Lip}=1+\max_i\mathsf y_i/\mathsf a_{\min}$. All these numbers are polynomial in
$\mathsf T$, $\mathsf Y$ and $1+\mathsf a_{\min}^{-1}$.
\item[(e)] Let $\mathsf U$ be the smallest power of two that is at least $1$ and satisfies
$\mathsf U^{1/\mathsf q}\ge\mathsf T$. It is found by doubling, once for all samples, with at most
$2+\mathsf q\log_2\mathsf T$ values of the power $1/\mathsf q$. Each value takes one oracle call: at the point $(0,\mathsf U)$
of a block of row 5 with a larger cap the second derivative of the barrier in $\mathsf t$ is $2\,\mathsf U^{-2/\mathsf q}$. Then $\mathsf T^{\mathsf q}\le\mathsf U\le2\mathsf T^{\mathsf q}$, and the scores in the block are at
most $\mathsf U^{1/\mathsf q}\le2\mathsf T$. So $\mathrm{Lip}=\mathsf q\,\mathsf U^{1-1/\mathsf q}\le2\mathsf q\,\mathsf T^{\mathsf q}$ and
$R_i\le2\mathsf T+2\mathsf T^{\mathsf q}$, and the logarithms are $O(\mathsf q\log(2\mathsf T))$.
\item[(f)] Squared loss: $\mathsf U=\frac12\mathsf T^2$, $\mathrm{Lip}=\mathsf T$. Absolute value: $\mathsf U=\mathsf T$,
$\mathrm{Lip}=1$. Huber loss: $\mathsf U=\mathsf a\mathsf T-\frac12\mathsf a^2$, the value of the function at
$\mathsf T\ge\mathsf a$; the scores in the block are those with $|\mathsf t|\le\mathsf T$, so
$R_i\le(\mathsf T^2+\mathsf U^2+2\mathsf U)^{1/2}$ and $\mathrm{Lip}=\mathsf a\le\mathsf T$, and no quotient by $\mathsf a$ occurs. Hinge,
quantile and insensitive losses: the slopes and the constants of the pieces are at most $1$ and $\mathsf T$ in absolute value,
and $\mathsf U=2\mathsf T+2$. Squared hinge loss: $\mathsf U=\frac12(\mathsf T+3)^2+2$, $\mathrm{Lip}=1+\mathsf T$. All numbers are
polynomial in $\mathsf T$.
\end{enumerate}
In line (d) the losses are those of row 1, with $\mathsf U=\mathsf T$ and $\mathrm{Lip}=1$, or of the lines (b), (e)
and (f).

\emph{Radii.} For $\mathsf R$ any affine coordinates of a block may be used (\autoref{sec:tilt}). In rows 2, 3, 10 and 11
the inner radii of \autoref{tab:blockdata} are bounded from below by a constant that depends on $\mathsf k$ alone. In rows 4
and 13 map the interval of $\mathsf t$ onto $[-1,1]$ and divide the value by its weight; then the block contains
$[-1,1]\times[\mathsf U-2,\mathsf U]$, so the inner radius is $1$, and the outer radius is at most
$1+|\mathsf U|+\max|f|$, which is polynomial in the numbers above. So $\log(1+\mathsf R)$ satisfies the same bound as
$\log(2+\Delta)$.
\end{proof}

\subsection{Power regression and cone programs}

\begin{lemma}[Orthonormal bases]\label{lem:orth}
Let $\mathsf M\in\R^{m\times k_0}$. In $O\big((m+k_0)^{\omega+o(1)}\big)$ operations one can compute a matrix $\mathsf Q$
whose columns form an orthonormal basis of $\im\mathsf M$, and a matrix $\mathsf W$ with
$\mathsf M\mathsf W=\mathsf Q$.
\end{lemma}
\begin{proof}
If $k_0=1$, return empty matrices for $\mathsf M=0$, and $\mathsf Q=\mathsf M/\norm{\mathsf M}$,
$\mathsf W=1/\norm{\mathsf M}$ otherwise. If $k_0\ge2$, split the columns into halves,
$\mathsf M=[\mathsf M_1\ \mathsf M_2]$. Compute $\mathsf Q_1=\mathsf M_1\mathsf W_1$ recursively, form
$\mathsf M_2'=\mathsf M_2-\mathsf Q_1(\mathsf Q_1^\top\mathsf M_2)$, and compute
$\mathsf Q_2=\mathsf M_2'\mathsf W_2$ recursively. The columns of $\mathsf Q_2$ lie in $\im\mathsf M_2'$ and
are orthogonal to those of $\mathsf Q_1$. So $\mathsf Q=[\mathsf Q_1\ \mathsf Q_2]$ is an orthonormal
basis of $\im\mathsf M$, and $\mathsf Q=\mathsf M\mathsf W$ with
\[
\mathsf W=\begin{bmatrix}\mathsf W_1&-\mathsf W_1(\mathsf Q_1^\top\mathsf M_2)\mathsf W_2\\0&\mathsf W_2\end{bmatrix} .
\]
Let $k_0$ be a power of two (add zero columns, and delete the corresponding rows of $\mathsf W$ at the end). A call with $k$ columns makes $O(1)$ products in which two of the three dimensions are at most $k$ and the third
is at most $m+k$. This takes $O((m/k+1)\,k^{\omega+o(1)})$ operations by splitting the long dimension into
groups of $k$. There are $k_0/k$ calls with $k$ columns. The sum over the
powers of two $k\le k_0$ is $O((m+k_0)^{\omega+o(1)})$, because $\omega\ge2$.
\end{proof}

\begin{proof}[Proof of \autoref{cor:power}]
\emph{The space of residuals.} Compute $\mathsf Q$ and $\mathsf W$ with $X\mathsf W=\mathsf Q$ by
\autoref{lem:orth} for $\mathsf M=X$, and a matrix $\mathsf N$ whose rows are an orthonormal basis of
$(\im X)^\perp$ by the lemma for $\mathsf M=I-\mathsf Q\mathsf Q^\top$. Let
$v=(I-\mathsf Q\mathsf Q^\top)o$. If $v=0$, return $\hat\vartheta=-\mathsf W\mathsf Q^\top o$; then
$X\hat\vartheta+o=0$. Let $v\ne0$, let $w=v/(m\norm v)$, so that $\norm w=\frac1m$, and write a residual as
$X\vartheta+o=m\norm v\,x$. As $\vartheta$ ranges over $\R^p$, $x$ ranges over
$w+\im X=\{x:\mathsf Nx=\mathsf Nw\}$. The matrix $\mathsf N$ has at least one row, because $v\ne0$. The vector $w$ is
orthogonal to $\im X$, so every point of this set has norm at least $\frac1m$.

\emph{Step 1: the unit.} Let $\lambda_\infty$ be the minimum of $\max_i|x_i|$ on this set. An entry of a vector of norm
$\frac1m$ has absolute value at least $m^{-3/2}$, and the entries of $w$ are at most $\frac1m$ in absolute value. So
$m^{-3/2}\le\lambda_\infty\le\frac1m$. Consider the program
\[
\min\ \mathsf v_1\qquad\text{subject to}\qquad\mathsf N\mathsf t=\mathsf Nw,\qquad\mathsf v_1-\mathsf v_i=0\quad(i=2,\dots,m),
\]
where $(\mathsf t_i,\mathsf v_i)$ lies in the block $\{|\mathsf t_i|\le\mathsf v_i\le2\}$ of row 7 of \autoref{tab:blocks}. Its
optimal value is $\lambda_\infty$. The constraint matrix has full row rank, because $\mathsf N$ acts on the $\mathsf t_i$ and the
other rows on the $\mathsf v_i$. The cost vector has norm $L=1$, and the points of the blocks have norm at most $\sqrt8$, so
$R=\sqrt{8m}$. The exact centres are $(0,\frac43)$, and the algorithm does not change them (\autoref{thm:detail}(a)). Apply
\autoref{thm:main} with the accuracy $\delta_0=1/\big(8\mathsf qm^2(1+R)\big)$, and let $(\hat{\mathsf t},\hat{\mathsf v})$ and
$\kappa_0\le\frac{\delta_0}4\le\frac1{32\mathsf q}$ be the output. The centres satisfy the equations for the $\mathsf v_i$
exactly, so by \eqref{eq:signed} the output does as well: all $\hat{\mathsf v}_i$ are equal to $\hat{\mathsf v}_1$. And
$\mathsf N\hat{\mathsf t}=(1-\kappa_0)\mathsf Nw$, so $\hat{\mathsf t}/(1-\kappa_0)$ is a point of the set of residuals, with entries of
absolute value at most
\[
\mathsf s:=\frac{\hat{\mathsf v}_1}{1-\kappa_0} .
\]
So $\mathsf s\ge\lambda_\infty$. On the other side $\hat{\mathsf v}_1\le\lambda_\infty+R\delta_0\le\lambda_\infty+\frac1{8\mathsf qm^2}
\le\big(1+\frac1{8\mathsf q}\big)\lambda_\infty$, because $\lambda_\infty\ge m^{-2}$. With $\mathsf q\ge1$,
\[
\lambda_\infty\ \le\ \mathsf s\ \le\ \frac{1+\frac1{8\mathsf q}}{1-\frac1{32\mathsf q}}\,\lambda_\infty\ \le\
\Big(1+\frac1{\mathsf q}\Big)\lambda_\infty .
\]

\emph{Step 2: the power loss in this unit.} Write $x=\mathsf s\,y$. Then $y$ ranges over the set
$\{y:\mathsf Ny=\mathsf Nw/\mathsf s\}$. Let $f_*$ be the minimum of $\sum_i|y_i|^{\mathsf q}$ on it; it exists because the sublevel
sets are bounded. Every point of the set has an entry of absolute value at least
$\lambda_\infty/\mathsf s\ge(1+\frac1{\mathsf q})^{-1}$, and there is a point whose entries have absolute value at most
$\lambda_\infty/\mathsf s\le1$. So
\[
e^{-1}\ \le\ \Big(1+\frac1{\mathsf q}\Big)^{-\mathsf q}\ \le\ f_*\ \le\ m .
\]
Minimize $\sum_i\mathsf v_i$ subject to $\mathsf N\mathsf t=\mathsf Nw/\mathsf s$, where $(\mathsf t_i,\mathsf v_i)$ lies in the block of
row 5 of \autoref{tab:blocks} with $\mathsf U=2m$. The optimal value is $f_*$, because a minimizer has values at most $m$.
The matrix has full row rank, $L=\sqrt m$, and a point of a block has norm at most $\sqrt8\,m$, because
$(2m)^{1/\mathsf q}\le2m$; so $R=\sqrt8\,m^{3/2}$ and $LR=\sqrt8\,m^2$. The centres are exact with scores $0$. Apply
\autoref{thm:main} with the accuracy
\[
\delta_1=\min\Big\{\frac\delta{16\,(1+LR)},\ \frac\delta{4\mathsf q}\Big\} .
\]
By \eqref{eq:signed} the output $(\hat{\mathsf t},\hat{\mathsf v})$ and the number $\kappa_1\le\frac{\delta_1}4\le\frac\delta{16\mathsf q}$
satisfy
\[
\mathsf N\hat{\mathsf t}=(1-\kappa_1)\,\mathsf Nw/\mathsf s,\qquad
\sum_i|\hat{\mathsf t}_i|^{\mathsf q}\le\sum_i\hat{\mathsf v}_i\le f_*+LR\,\delta_1\le f_*+\frac\delta{16}\le
\Big(1+\frac\delta4\Big)f_* ,
\]
because $f_*\ge e^{-1}\ge\frac14$.

\emph{Rounding.} Let $\hat y=\hat{\mathsf t}/(1-\kappa_1)$, a point of the set $\{y:\mathsf Ny=\mathsf Nw/\mathsf s\}$. By Bernoulli's
inequality $(1-\kappa_1)^{\mathsf q}\ge1-\mathsf q\kappa_1\ge1-\frac\delta{16}$, so
\[
\sum_i|\hat y_i|^{\mathsf q}\le\frac{1+\delta/4}{1-\delta/16}\,f_*\le(1+\delta)\,f_* ,
\]
where the last step holds because
$(1+\delta)(1-\frac\delta{16})-(1+\frac\delta4)=\frac{11}{16}\delta-\frac1{16}\delta^2\ge0$. Return
$\hat\vartheta=\mathsf W\mathsf Q^\top(m\norm v\,\mathsf s\,\hat y-o)$. The vector $\mathsf s\hat y-w$ lies in $\im X$, and so does
$o-v$. So $m\norm v\,\mathsf s\,\hat y-o$ lies in $\im X$, and
$X\hat\vartheta+o=\mathsf Q\mathsf Q^\top(m\norm v\,\mathsf s\,\hat y-o)+o=m\norm v\,\mathsf s\,\hat y$. Multiply the last display by
$(m\norm v\,\mathsf s)^{\mathsf q}$.

\emph{Time.} The bases take $O((m+p)^{\omega+o(1)})$ operations. Both programs have $2m$ variables, blocks of
dimension $2$, and barriers with parameters $3$ and $5$ for every $\mathsf q$. And $1/\delta_0$ and $1/\delta_1$ are at most a
constant times $\mathsf qm^3/\delta$, so the logarithms in \autoref{thm:main} are $O(\log(2m\mathsf q/\delta))$.
\end{proof}

\begin{proof}[Proof of \autoref{cor:socp}]
Consider the compact-block program with the $p$ blocks $[-\bar\vartheta,\bar\vartheta]$ for the entries of
$\vartheta$ (row 12) and the $m$ blocks
$K_i=\{(\mathsf t,\mathsf v)\in\cK_i:\mathsf v\le\mathsf U_i\}$, which are rows 7 and 6 of
\autoref{tab:blocks} with the exact centres $(0,\frac23\mathsf U_i)$ and $(0,\frac12\mathsf U_i)$. The
equations are $x_i-X_i\vartheta=o_i$, and the objective is $\ip c\vartheta$. The matrix has full row rank,
because $x_i$ appears with the identity matrix. The points of the product have norm at most $R$ by
\autoref{tab:blockdata}. If $\vartheta$ is feasible for \eqref{eq:socp}, then
$x_i=X_i\vartheta+o_i\in K_i$ by the choice of $\mathsf U_i$, and conversely; so the optimal values agree.
Let $(\hat\vartheta,\hat x)$ be the output of \autoref{thm:main}. The centres are exact, so the algorithm does not change them
(\autoref{thm:detail}(a)), and they have $\vartheta=0$. So by \eqref{eq:signed}
\[
\hat x_i-(X_i\hat\vartheta+o_i)=-\kappa\,(o_i-x_i^0),\qquad
\norm{o_i-x_i^0}_1\le\norm{o_i}_1+\mathsf U_i,\qquad\kappa\le\tfrac\delta4 .
\]
For the last claims write $\hat x_i=(\hat{\mathsf t},\hat{\mathsf v})$ and
$(\mathsf t_i,\mathsf v_i)=(\hat{\mathsf t}+\mathsf e,\hat{\mathsf v}+\mathsf e')$ with
$\norm{\mathsf e}_1+|\mathsf e'|\le\mathsf d_i$. For a cone,
$\norm{\mathsf t_i}_2\le\norm{\hat{\mathsf t}}_2+\norm{\mathsf e}_2\le\hat{\mathsf v}+\norm{\mathsf e}_2
\le\mathsf v_i+\mathsf d_i$. For a paraboloid,
$\norm{\hat{\mathsf t}}_2\le\sqrt{2\hat{\mathsf v}}\le\sqrt{2\mathsf U_i}$, so
$\frac12\norm{\mathsf t_i}_2^2\le\hat{\mathsf v}+\sqrt{2\mathsf U_i}\,\norm{\mathsf e}_2
+\frac12\norm{\mathsf e}_2^2\le\mathsf v_i+(1+\sqrt{2\mathsf U_i})\,\mathsf d_i+\frac12\mathsf d_i^2$.
\end{proof}

\section{Mirror maps: proofs}\label{app:mirror}

This appendix proves \autoref{thm:mirror}, in the five steps of \autoref{sec:mirrorproof},
\autoref{prop:l4} and \autoref{prop:circular}. It uses the notation $\xi(a)$, $\sigma(a)$, $H(a)$ of \autoref{sec:mirror}.

\begin{proof}[Proof of \autoref{thm:mirror}]
Subtracting an affine function from $\psi$ changes neither $\psi''$ nor the strict convexity, so we assume
$\psi(0)=0$ and $\nabla\psi(0)=0$. Then $\psi(v)>0$ for $v\ne0$.

\emph{Step 1: decay.} Let $(\xi^\circ,\sigma^\circ)$ be a complementary pair, $t>0$ and
$a=t(\xi^\circ-\sigma^\circ)$. Write $\xi=\xi(a)$, $\sigma=\sigma(a)$. Because
$\xi-\sigma=t\xi^\circ-t\sigma^\circ$, the vectors $\xi-t\xi^\circ$ and $\sigma-t\sigma^\circ$ are equal,
and with $\ip\xi\sigma=\mu$ (\autoref{lem:hom})
\[
0\le\norm{\xi-t\xi^\circ}^2=\ip{\xi-t\xi^\circ}{\sigma-t\sigma^\circ}
=\mu-t\,\big(\ip{\xi^\circ}\sigma+\ip\xi{\sigma^\circ}\big).
\]
Both inner products on the right are nonnegative, because $\sigma\in\cK^*$ by \autoref{lem:rays}(a) and
$\xi\in\cK$. So each is at most $\mu/t$. By \autoref{lem:rays}(a) and (b),
\[
\norm{\xi^\circ}_\xi\le\ip\sigma{\xi^\circ}\le\frac\mu t,\qquad
\dnorm{\sigma^\circ}\xi\le\ip{\sigma^\circ}\xi\le\frac\mu t .
\]
If $H(a)$ has the eigenvalue $t'$, then $B(a)$ has the eigenvalue
$4/(2+t'+1/t')\le\min\{1,4t',4/t'\}$. So $B(a)\preceq I$, $B(a)\preceq4H(a)$ and
$B(a)\preceq4H(a)^{-1}$. Therefore
\begin{equation}\label{eq:decay}
\xi^{\circ\top}B(a)\,\xi^\circ\le\frac{4\mu^2}{t^2}\qquad\text{and}\qquad
\sigma^{\circ\top}B(a)\,\sigma^\circ\le\frac{4\mu^2}{t^2},
\end{equation}
and so $(\xi^\circ-\sigma^\circ)^\top B(a)\,(\xi^\circ-\sigma^\circ)\le
\min\{\norm{\xi^\circ-\sigma^\circ}^2,\ 16\mu^2/t^2\}$.

\emph{Step 2: the growth rate.} Let $v$ be a unit vector, written as the difference of a complementary
pair. By the hypothesis and Step~1, $v^\top\psi''(tv)v\le c_\psi\min\{1,16\mu^2/t^2\}$ for $t>0$.
Because $\nabla\psi(0)=0$,
\[
\frac d{dt}\psi(tv)=\int_0^tv^\top\psi''(t'v)\,v\,dt'\le c_\psi\int_0^\infty\min\Big\{1,\frac{16\mu^2}{t'^2}\Big\}dt'
=8c_\psi\mu .
\]
So $\psi(tv)\le8c_\psi\mu\,t\norm v$ for all $v\in\R^{n_0}$ and $t\ge0$. Because $\psi$ is convex and
$\psi(0)=0$, the quotient $\psi(tv)/t$ is nondecreasing in $t$. Let
\[
\psi_t(v)=\frac{\psi(tv)}t,\qquad\psi_\infty(v)=\lim_{t\to\infty}\psi_t(v)\le8c_\psi\mu\norm v .
\]
The function $\psi_\infty$ is finite, convex as a limit of convex functions, and positively homogeneous
of degree $1$. So it is continuous. It is positive for $v\ne0$, because $\psi_t(v)>0$
for $t>0$, and $\psi_t(v)$ is nondecreasing in $t$. (This is used only in Step~5, for the points $\pm e_0$.) We use the following fact: if on a
segment the second derivatives of the functions $\psi_t$ along the segment tend to $0$ uniformly, then
$\psi_\infty$ is affine on the segment. Indeed, the value of $\psi_t$ at the midpoint of two points of
the segment then differs from the mean of the two values by a quantity that tends to $0$, so
$\psi_\infty$ is affine at midpoints, and it is continuous.

\emph{Step 3: linearity.} The Hessian of $\psi_t$ at $v$ is $t\psi''(tv)\preceq c_\psi t\,B(tv)$.

Let $\mathcal C$ be a compact subset of the interior of $\cK$. There is $t_0>0$ with $v\pm t_0v'\in\cK$
for all $v\in\mathcal C$ and all unit vectors $v'$. For $v\in\mathcal C$ apply Step~1 to the pair
$(v,0)$: $\ip v{\sigma(tv)}\le\mu/t$. By \autoref{lem:rays}(a) at the point $\xi(tv)$,
\[
2t_0\norm{v'}_{\xi(tv)}\le\norm{v+t_0v'}_{\xi(tv)}+\norm{v-t_0v'}_{\xi(tv)}\le2\,\ip{\sigma(tv)}v\le\frac{2\mu}t .
\]
So $\norm{H(tv)}\le(\mu/(t_0t))^2$ and $B(tv)\preceq4H(tv)$, uniformly on $\mathcal C$. Thus the Hessians
of $\psi_t$ tend to $0$ uniformly on $\mathcal C$, and $\psi_\infty$ is affine on every segment in the
interior of $\cK$. A function that is affine on all segments of an open convex set is affine on the
set, and a positively homogeneous affine function on a cone is linear. So there is
$\varpi_+\in\R^{n_0}$ with $\psi_\infty(v)=\ip{\varpi_+}v$ on the interior of $\cK$, and by continuity
on $\cK$.

In the same way, let $\mathcal C$ be a compact subset of the interior of $\cK^*$, with
$v\pm t_0v'\in\cK^*$ for all $v\in\mathcal C$ and all unit vectors $v'$. The pair $(0,v)$ gives
$\ip{\xi(-tv)}v\le\mu/t$, and \autoref{lem:rays}(b) at the point $\xi=\xi(-tv)$ gives
$2t_0\dnorm{v'}\xi\le\dnorm{v+t_0v'}\xi+\dnorm{v-t_0v'}\xi\le2\ip v\xi\le2\mu/t$. So
$\norm{H(-tv)^{-1}}\le(\mu/(t_0t))^2$ and $B\preceq4H^{-1}$. So there is $\varpi_-\in\R^{n_0}$ with
$\psi_\infty(v)=\ip{\varpi_-}v$ for all $v\in-\cK^*$.

Now let $(\xi^\circ,\sigma^\circ)$ be a complementary pair of nonzero vectors. They are orthogonal, so
they span a plane. For $t_1,t_2>0$ the pair $(t_1\xi^\circ,t_2\sigma^\circ)$ is complementary. By
\eqref{eq:decay} for this pair and the Cauchy--Schwarz inequality for the positive semidefinite form
$B=B(t(t_1\xi^\circ-t_2\sigma^\circ))$, every vector $t_3\xi^\circ-t_4\sigma^\circ$ of the plane has
\[
(t_3\xi^\circ-t_4\sigma^\circ)^\top B\,(t_3\xi^\circ-t_4\sigma^\circ)\le
\frac{4\mu^2}{t^2}\Big(\frac{|t_3|}{t_1}+\frac{|t_4|}{t_2}\Big)^2 .
\]
So the second derivatives of $\psi_t$ in the directions of the plane are at most
$4c_\psi\mu^2(|t_3|/t_1+|t_4|/t_2)^2/t$. They tend to $0$ uniformly on every segment in the open sector
$\{t_1\xi^\circ-t_2\sigma^\circ:t_1,t_2>0\}$, because such a segment has a positive distance from both
rays that bound the sector. As before, $\psi_\infty$ is linear on the open sector, and by continuity on
its closure. This gives
\begin{equation}\label{eq:additive}
\psi_\infty(\xi^\circ-\sigma^\circ)=\psi_\infty(\xi^\circ)+\psi_\infty(-\sigma^\circ)
=\ip{\varpi_+}{\xi^\circ}-\ip{\varpi_-}{\sigma^\circ} .
\end{equation}

\emph{Step 4: the vector $\varpi=\varpi_+-\varpi_-$.} Let $(\xi^\circ,\sigma^\circ)$ be a complementary
pair of nonzero vectors, and let $\varpi_0$ be a subgradient of $\psi_\infty$ at
$\xi^\circ-\sigma^\circ$; it exists because $\psi_\infty$ is finite and convex. Because $\psi_\infty$ is
sublinear, $\ip{\varpi_0}v\le\psi_\infty(v)$ for all $v$, with equality at $v=\xi^\circ-\sigma^\circ$. By
\eqref{eq:additive} equality then holds at $v=\xi^\circ$ and at $v=-\sigma^\circ$ separately. On $\cK$
this says that $\varpi_+-\varpi_0$ is nonnegative on $\cK$ and vanishes at $\xi^\circ$: so
$\varpi_+-\varpi_0\in\cK^*$ and $\ip{\varpi_+-\varpi_0}{\xi^\circ}=0$. On $-\cK^*$ it says that
$\varpi_0-\varpi_-$ is nonnegative on $\cK^*$ and vanishes at $\sigma^\circ$: so
$\varpi_0-\varpi_-\in\cK$ and $\ip{\varpi_0-\varpi_-}{\sigma^\circ}=0$.

The vectors of $\cK^*$ that vanish at $\xi^\circ$ are the normals of the supporting hyperplanes of $\cK$
at the boundary point $\xi^\circ$. The boundary is a $C^1$ hypersurface near $\xi^\circ$, so there is
one such hyperplane, and these vectors form the ray of $\sigma^\circ$. The vectors of $\cK$ that vanish
under $\sigma^\circ$ form a proper nonzero face of $\cK$, which by hypothesis is a ray, the ray of
$\xi^\circ$. Thus $\varpi_+-\varpi_0$ is a multiple of $\sigma^\circ$ and $\varpi_0-\varpi_-$ is a
multiple of $\xi^\circ$, and
\begin{equation}\label{eq:span}
\varpi\in\operatorname{span}\{\xi^\circ,\sigma^\circ\}\qquad\text{for every complementary pair of nonzero vectors.}
\end{equation}

\emph{Step 5: the cone is circular.} Let $e_0=\prox_g(0)$. Then $e_0=-\nabla g(e_0)$ lies in the
interior of $\cK$ and, by \autoref{lem:rays}(a), in the interior of $\cK^*$. So
$\ip\varpi{e_0}=\psi_\infty(e_0)+\psi_\infty(-e_0)>0$.

Let $\cL$ be the set of unit vectors on the boundary of $\cK$. The boundary without the origin is a
$C^1$ hypersurface that is invariant under scaling. At a boundary point the radial direction is tangent
to it and not tangent to the sphere, so $\cL$ is a $C^1$ manifold of dimension $n_0-2$. The map
$v\mapsto v/\ip{e_0}v$ is a homeomorphism from $\cL$ onto the relative boundary of the compact convex
set $\{v\in\cK:\ip{e_0}v=1\}$, which has dimension $n_0-1\ge2$. So $\cL$ is connected. Let
$\xi^\circ\in\cL$, and let $\sigma^\circ\ne0$ be the normal of the supporting hyperplane at
$\xi^\circ$. A tangent vector of $\cL$ at $\xi^\circ$ is tangent to the boundary, so it is orthogonal to
$\sigma^\circ$, and it is tangent to the unit sphere, so it is orthogonal to $\xi^\circ$. By
\eqref{eq:span} it is orthogonal to $\varpi$. So the function $v\mapsto\ip\varpi v$ has derivative $0$
on the connected manifold $\cL$, and it is a constant $t_*$ there. A line through $e_0$ in the
hyperplane $\{\ip{e_0}v=\ip{e_0}{e_0}\}$ meets $\cK$ in a segment, so $e_0$ is a sum of two boundary
vectors of $\cK$; this gives $t_*>0$. In the same way every nonzero vector of $\cK$ is a boundary vector
or a sum of two boundary vectors. So
\[
\ip\varpi v=t_*\norm v\quad\text{for all boundary vectors }v,\qquad\text{and}\qquad\ip\varpi v>0
\quad\text{for all }v\in\cK\setminus\{0\}.
\]
Thus $\varpi$ lies in the interior of $\cK^*$, and the set $\cK_\varpi=\{v\in\cK:\ip\varpi v=1\}$ is a
compact convex set of dimension $n_0-1$. Let $\cK_\circ$ be the ball
$\{v:\ip\varpi v=1,\ \norm v\le1/t_*\}$ in the same hyperplane; its centre is $\varpi/\norm\varpi^2$.
Take a point of the relative interior of $\cK_\varpi$ and a line through it in the hyperplane. The line
meets $\cK_\varpi$ in a segment of positive length. The two endpoints of the segment are boundary
vectors of $\cK$ with $\ip\varpi v=1$, so they have norm $1/t_*$. A line meets a sphere in at most two
points, so the segment is the chord of $\cK_\circ$ on this line. This holds for every line through the
point, so $\cK_\varpi=\cK_\circ$.
\end{proof}
\begin{proof}[Proof of \autoref{prop:l4}]
Away from the origin the boundary is the graph of the function $(v_1^4+v_2^4)^{1/4}$, which is smooth
on $\R^2\setminus\{0\}$. The section $v_3=1$ is the unit disc of the $\ell_4$ norm, which is strictly
convex, so the proper nonzero faces of $\cK_4$ are rays. Both properties are kept by invertible linear
maps. A circular cone in $\R^3$ is a linear image of the cone $\{v_1^2+v_2^2\le v_3^2,\ v_3\ge0\}$. If a
linear image of $\cK_4$ were circular, $\cK_4$ would be defined by a quadratic inequality and a linear
one, and its bounded section $v_3=1$ would be bounded by an ellipse. The $\ell_4$ disc is invariant
under the rotation by a right angle. An ellipse with this symmetry has its centre at the origin and a
matrix that commutes with the rotation, so it is a circle. But the boundary of the $\ell_4$ disc
contains the point $(1,0)$ of norm $1$ and the point $(2^{-1/4},2^{-1/4})$ of norm $2^{1/4}$.
\end{proof}

\begin{proof}[Proof of \autoref{prop:circular}]
In this proof $\asymp$ means equality up to factors that depend only on $\mathsf c$ and on the degrees.

\emph{Two barriers of one cone.} Let $g_1$, $g_2$ be self-concordant, logarithmically homogeneous barriers
for the same proper cone $\cK$, of degrees $\mu_1$, $\mu_2$. Fix $a$, and let $\xi_{\mathsf j}$,
$\sigma_{\mathsf j}$, $H_{\mathsf j}$, $B_{\mathsf j}$ be the proximal point, the slack, the Hessian and the
curvature for $g_{\mathsf j}$ at $a$. Because $\xi_1-\sigma_1=a=\xi_2-\sigma_2$, the vectors $\xi_1-\xi_2$ and
$\sigma_1-\sigma_2$ are equal, and by \autoref{lem:hom}
\[
0\le\norm{\xi_1-\xi_2}^2=\ip{\xi_1-\xi_2}{\sigma_1-\sigma_2}=\mu_1+\mu_2-\ip{\xi_1}{\sigma_2}-\ip{\xi_2}{\sigma_1} .
\]
Both inner products are nonnegative by \autoref{lem:rays}(a), so each is at most $\mu_1+\mu_2$. Let
$v^\top H_1v<1$. Then $\xi_1+v$ and $\xi_1-v$ lie in $\cK$, and \autoref{lem:rays}(a) for $g_2$ gives
$2(v^\top H_2v)^{1/2}\le\ip{\sigma_2}{\xi_1+v}+\ip{\sigma_2}{\xi_1-v}\le2(\mu_1+\mu_2)$. So
$H_2\preceq(\mu_1+\mu_2)^2H_1$, and by symmetry the same holds with the indices exchanged and for the
inverses. By \eqref{eq:B}, $B_1\preceq(\mu_1+\mu_2)^2B_2$ and conversely. So it suffices to prove the
proposition for $g(t,x)=-\log(t^2-\mathsf c^2\norm x^2)$. This is a barrier of degree $2$ for $\cK$. Indeed, on a line
through an interior point the argument of the logarithm is a polynomial of degree at most $2$ with only real zeros,
as for the third atom in the proof of \autoref{lem:atoms}, and the formulas there give \eqref{eq:sc}. The polynomial is
not constant, because $\cK$ contains no line, so the second derivative is positive. At the boundary $g$ tends to
infinity.

\emph{The function $\psi$.} Let $r=\norm x$. As a function of $(t,r)$, $\psi$ is smooth, and
$\partial_r\psi=-\mathsf c\varphi'(t-\mathsf cr)+\mathsf c\varphi'(t+r/\mathsf c)$ vanishes for $r=0$. So
$\psi$ is of class $C^2$ on $\R^{n_0}$, and at the points with $x=0$ its Hessian is
$(1+\mathsf c^2)\varphi''(t)I$. At a point with $r>0$ the Hessian splits into the plane that is spanned by
the axis and the direction of $x$, and the orthogonal complement of this plane. In the complement it is the
multiple $\partial_r\psi/r$ of the identity. In the plane use the orthonormal coordinates
\[
u_1=\frac{t-\mathsf cr}{\mathsf s},\qquad u_2=\frac{\mathsf ct+r}{\mathsf s},\qquad\mathsf s=\sqrt{1+\mathsf c^2} ,
\]
in which $\psi=\varphi(\mathsf su_1)+\mathsf c^2\varphi(\mathsf su_2/\mathsf c)$. There the Hessian is
diagonal with the entries $\mathsf s^2\varphi''(\mathsf su_1)$ and $\mathsf s^2\varphi''(\mathsf su_2/\mathsf c)$,
which are positive. The numbers $\mathsf s$ and $\mathsf s/\mathsf c$ are at least $1$, so
\begin{equation}\label{eq:psiplane}
\mathsf s^2\varphi''(\mathsf su_1)\le\frac{4\mathsf s^2}{4+u_1^2},\qquad
\mathsf s^2\varphi''\Big(\frac{\mathsf su_2}{\mathsf c}\Big)\le\frac{4\mathsf s^2}{4+u_2^2} .
\end{equation}
Because $\varphi'$ is strictly increasing, $\partial_r\psi/r>0$. So $\psi''\succ0$ everywhere.

\emph{The proximal point.} Let $a=(t,x)$ with $r>0$. By symmetry and uniqueness $\prox_g(a)$ lies in the same
plane, and its component in the direction of $x$ is not negative, because a reflection of this component
does not change $g$ and would otherwise lower the distance to $a$. Let $U_1$, $U_2$ be the coordinates of $\prox_g(a)$ that
correspond to $u_1$, $u_2$. If the point is $(t',r')$ with $t'>\mathsf cr'\ge0$, then $U_1=(t'-\mathsf cr')/\mathsf s>0$
and $U_2=(\mathsf ct'+r')/\mathsf s>0$. Let
\[
U_3=\frac{t'+\mathsf cr'}{\mathsf s}=\mathsf aU_1+\mathsf bU_2,\qquad
\mathsf a=\frac{1-\mathsf c^2}{1+\mathsf c^2},\qquad\mathsf b=\frac{2\mathsf c}{1+\mathsf c^2} .
\]
Then $0<U_1\le U_3$ and $|\mathsf a|<1$. The quotient $U_2/U_3$ is a monotone function of
$r'/t'\in[0,1/\mathsf c)$ and lies between $\mathsf c$ and $(1+\mathsf c^2)/(2\mathsf c)$, so $U_2\asymp U_3$. In
the plane $g=-\log U_1-\log U_3$ up to a constant, so the equation $\xi+\nabla g(\xi)=a$ reads
\[
U_1(U_1-u_1)=1+\mathsf a\frac{U_1}{U_3},\qquad U_2(U_2-u_2)=\mathsf b\frac{U_2}{U_3} .
\]
Both right sides are $\asymp1$. The positive solution of $U(U-u)=\mathsf y$ is
$\frac12(u+\sqrt{u^2+4\mathsf y})=2\mathsf y/(\sqrt{u^2+4\mathsf y}-u)$; it increases with $\mathsf y$, and by
the second formula at most proportionally to $\mathsf y$. So, with
\[
\mathsf p(u)=\tfrac12\big(u+\sqrt{u^2+4}\big),\qquad\text{we have}\qquad
U_1\asymp\mathsf p(u_1),\qquad U_2\asymp\mathsf p(u_2) .
\]
Note that $\mathsf p-1/\mathsf p=u$, so $2+\mathsf p^2+\mathsf p^{-2}=u^2+4$.

\emph{The plane.} The Hessian $H$ of $g$ at the proximal point splits in the same way as that of $\psi$. In the plane
its quadratic form at a direction $(v_1,v_2)$ is $v_1^2/U_1^2+(\mathsf av_1+\mathsf bv_2)^2/U_3^2$. It is
$\asymp v_1^2/U_1^2+v_2^2/U_2^2$: the upper bound follows from $U_1\le U_3$, and the lower bound from
$\mathsf b^2v_2^2\le2(\mathsf av_1+\mathsf bv_2)^2+2\mathsf a^2v_1^2$. So $H$ and $H^{-1}$ are $\asymp$ the
diagonal matrices with the entries $\mathsf p(u_{\mathsf j})^{-2}$ and $\mathsf p(u_{\mathsf j})^2$, and
$2I+H+H^{-1}$ is at most a constant times the diagonal matrix with the entries $u_{\mathsf j}^2+4$. By
\eqref{eq:B} and \eqref{eq:psiplane}, $\psi''\preceq c_\psi B$ in the plane.

\emph{The complement.} There $H$ is the multiple
$2\mathsf c^2/(t'^2-\mathsf c^2r'^2)=2\mathsf c^2/(\mathsf s^2U_1U_3)$ of the identity, which is
$\asymp1/(\mathsf p(u_1)\mathsf p(u_2))$. For $u_{\mathsf j}'=\mathsf hu_{\mathsf j}$ with a constant
$\mathsf h>0$, $\mathsf p(u_{\mathsf j}')\asymp\mathsf p(u_{\mathsf j})$, because for $\mathsf h\ge1$ and
$u\ge0$ we have $\mathsf p(u)\le\mathsf p(\mathsf hu)\le\mathsf h\mathsf p(u)$, and $\mathsf p(-u)=1/\mathsf p(u)$. So with
\[
t_1=t-\mathsf cr=\mathsf su_1,\qquad t_2=t+\frac r{\mathsf c}=\frac{\mathsf su_2}{\mathsf c},\qquad
\mathsf p_{\mathsf j}=\mathsf p(t_{\mathsf j}),
\]
the matrix $B$ is, in the complement, at least a constant times $\big(2+\mathsf p_1\mathsf p_2+(\mathsf p_1\mathsf p_2)^{-1}\big)^{-1}I$.
On the other side, $t_2-t_1=r\mathsf s^2/\mathsf c$, so
\[
\frac{\partial_r\psi}r=\frac{\mathsf c}r\big(\varphi'(t_2)-\varphi'(t_1)\big)
=\mathsf s^2\,\frac{\varphi'(t_2)-\varphi'(t_1)}{t_2-t_1} .
\]
Substitute $t=\mathsf p-1/\mathsf p$, $dt=(1+\mathsf p^{-2})\,d\mathsf p$. Then
$\varphi''(t)\le4/(4+t^2)=4\mathsf p^2/(1+\mathsf p^2)^2$, and
\[
\varphi'(t_2)-\varphi'(t_1)\le\int_{\mathsf p_1}^{\mathsf p_2}\frac{4\,d\mathsf p}{1+\mathsf p^2}
=4\arctan\frac{\mathsf p_2-\mathsf p_1}{1+\mathsf p_1\mathsf p_2}\le\frac{4(\mathsf p_2-\mathsf p_1)}{1+\mathsf p_1\mathsf p_2},
\qquad t_2-t_1=(\mathsf p_2-\mathsf p_1)\Big(1+\frac1{\mathsf p_1\mathsf p_2}\Big) .
\]
The quotient is at most $4\big(2+\mathsf p_1\mathsf p_2+(\mathsf p_1\mathsf p_2)^{-1}\big)^{-1}$. So
$\psi''\preceq c_\psi B$ holds in the complement as well. All constants are independent of $a$. The points
with $x=0$ follow by continuity of $\psi''$ and $B$.

\emph{A smooth function.} We show that the curvature of every barrier $g$ as in the proposition satisfies
\begin{equation}\label{eq:nearby}
B(a-v)\ \preceq\ e^{\norm v}B(a)\qquad\text{for all }a,v\in\R^{n_0} .
\end{equation}
Let $\xi=\prox_g$ and $H=g''\circ\xi$. The derivative of $\xi$ in the direction $v$ is $\dot\xi=(I+H)^{-1}v$, and
\[
\norm{\dot\xi}_\xi^2=v^\top(I+H)^{-1}H(I+H)^{-1}v\le\tfrac14\norm v^2 ,
\]
because $t/(1+t)^2\le\frac14$ for $t>0$. By \autoref{lem:local}(c) the derivative of $t\mapsto\log\norm{v'}_{\xi(a+tv)}^2$ is at
most $2\norm{\dot\xi}_{\xi(a+tv)}\le\norm v$ in absolute value, for every $v'\ne0$. So $H(a+v)$ lies between $e^{-\norm v}H(a)$ and
$e^{\norm v}H(a)$, the same holds for the inverses, and with \eqref{eq:B} for $B$. This is \eqref{eq:nearby}. Now let
$\rho_0\ge0$ be a $C^\infty$ function on $\R^{n_0}$ with integral $1$ that vanishes outside the unit ball, and let
$\psi_0(a)=\int\rho_0(v)\,\psi(a-v)\,dv$. This function is of class $C^\infty$, and
\[
0\prec\psi_0''(a)=\int\rho_0(v)\,\psi''(a-v)\,dv\ \preceq\ c_\psi\int\rho_0(v)\,B(a-v)\,dv\ \preceq\ 3\,c_\psi\,B(a) .\qedhere
\]
\end{proof}

\section{Numerical checks: details}\label{app:numerics}

Each experiment tests one component in the regime that is stated. Computations are in double precision unless
another precision is named.

\paragraph{Geometry.} The bounds of \autoref{lem:cone} were evaluated with $60$ digits for the orthant, the
second-order cone, the exponential cone, two power cones, and the homogenized interval, disc and two
triangles, in frames that were normalized at arbitrary interior points, at $1000$ random points of the
graph of $-\nabla g$ per cone. No inequality failed. The operator bounds were attained up to the relative
error $10^{-8}$ on the orthant and the second-order cone. The smallest quotient of $\lambda_{\min}(B(a))$ and
the bound $(1+\norm a)^{-2}/\mu$ in the sample was $2.9$. The smallest quotient of
$\lambda_{\min}(B(a))$ and the bound \eqref{eq:coneweak} was $2.0$. For the family of \autoref{prop:order}
with $\mathsf p=1000$, $\mathsf d=10^{-3}$ and $t=10^{-12}$, the value $\frac12\lambda_{\min}(B(a))(1+\norm a)^2$
was $0.007994$, where the limit for $\mathsf d\to0$ is $8/(\mu-1)=0.007984$. For the triangle of
\autoref{prop:triangle} with $\ell=2,4,\dots,1024$, the value $\lambda_{\min}(B(a))\,\ell^4$ increases from $3.54$
to $4.00$. For $\ell=2,8,32,128,512$ the same points of the homogenized triangle satisfy the third bound of
\eqref{eq:cone} with a quotient of at least $850$. The constants in the proof of \autoref{prop:circular} were checked with $60$ digits at
$3000$ points for each of three apertures; for $\mathsf c=1$ the smallest $c_\psi$ in the sample was $2.0$.

\paragraph{The stages, with the solver replaced.} The stages of \autoref{sec:path} were run on four small
programs with two or three blocks and $N$ between $85$ and $169$, in $71$ stages. The solver was replaced by a
Newton solve of the next centre, followed by a perturbation in the worst directions with
$\max\{\beta_1,\beta_2\}=\frac3{800}$, the upper bound in the proof of \autoref{lem:stage}. The new pair was
central up to $0.0053$. In all stages the linear conditions held to $10^{-14}$, the iterates were interior,
$\sum_i\norm{a_i}$ was at most $0.07\,N$, and the number of stages was that of \autoref{thm:detail}(b). Inequality
\eqref{eq:star-intro} for the lifted map held at all $677$ tested points $z$ with norms from $10^{-2}$ to
$10^6$, and the gain was at least $56$ times the term with $c_0$; at the norms $10^4$ and $10^6$ about
three quarters of the sampled points were discarded, because double precision did not give a certified proximal
point. The start was tested with up to $1600$ blocks. With \eqref{eq:refined} the centrality error was at most
$0.027$, where \autoref{lem:init} gives $0.0875$; for $1600$ blocks that all had the decrement $10^{-3}$ it was
$0.106$.

\paragraph{Block evaluations.} The procedure of \autoref{lem:proxeval} was run on homogenized blocks of
degree $28$, $56$ and $84$ and on the half-line. All decrements stayed below the bounds of the proof: at most
$0.014$ after a change of the parameter, where the proof gives $0.02$, and at most $5\cdot10^{-4}$ after a Newton
step. The solver evaluates the block maps at inputs of norm at most $2DM\approx5.5\cdot10^6$ for $N=169$ (\autoref{lem:inv}). For
$\norm z=2DM$ step~2
takes $40950$ rounds for degree $84$, one less than the bound in the proof. For one input of this norm step~3 did
not reach its tolerance in double precision. With $120$ digits it did: three random inputs of
this norm for degree $84$ and two for degree $56$ needed at most four further Newton steps for the tolerance
$10^{-50}$, and the decrements after a change of the parameter were at most $0.013$.

\paragraph{Blocks of the applications.} The rows of \autoref{tab:blocks} were tested with $50$ digits in
thirty cases, with up to eight dimensions and extreme parameters ($\mathsf q$ from $1.1$ to $7$, scores in
$[10^{-3},100]$ in row 4), at $1800$ interior points, half of them at relative distances down to $10^{-9}$ from
the boundary. The self-concordance quotient never exceeded $1$ and was attained, the
parameters in the table were upper bounds and not attained, the gradients at the closed-form centres were
$0$ to all digits, and the inner balls, radii and both conditions of \autoref{def:block} held. The bounds of
\autoref{lem:tilt} were tested on $21$ truncated epigraphs: at most $20$ damped steps were needed from the given
inner point, and the parameters of the tilted barriers were at most $5.6$. The program \eqref{eq:ermprog} was solved
by a plain path-following method for logistic, log-sum-exp, Poisson and Huber losses with elastic net and entropy
regularizers ($m=20$, $p=4$); the objective at the computed $\vartheta$ agreed with a direct minimization to
$5\cdot10^{-10}$. The two steps of \autoref{cor:power} were tested for $\mathsf q$ from $1.1$ to $60$
and $\delta=\frac1{10}$, with matrices of rank $2$ and $4$ and with outputs of \autoref{thm:main} that attain its error bounds; the
objective was at most $1.003$ times the minimum, and the residual identity held to $10^{-13}$.

\paragraph{The solver.} The ideal chain of Algorithm~1 was simulated with exact evaluations, by drawing
the next iteration that is not null directly, without sketches and row caches. In sixteen runs on
planted equations with $M=n$ (the scalar map, and second-order cone blocks, with $n$ from $48$ to
$400$), stopped at $\norm{G(z)}\le10^{-6}$, the number of block updates was between $15\,n^2$ and
$33\,n^2$ for $n\ge99$, and an iteration was not null with probability at most $5\cdot10^{-10}$. In
three runs on the equations of actual stages (three blocks, $N=113$ and $85$, the constants of
\autoref{tab:const} with $M=4N$), the residual decreased from $2.0$ to at most $1.3\cdot10^{-10}$ in $1066$ block
updates and at most $6.2\cdot10^{16}$ nominal iterations, below the accuracy
$\varepsilon\ge7.2\cdot10^{-10}$ of \autoref{lem:stage}, and the recovered pairs were central up to
$4\cdot10^{-13}$. In all these runs the expected decrease of $\cV+U/128$ in one iteration, computed by
enumeration of all events at $750$ states, was at least $4.1$ times the decrease that \eqref{eq:drift} requires. No cleanup and no successful trial occurred on any trajectory from the
initial state of the algorithm. These two moves were tested at constructed states only:
\eqref{eq:drift} held at $6000$ random clean states and at $300$ states built so that a doubling or a
trial overflows a bucket, and on $3898$ violating buckets the largest change of the potential per member
was $-0.0144$, where \autoref{lem:cleanup} requires at most $-\frac1{128}$. The row caches agreed with
\eqref{eq:cache} to $2\cdot10^{-14}$ in $8000$ random operations. For the residual $(1,1,2,3)$ and sign
vectors that give the estimate $0$ at the node of the first two coordinates
(\autoref{rem:notaccurate}), exact enumeration gives the law $(0,0,4,9)/\Lambda$ of the accepted
coordinate in place of $(1,1,4,9)/\Lambda$, with no abort. The law of the attempt with the skips of
\autoref{rem:skip} agreed with the law without them to $2\cdot10^{-14}$ in total variation, by enumeration of up to five
iterations for a small example with aborts and rejections.

\end{document}